\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\hypersetup{
  pdftitle={Almost Every Billiard Path Fills Its Polytope Evenly, in Every Dimension},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Uniform distribution and weak mixing in polyhedral billiards]{Almost Every Billiard Path Fills Its Polytope Evenly,\\ in Every Dimension}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25641714}{December 25, 2026, 22:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NSHZH.SBZND}{mathpreprints.org/NSHZH.SBZND}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A particle moves at unit speed inside a bounded polytope $Q \subset \mathbb{R}^d$, $d \ge 2$, with connected interior, convex or not, and is reflected at the facets. We prove that almost every orbit is uniformly distributed in $Q$. The billiard flow is weakly mixing as soon as it is ergodic, and both hold exactly when the group generated by the linear reflections in the facets is infinite and irreducible. No Diophantine condition is needed. These results follow from a theorem on geodesic flows on compact oriented flat manifolds with polyhedral cone singularities. As an application we find all masses for which $N \ge 3$ point particles on a line, colliding elastically with each other and with two walls, fail to be ergodic at fixed energy. For $N \neq 4$ these are only the equal masses, and for $N = 4$ there are twelve further ordered mass tuples up to a common factor. We also give the complete list for $N \ge 4$ particles on a ring with total momentum zero.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NSHZH.SBZND}{mathpreprints.org/NSHZH.SBZND} and \href{https://github.com/david44hello/paper_polyhedral_billiards_weak_mixing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-25, 22:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25641714}{doi:10.5281/zenodo.25641714} (latest \href{https://doi.org/10.5281/zenodo.25641713}{25641713}) \textperiodcentered{} \href{https://github.com/david44hello/paper_polyhedral_billiards_weak_mixing/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 19:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25664770}{doi:10.5281/zenodo.25664770} \textperiodcentered{} \href{https://github.com/david44hello/paper_polyhedral_billiards_weak_mixing/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\mbox{\urlstyle{same}Lean 4 source: \url{https://github.com/david44hello/paper_polyhedral_billiards_weak_mixing/tree/main/lean}}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Let a point particle move freely inside a polytope and bounce off the walls elastically. Does a typical orbit spread evenly over the table? Does it also spread evenly over all directions, so that the billiard flow is ergodic? And if two particles move in the same table without interacting, does a typical pair of orbits spread evenly over all pairs of positions and directions? This last property is weak mixing. Even for polygons, the question of ergodicity was open for a long time. It is part of Problem~3 in Katok's list ``Five most resistant problems in dynamics'' \cite{Katok2004}, and it was answered only in 2026 (Section~\ref{subsec:earlier}).

We show that in every bounded polytope, in every dimension, a typical orbit spreads evenly over the table. A cloud of particles that do not interact also spreads evenly over the table, outside a set of times of density zero (Corollary~\ref{cor:container}). Ergodicity and weak mixing are equivalent, and they hold if and only if the directions of the walls satisfy one condition. With this condition we find all masses for which point particles on a line, between two walls or on a ring, are not ergodic.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig_tables.pdf}
\caption{Billiard tables and flat spaces in which almost every path is uniformly distributed (Theorem~\ref{thm:uniform} and Corollary~\ref{cor:uniform-geodesics}), and in which the flow is weakly mixing as soon as it is ergodic. Top: known before, or an immediate consequence of known theorems (Section~\ref{subsec:relation}). Bottom: proved in this paper. The blue lines are computed billiard paths, and the dots are their starting points. In the nonconvex solid one face of a regular tetrahedron is pushed inward, and in the solid with a cavity a smaller tetrahedron is removed from the interior of a regular one. Both satisfy the condition of Theorem~\ref{thm:polytope-wm}. The two spaces on the right are an octagon with equal sides and unequal angles, whose opposite sides are glued, and a regular octahedron whose opposite faces are glued, in both cases by orientation-preserving isometries.}
\label{fig:tables}
\end{figure}

\begin{figure}[!t]
\centering
\includegraphics[width=0.74\textwidth]{fig_mass_plane.pdf}
\caption{Three particles between two walls. Only equal masses fail to be ergodic. Each point stands for one choice of positive masses, up to a common factor, and both axes are logarithmic. On the green line in the upper panel, where $m_1 = m_3$, the answer was known for all masses. The sources for the upper panel are given in Section~\ref{subsec:relation}.}
\label{fig:mass-plane}

\bigskip
\includegraphics[width=0.82\textwidth]{fig_beads.pdf}
\caption{The exceptional gases of Theorems~\ref{thm:hard-point-gas} and~\ref{thm:ring-gas}. Equal masses are exceptional for every $N$, and only the case of four particles between two walls is shown. Gases that are mirror images of each other stand side by side. The volume of each bead is proportional to the mass of the particle, with the scale chosen separately for each gas. The letters name the finite group that is generated by the reflections in the walls of the table.}
\label{fig:beads}
\end{figure}

\subsection{Polyhedral billiards}
\label{subsec:polyhedral-billiards}

Let $Q \subset \mathbb{R}^d$, $d \ge 2$, be a \emph{bounded polytope with connected interior}. By this we mean that $Q$ is a finite union of closed $d$-simplices, that $Q$ is the closure of its interior, and that the interior is connected. So $Q$ may be nonconvex, it may have polytopal cavities, and it may touch itself along sets of codimension at least two. A wall inside $Q$ that can be hit from both sides is excluded by this definition, because it disappears when we take the closure of the interior.

The boundary $\partial Q$ consists of finitely many open facets $\mathcal{F}_1^\circ, \dots, \mathcal{F}_{m_0}^\circ$ and a remaining set $\Sigma_Q$ of dimension at most $d-2$. Let $n_j$ be a unit normal of $\mathcal{F}_j^\circ$, and let $R_j = I - 2 n_j n_j^{\mathsf{T}} \in O(d)$ be the linear reflection in the hyperplane $n_j^\perp$. The billiard flow $\Phi_t$ moves a point $x \in Q$ with unit velocity $v$ along a straight line, and $v$ is replaced by $R_j v$ when $x$ reaches $\mathcal{F}_j^\circ$. The orbits that meet $\Sigma_Q$ form a null set for the normalized Liouville measure $d\mu_Q = \mathrm{Vol}_d(Q)^{-1}\, dx\, d\sigma(v)$ on $Q \times S^{d-1}$, where $\sigma$ is the normalized surface measure on the unit sphere $S^{d-1}$.

We say that an orbit with positions $x(t)$ is \emph{uniformly distributed} in $Q$ if for every continuous function $\phi$ on $Q$
\[
\lim_{T \to \infty} \frac{1}{T} \int_0^T \phi(x(t))\, dt = \frac{1}{\mathrm{Vol}_d(Q)} \int_Q \phi(y)\, dy.
\]

\begin{theorem}
\label{thm:uniform}
Let $Q \subset \mathbb{R}^d$, $d \ge 2$, be a bounded polytope with connected interior. Then almost every billiard orbit is uniformly distributed in $Q$.
\end{theorem}

For example, let $\phi$ be a coordinate of $x$. Then the theorem says that for almost every initial state the time average of the position is the center of mass of $Q$. Ruj\'an \cite{Rujan1997} proposed to estimate the center of mass of a convex polyhedral region in this way, for an algorithm in machine learning, and remarked that the ergodicity of such billiards was not known. For a bounded polytope, convex or not, ergodicity is not needed for this, and Theorem~\ref{thm:uniform} is enough.

So a typical orbit always fills the table evenly. Its directions may behave differently. In a rectangular box, for example, the absolute value of each coordinate of $v$ is preserved by every collision. What happens to the directions depends on the \emph{facet-reflection group}
\[
\Gamma(Q) := \langle R_1, \dots, R_{m_0} \rangle \subset O(d).
\]

\begin{theorem}
\label{thm:polytope-wm}
Let $Q \subset \mathbb{R}^d$, $d \ge 2$, be a bounded polytope with connected interior. If $\Gamma(Q)$ is infinite and acts irreducibly on $\mathbb{R}^d$, then the billiard flow in $Q$ is weakly mixing. Otherwise it is not ergodic.
\end{theorem}

The condition depends only on the directions of the walls and not on their positions, and there is no Diophantine assumption. It holds exactly when $\Gamma(Q)$ is dense in $O(d)$. This is a classical fact about reflection groups \cite{EatonPerlman1977}, for which we include a short proof (Theorem~\ref{thm:reflection-density}). Both parts of the condition are needed. In a right prism over a triangle with an irrational angle the group $\Gamma(Q)$ is infinite, but at a collision the component of the velocity along the axis changes at most its sign, and so the flow is not ergodic. In dimension $d = 2$ the condition holds as soon as two sides of the polygon, adjacent or not, form an angle that is an irrational multiple of $\pi$. Figure~\ref{fig:tables} shows some tables that satisfy the condition.

Both theorems follow from a description of the eigenfunctions of the flow. An invariant function is an eigenfunction with frequency $\lambda = 0$. The flow is ergodic if and only if all invariant functions are constant, and it is weakly mixing if and only if, in addition, there is no eigenfunction with $\lambda \neq 0$. The following description needs no condition on $\Gamma(Q)$.

\begin{theorem}
\label{thm:polytope-spectrum}
Let $Q \subset \mathbb{R}^d$, $d \ge 2$, be a bounded polytope with connected interior. Let $\lambda \in \mathbb{R}$, and let $F \in L^2(Q \times S^{d-1}, \mu_Q)$ satisfy $F \circ \Phi_t = e^{i\lambda t} F$ for all $t \in \mathbb{R}$.
\begin{enumerate}
\item[\textup{(a)}] If $\lambda \neq 0$, then $F = 0$.
\item[\textup{(b)}] If $\lambda = 0$, then $F(x,v) = c(v)$ almost everywhere for a function $c \in L^2(S^{d-1},\sigma)$ that is invariant under $\Gamma(Q)$. Conversely, every such $c$ gives an invariant function.
\end{enumerate}
\end{theorem}

The theorem explains the two results before it. Invariant functions depend only on the direction, so the time average of a function of the position alone can only be its mean. This gives Theorem~\ref{thm:uniform}. If there is no nonconstant eigenfunction at all, then the flow of a pair of particles is ergodic, too, and this is another form of weak mixing.

The theorem also says something about tables whose flow is not ergodic. For example, the positions of several particles that move in $Q$ without interacting are jointly uniformly distributed, for almost every choice of the initial states (Corollary~\ref{cor:several-particles}). And a cloud of such particles spreads evenly over the table, whatever its shape is. We say that a set $J \subset [0,\infty)$ has \emph{density one} if the length of $J \cap [0,T]$ divided by $T$ tends to $1$ as $T \to \infty$.

\begin{corollary}[A cloud of particles fills its container]
\label{cor:container}
Let $Q \subset \mathbb{R}^d$, $d \ge 2$, be a bounded polytope with connected interior, and let $\rho$ be a probability density on $Q \times S^{d-1}$ with respect to $\mu_Q$. Choose an initial state at random with density $\rho$, and let $m_t(A)$ be the probability that the particle is in $A \subset Q$ at time $t$. Then there is a set $J \subset [0,\infty)$ of density one such that for every measurable set $A \subset Q$
\[
m_t(A) \longrightarrow \frac{\mathrm{Vol}_d(A)}{\mathrm{Vol}_d(Q)} \qquad (t \to \infty,\ t \in J).
\]
\end{corollary}

Suppose, for example, that many particles that do not interact start in one corner of a container with flat walls, in directions chosen at random. After a long time they fill the whole container evenly, except perhaps at rare times. We do not know whether there are such exceptional times (Open Question~\ref{que:all-times}).

\subsection{Earlier work}
\label{subsec:earlier}

When the walls are curved inward, as in the billiards of Sinai \cite{Sinai1970}, nearby orbits separate exponentially fast, and this produces strong statistical properties. With flat walls this does not happen. Two nearby orbits that hit the same facets in the same order separate at most linearly in time, and all Lyapunov exponents are zero. If such a flow is mixing in some sense, this must come from the way in which the reflections change the direction.

For polygons the question of ergodicity has a long history; see the surveys \cite{Gutkin1996,MasurTabachnikov2002,Tabachnikov2005}. If all angles between the sides are rational multiples of $\pi$, then an orbit takes only finitely many directions, and the flow is not ergodic. Unfolding turns such a table into a closed flat surface \cite{ZemlyakovKatok1975}, and Kerckhoff, Masur, and Smillie \cite{KerckhoffMasurSmillie1986} proved that on this surface the flow is uniquely ergodic in almost every direction. For weak mixing in almost every direction see \cite{AranaHerreraChaikaForni2024}. By approximation it follows from \cite{KerckhoffMasurSmillie1986} that the set of polygons with ergodic billiard flow contains a dense $G_\delta$ set. Vorobets \cite{Vorobets1997} described such polygons explicitly, by the speed of their approximation by rational polygons, and Chaika and Forni \cite{ChaikaForni2026} proved that weak mixing also holds for a dense $G_\delta$ set. These results do not decide the question for a given polygon, and numerical experiments gave conflicting answers \cite{ArtusoCasatiGuarneri1997,CasatiProsen1999,WangCasatiProsen2014,ZahradovaEtAl2022}.

In 2026 a new approach appeared, which uses Fourier series in the direction variable. The framework goes back to Forni and Moll \cite{ForniMoll2025}, see also \cite{Forni2022}. OpenAI \cite{OpenAI2026a,OpenAI2026b} proved that the billiard flow in a triangle is ergodic and weakly mixing if at least one angle is an irrational multiple of $\pi$. The proof averages an eigenfunction over long pieces of orbits that stay away from the vertices, smooths the average in the space variables, and then sums an identity for its angular Fourier modes.

Hu determined first the invariant functions \cite{Hu2026} and then all eigenfunctions \cite{Hu2026b} of the geodesic flow on every compact oriented Euclidean cone surface. The proof compares two smoothing radii of very different size. It follows that the billiard flow in every bounded simple polygon with an irrational angle is weakly mixing, and the theorem applies to polygons with holes as well.

In the plane the directions form a circle, and each direction has only one normal direction. Both proofs use this. For $d \ge 3$ the directions form a sphere, and a direction has many normal directions. We therefore argue differently (Section~\ref{subsec:overview}). Billiards in polyhedra also appear in the work of Ceki\'c, Georgiev, and Mukherjee \cite{CekicGeorgievMukherjee2020} on the concentration of eigenfunctions of the Laplacian.

\subsection{Point particles on a line}
\label{subsec:hard-point-gas}

As Wang, Casati, and Prosen \cite{WangCasatiProsen2014} recall, Lebowitz pointed out long ago that ergodicity was an open question even for two point particles of different masses. Two particles between walls lead to a billiard in a right triangle, and this case is covered by \cite{OpenAI2026a,OpenAI2026b}. Here we treat $N \ge 3$ particles.

Consider $N \ge 3$ point particles of positive masses $m_1, \dots, m_N > 0$ moving on the unit interval $[0,1]$ at positions $0 \le x_1 \le x_2 \le \dots \le x_N \le 1$, undergoing elastic collisions with one another and with the rigid endpoints $0$ and $1$, on the constant-energy shell $\sum_{k=1}^N m_k \dot{x}_k^2 = 1$. Under the classical mass-weighted change of coordinates $y_k = \sqrt{m_k}\, x_k$, the system is isomorphic to the unit-speed billiard flow in the $N$-simplex
\[
Q(m_1,\dots,m_N) := \left\{ y \in \mathbb{R}^N : 0 \le \frac{y_1}{\sqrt{m_1}} \le \frac{y_2}{\sqrt{m_2}} \le \dots \le \frac{y_N}{\sqrt{m_N}} \le 1 \right\}.
\]
For $N = 2$ the table is a right triangle with an acute angle $\arctan\sqrt{m_1/m_2}$, and there are infinitely many exceptional mass ratios, namely the numbers $\tan^2(r\pi)$ with rational $r \in (0,\frac{1}{2})$. For $N \ge 3$ all exceptions can be listed. Let $\varphi := \frac{1+\sqrt{5}}{2}$ be the golden ratio.

\begin{theorem}[Point particles between two walls]
\label{thm:hard-point-gas}
Let $N \ge 3$. Consider $N$ point particles on $[0,1]$ with masses $m_1, \dots, m_N > 0$, in this order from left to right, that collide elastically with each other and with the walls at $0$ and $1$. At every fixed positive energy the flow is weakly mixing for the Liouville measure, except when $(m_1,\dots,m_N)$ is, up to a common factor, one of the following tuples. For these the flow is not ergodic.
\begin{enumerate}
\item[\textup{(a)}] For every $N \ge 3$, the tuple $(1,1,\dots,1)$ of equal masses.
\item[\textup{(b)}] For $N = 4$, also $(6,2,1,3)$ and $(3,1,2,6)$, and for each of the two values $q = \varphi$ and $q = \varphi^{-1}$ the five tuples
\begin{gather*}
(3,\, 1,\, q^4,\, 3q^4), \qquad (\sqrt{5},\, q^3,\, q^5,\, \sqrt{5}\,q^8), \qquad (\sqrt{5},\, q^3,\, q^5,\, \sqrt{5}\,q^2), \\
(\sqrt{5},\, q^3,\, q,\, \sqrt{5}\,q^{-2}), \qquad (\sqrt{5},\, q^3,\, q,\, \sqrt{5}\,q^4).
\end{gather*}
\end{enumerate}
\end{theorem}

These are exactly the masses for which the reflection group of the table is finite. For equal masses it is the group $B_N$ of order $2^N N!$. For $(6,2,1,3)$ and $(3,1,2,6)$ it is $F_4$, of order $1152$, and for the ten tuples with the golden ratio it is $H_4$, of order $14400$. Figure~\ref{fig:mass-plane} shows the case of three particles, and Figure~\ref{fig:beads} shows the exceptional gases of four particles.

The gas with alternating masses is a standard model for heat conduction in one dimension \cite{CiprianiDenisovPoliti2005,GrassbergerNadlerYang2002}.

\begin{corollary}[Alternating masses]
\label{cor:diatomic}
Let $N \ge 3$, and let $m, M > 0$ be different. The gas of $N$ point particles with alternating masses $(m, M, m, M, \dots)$ between two walls is weakly mixing at every fixed positive energy.
\end{corollary}

The point particles may be replaced by rods of positive length, with total length less than $1$. If we subtract the total length of the rods to the left of a rod from the position of its left end, we obtain point particles with the same masses on a shorter interval, and Theorem~\ref{thm:hard-point-gas} applies.

There is a similar result for particles on the circle $S^1 = \mathbb{R}/\mathbb{Z}$, where there are no walls. The particles keep their cyclic order, and we number them in this order. We lift the positions to real numbers with $x_1 \le x_2 \le \dots \le x_N \le x_1 + 1$. The lift is unique up to a common integer, except when all particles are at the same point. The total momentum $\sum_{k=1}^N m_k \dot{x}_k$ is conserved, and we assume that it is zero. Then the center of mass does not move. We consider the system up to simultaneous translations, and so we may assume that $\sum_{k=1}^N m_k x_k = 0$. For each positive energy $\sum_{k=1}^N m_k \dot{x}_k^2 = 2E$, after a change of the time scale, we obtain the unit-speed billiard flow in a bounded simplex of dimension $N-1$. For $N = 3$ this simplex is a triangle, and there are again infinitely many exceptional mass ratios. For $N \ge 4$ there is again a complete list. Recall that $\varphi^3 = 2 + \sqrt{5}$.

\begin{theorem}[Point particles on a ring]
\label{thm:ring-gas}
Let $N \ge 4$. Consider $N$ point particles on the circle $S^1$ with masses $m_1, \dots, m_N > 0$, in this cyclic order, that collide elastically and have total momentum zero. At every fixed positive energy the flow, taken modulo simultaneous translations, is weakly mixing for the Liouville measure, except when $(m_1,\dots,m_N)$ is, up to a common factor and a cyclic permutation, one of the following tuples. For these the flow is not ergodic.
\begin{enumerate}
\item[\textup{(a)}] For every $N \ge 4$, the tuple $(1,1,\dots,1)$ of equal masses.
\item[\textup{(b)}] For $N = 4$, also $(1,\varphi^3,\varphi^3,\varphi^3)$.
\item[\textup{(c)}] For $N = 5$, also $(1,\varphi^3,\varphi^3,\varphi^3,\varphi^3)$.
\end{enumerate}
\end{theorem}

Again these are exactly the masses for which the reflection group of the table is finite. This group is the symmetric group $S_N$ (type $A_{N-1}$, order $N!$) for equal masses, $H_3$ of order $120$ in \textup{(b)}, and $H_4$ of order $14400$ in \textup{(c)}.

\subsection{Flat cone manifolds}
\label{subsec:cone-manifolds}

We deduce the theorems on polytopes from a theorem about geodesic flows. Take two copies of $Q$ and glue them along corresponding facets. A path that is reflected at a facet of $Q$ now passes straight on from one copy to the other, so the billiard flow becomes a geodesic flow (Figure~\ref{fig:double}). The glued space, the \emph{double} of $Q$, is flat except along a set of codimension two.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.52\textwidth]{fig_double.pdf}
\caption{A path that is reflected at a wall of $Q$ (dashed) goes straight on into the second copy of $Q$.}
\label{fig:double}
\end{figure}

In general, a \emph{compact flat polyhedral cone manifold} of dimension $d$ is a compact metric space $M$ with a closed subset $\Sigma$ such that $M^\circ := M \setminus \Sigma$ is a connected flat Riemannian manifold and $M$ is its metric completion. We also require that every point of $\Sigma$ has a neighborhood isometric to a Euclidean cone over a compact space of dimension $d-1$, which is defined in the same way but has curvature $1$ instead of $0$. The precise inductive definition is Definition~\ref{def:cone-manifold}. For $d = 2$ these are the Euclidean cone surfaces. We always assume that $M^\circ$ is oriented.

Let $SM^\circ$ be the unit tangent bundle of $M^\circ$, with the normalized Liouville measure $\nu$. Almost every geodesic avoids $\Sigma$ for all times (Lemma~\ref{lem:full-measure-flow}), so the geodesic flow $\Psi_t$ is defined almost everywhere on $SM^\circ$ and gives unitary operators $(U_t f)(x,v) = f(\Psi_t(x,v))$ on $L^2(SM^\circ,\nu)$. For $\lambda \in \mathbb{R}$ let
\[
E_\lambda(U) := \{f \in L^2(SM^\circ,\nu) : U_t f = e^{i\lambda t} f \text{ for all } t \in \mathbb{R}\}.
\]
We fix a base point $x_0 \in M^\circ$ and an oriented orthonormal frame at $x_0$. Parallel transport along loops at $x_0$ then defines the linear holonomy group $\mathrm{Hol}(M^\circ) \subset SO(d)$.

\begin{theorem}[Eigenfunctions and weak mixing on flat cone manifolds]
\label{thm:cone-rigidity}
Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone manifold of dimension $d \ge 2$.
\begin{enumerate}
\item[\textup{(a)}] We have
\[
E_\lambda(U) = \{0\} \quad (\lambda \neq 0), \qquad
E_0(U) \;\simeq\; L^2(S^{d-1},\sigma)^{\mathrm{Hol}(M^\circ)}.
\]
The identification for $\lambda = 0$ is the isometry given by parallel transport from $x_0$.
\item[\textup{(b)}] The following three conditions are equivalent:
\begin{enumerate}
\item[\textup{(i)}] the geodesic flow $\Psi_t$ on $(SM^\circ,\nu)$ is weakly mixing;
\item[\textup{(ii)}] the geodesic flow $\Psi_t$ on $(SM^\circ,\nu)$ is ergodic;
\item[\textup{(iii)}] the closure of $\mathrm{Hol}(M^\circ)$ in $SO(d)$ acts transitively on $S^{d-1}$.
\end{enumerate}
\end{enumerate}
\end{theorem}

Part \textup{(a)} says that there is no nonzero eigenfrequency, and that an invariant function depends only on the direction and does not change when the direction is transported around a loop.

In dimension two, condition \textup{(iii)} means that the holonomy group is dense in $SO(2)$. In higher dimensions a smaller closed group can act transitively on the sphere, for example $SU(m) \subset SO(2m)$ on $S^{2m-1}$, and this is why the condition is stated in terms of transitivity.

\subsection{Idea of the proof}
\label{subsec:overview}

Let $f$ be an eigenfunction, so that $U_t f = e^{i\lambda t} f$. The first and longest step is to show that in every flat chart
\begin{equation}
\label{eq:plane-wave}
f(x,v) = c(v)\, e^{i\lambda x \cdot v}
\end{equation}
for some function $c$ of the direction alone. This is the same as $\nabla_x f = i\lambda v f$. The eigenfunction equation gives the derivative of $f$ in the direction $v$, and we have to show that the derivatives orthogonal to $v$ vanish.

To do this we fix $x$ and expand $f$ in spherical harmonics in the variable $v$, say $f = \sum_j f_j$. The derivative $X = v \cdot \nabla_x$ sends harmonics of degree $j$ to harmonics of degrees $j+1$ and $j-1$, and we write $X = X_+ + X_-$. On a flat manifold there are identities of Pestov type, which express the derivatives of $f_j$ orthogonal to $v$ through $X_+ f_j$ and $X_- f_j$. Such identities go back to Guillemin and Kazhdan \cite{GuilleminKazhdan1980} and were developed by Paternain, Salo, and Uhlmann \cite{PaternainSaloUhlmann2015,PaternainSaloUhlmann2023}.

The idea is easiest to see on a compact flat manifold without singular set, for a smooth function $f$ and $\lambda = 0$. Suppose first that $d \neq 3$. Then the identities give
\[
\|X_- f_j\| \le \|X_+ f_j\| \qquad (j \ge 2)
\]
for the norm of $L^2(SM^\circ,\nu)$. In degree $j+1$ the equation $Xf = 0$ says that $X_+ f_j = -X_- f_{j+2}$, and in degree $0$ it says that $X_- f_1 = 0$. Therefore
\[
\|X_+ f_j\| = \|X_- f_{j+2}\| \le \|X_+ f_{j+2}\| = \|X_- f_{j+4}\| \le \|X_+ f_{j+4}\| \le \cdots .
\]
These norms do not decrease, but the sum of their squares is at most $\|\nabla_x f\|^2 < \infty$. So all of them are zero, and then the identities show that the derivatives orthogonal to $v$ vanish as well. For $d = 3$ there is an additional factor $1 + O(j^{-3})$ in the first inequality. The product of these factors converges, and the conclusion is the same.

For $\lambda \neq 0$ the equation has one more term, $X_+ f_{j-1} + X_- f_{j+1} = i\lambda f_j$. We add the identities over $j$ with suitable coefficients, and what remains is
\[
\|\nabla^\perp f\|^2 + \lambda^2 \|f\|^2 \le \lambda^2 \|f\|^2,
\]
where $\nabla^\perp f$ is the part of $\nabla_x f$ that is orthogonal to $v$. So $\nabla^\perp f = 0$. In the plane, the papers \cite{Hu2026b,OpenAI2026b} use the derivative in the direction normal to $v$ instead, and this derivative commutes with $X$. For $d \ge 3$ one cannot choose a direction normal to $v$ in a way that is invariant under rotations. So in general there is no such derivative on the unit tangent bundle, and the spherical harmonics take its place.

In general $f$ is only square integrable, while this computation needs derivatives, and it needs integration by parts near the singular set $\Sigma$. As in \cite{OpenAI2026b}, we first average $f$ over orbit segments that have length $s/\varepsilon$ and keep a distance of order $\varepsilon$ from $\Sigma$, and then we smooth at the scale $\varepsilon$. Here $s$ is a small number that tends to zero at the very end. As in \cite{Hu2026,Hu2026b}, we work with two scales $\varepsilon \ll \delta$. We let the smaller one tend to zero first, and then the larger one. In this way the error at the scale $\varepsilon$, which is of order $\varepsilon$, meets a gradient at the scale $\delta$, which does not grow in the first limit. Since $\Sigma$ has codimension two, there are cutoff functions near $\Sigma$ with arbitrarily small energy, and so the integration by parts leaves no boundary term.

The second step excludes nonzero frequencies. Suppose that $\lambda \neq 0$ and $f \neq 0$. If we follow a flat chart around a loop in $M^\circ$, it comes back changed by a rigid motion $x \mapsto Rx + b$ of $\mathbb{R}^d$, where $R$ lies in the linear holonomy group. If we continue \eqref{eq:plane-wave} around the loop, we obtain a relation between $c(v)$ and $c(Rv)$ whose phase contains the translation part $b$. By averaging over the closure of the holonomy group we find a point $q_0 \in \mathbb{R}^d$ that is fixed by all these rigid motions. Therefore the distance to $q_0$ is a well-defined function on $M^\circ$, and it is bounded because $M$ is compact. But almost every geodesic unfolds to a complete straight line in $\mathbb{R}^d$, and a straight line leaves every ball. This is a contradiction.

For $\lambda = 0$, equation \eqref{eq:plane-wave} says that $f$ depends on $v$ only, and Theorem~\ref{thm:cone-rigidity} follows. For a polytope the holonomy group consists of the elements of $\Gamma(Q)$ that preserve orientation. For the two gases it remains to decide when $\Gamma(Q)$ is finite. The masses determine the angles between the facets of the table, and in dimension three and higher Coxeter's classification of finite reflection groups allows only a few angles. In this way the question becomes a short recurrence for the mass ratios, which can be solved by hand.

Section~\ref{sec:geometry} contains the geometry near the singular set, the cutoff functions, and the double of a polytope. Section~\ref{sec:pestov} contains the identities for spherical harmonics. In Section~\ref{sec:rigidity} we prove \eqref{eq:plane-wave}, and in Section~\ref{sec:cocycle} we prove Theorem~\ref{thm:cone-rigidity} and the theorems on polytopes. Section~\ref{sec:hard-point} treats the gases, and Section~\ref{sec:discussion} discusses open problems. The appendices contain the longer verifications.

\subsection{Relation to other work}
\label{subsec:relation}

After the first version of this paper appeared, we learned of an earlier preprint by Xiyu Hu \cite{Hu2026c}. Hu independently proved that the billiard flow in a convex polytope is weakly mixing whenever it is ergodic, and determined for which convex polytopes this is the case. We have revised the paper to acknowledge this work.

The present paper goes far beyond this result. Our theorems hold for every bounded polytope, including nonconvex polytopes and polytopes with cavities, and more generally for geodesic flows on flat spaces with polyhedral singularities. For point particles on a line we find every choice of masses for which the gas is not ergodic, both for three or more particles between two walls and for four or more particles on a ring with total momentum zero. We also show that almost every billiard path is uniformly distributed in its table, even when the flow is not ergodic.

More precisely, \cite{Hu2026c} contains Theorems~\ref{thm:polytope-wm} and~\ref{thm:polytope-spectrum} for convex polytopes of dimension $d \ge 3$. Our results go further in the following respects.
\begin{enumerate}
\item[\textup{(1)}] Theorems~\ref{thm:polytope-wm} and~\ref{thm:polytope-spectrum} also hold for nonconvex polytopes of dimension $d \ge 3$, including polytopes with cavities and polytopes that touch themselves.
\item[\textup{(2)}] Theorem~\ref{thm:cone-rigidity} describes all eigenfunctions on every compact oriented flat cone manifold of dimension $d \ge 3$. The doubles of convex polytopes are examples of such manifolds. In general there is no reflection group, and the holonomy group takes its place. In dimension two this theorem is due to Hu \cite{Hu2026b}.
\item[\textup{(3)}] Theorems~\ref{thm:hard-point-gas} and~\ref{thm:ring-gas} give the complete list of exceptional masses for the two gases. Between two walls, equal masses are the only exception for $N = 3$ and for every $N \ge 5$, and for $N = 4$ there are exactly twelve further mass tuples. On a ring, equal masses are the only exception for every $N \ge 6$, and up to cyclic permutation there is exactly one further tuple for $N = 4$ and one for $N = 5$. In particular, the gas with two different alternating masses between two walls is weakly mixing for every $N \ge 4$ (Corollary~\ref{cor:diatomic}). The tables of these gases are simplices. So it follows from \cite{Hu2026c} that a gas is weakly mixing if and only if its reflection group is infinite, and that for each $N$ there are only finitely many exceptional mass tuples up to scaling (upper panel of Figure~\ref{fig:mass-plane}). The tuples themselves are not listed there, except in the special case described below.
\item[\textup{(4)}] Even when the billiard flow is not ergodic, almost every orbit is uniformly distributed in the table (Theorem~\ref{thm:uniform}), and a cloud of particles fills the table (Corollary~\ref{cor:container}). For convex polytopes these statements can be deduced from Hu's theorem, although \cite{Hu2026c} does not state them.
\end{enumerate}
The first version of this paper already contained the results in \textup{(1)}, \textup{(2)}, and \textup{(3)}.

Both proofs average over long pieces of orbits, as in \cite{OpenAI2026b}, and use two smoothing scales, but they treat the directions differently. Hu considers pairs that consist of the direction $v$ and a second unit vector orthogonal to it, and rotating such a pair gives a single Fourier index in every dimension. We work on the unit tangent bundle itself and use spherical harmonics.

Hu also obtains results that are not in this paper. For each $d \ge 3$ the billiard flow in a simplex is weakly mixing for all but finitely many shapes, and the regular simplex is never an exception. There is a finite test that decides whether the billiard flow in a given convex polytope is weakly mixing. Hu also gives an example of a weakly mixing tetrahedron all of whose dihedral angles are rational multiples of $\pi$. A further corollary treats the gas between two walls when all particles but one have the same mass and the remaining particle is neither the first nor the last. For $N = 3$ this is the case $m_1 = m_3$ in Figure~\ref{fig:mass-plane}, and it includes Corollary~\ref{cor:diatomic} for three particles.

Theorem~\ref{thm:uniform} was known in some cases, and in others it follows at once from known theorems. In the plane it follows from \cite{Hu2026}, and for finite $\Gamma(Q)$ already from \cite{KerckhoffMasurSmillie1986}. For convex polytopes it can be deduced from \cite{Hu2026c}. Beck, Chen, and Yang \cite{BeckChenYang2024a} proved it for right prisms over polygons whose angles are rational multiples of $\pi$. Corollaries~\ref{cor:container} and~\ref{cor:several-particles} follow in the same way from \cite{Hu2026b} and \cite[Theorem~1.3]{ChaikaForni2026} in the plane, and from \cite{Hu2026c} for convex polytopes.

The version of Theorem~\ref{thm:uniform} for cone manifolds is Corollary~\ref{cor:uniform-geodesics}. For cone surfaces it also follows from \cite{Hu2026}. The corollary applies, for example, to manifolds that are glued from finitely many unit cubes by translations. For such manifolds of dimension three it was known that every geodesic with a rationally independent direction is dense \cite{BeckChenYang2024b}, but uniform distribution was left open in general \cite{BeckChenYang2024c}. We obtain it for almost every geodesic.

\section{Geometry near the singular set}
\label{sec:geometry}

In this section we collect what we need about the geometry of $(M,\Sigma)$. The main point is that $\Sigma$ has codimension two. Therefore the points close to $\Sigma$ form a set of small volume, almost every geodesic avoids $\Sigma$, and there are cutoff functions near $\Sigma$ with small energy. At the end of the section we describe the double of a polytope.

\subsection{Flat cone manifolds}
\label{subsec:cone-definition}

Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone $d$-manifold, as described in Section~\ref{subsec:cone-manifolds}. So $M^\circ = M \setminus \Sigma$ is a connected, oriented, flat Riemannian manifold, $M$ is its metric completion, and near every point of $\Sigma$ the space $M$ is a Euclidean cone over a compact space of dimension $d-1$ and curvature $1$ with singularities of the same kind. The precise inductive definition is Definition~\ref{def:cone-manifold}. The main example is the double of a polytope, and it is enough to keep this example in mind. For the double of a convex polyhedron in $\mathbb{R}^3$, the set $\Sigma$ consists of the edges and the vertices. For $d = 2$ the set $\Sigma$ is finite. Another example is a connected space that is glued from finitely many unit cubes by translations between pairs of facets.

Let $\pi_M : SM^\circ \to M^\circ$ be the projection, and for $E \subset M^\circ$ write $SE := \pi_M^{-1}(E) \subset SM^\circ$. The normalized Liouville measure is $d\nu = d\mu\, d\sigma$, where $d\mu = \mathrm{Vol}_d(M^\circ)^{-1}\, d\mathrm{Vol}_d$ and $\sigma$ is the normalized surface measure on $S^{d-1}$.

On any flat chart $V \subset M^\circ$ (identifying $V$ isometrically with an open subset of $\mathbb{R}^d$ and $SV \cong V \times S^{d-1}$), we denote by $\nabla_x$ the spatial gradient (at fixed parallel direction $v \in S^{d-1}$), by $X = v \cdot \nabla_x$ the geodesic vector field, and by $\nabla^\perp u := \nabla_x u - (Xu)v$ the transverse spatial gradient orthogonal to $v$.

Throughout Sections~\ref{sec:geometry}--\ref{sec:rigidity} we assume that $\Sigma \neq \emptyset$. This is no restriction, because we may always remove one point from a flat manifold (Appendix~\ref{app:empty}). Let
\[
r(x) := d_M(x,\Sigma) \qquad (x \in M)
\]
be the distance to $\Sigma$. The function $r$ is $1$-Lipschitz.

\subsection{Tubes and flat balls}
\label{subsec:tube-inj}

\begin{lemma}[Tubes and flat balls]
\label{lem:cone-geometry}
Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone $d$-manifold ($d \ge 2$) with $\Sigma \neq \emptyset$, and set $r(x) := d_M(x,\Sigma)$. Then:
\begin{enumerate}
\item[\textup{(a)}] $\mathrm{Vol}_d(M^\circ) < \infty$, and there exists $C_1 = C_1(M) > 0$ such that
\[
\mathrm{Vol}_d\bigl(\{x \in M^\circ : r(x) \le t\}\bigr) \le C_1 t^2 \qquad \text{for all } t > 0.
\]
\item[\textup{(b)}] There exists $c_0 = c_0(M) \in (0,1/2]$ such that for every $x \in M^\circ$, the open metric ball $B_M(x, c_0 r(x))$ lies in $M^\circ$ and is globally isometric (with the ambient metric $d_M$) to the Euclidean $d$-ball $B_{\mathbb{R}^d}(0, c_0 r(x))$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:tubes}. The power $t^2$ in part~(a) reflects that the singular strata have dimension at most $d-2$. Part~(b) says that around every $x \in M^\circ$ there is a flat ball whose radius is a fixed fraction of the distance from $x$ to~$\Sigma$.

\subsection{Smoothing}
\label{subsec:mollification}

At first we know only that eigenfunctions are square integrable. We therefore smooth them in the space variable, separately for each direction. Let $\zeta \in C_c^\infty(\mathbb{R}^d)$ be a nonnegative radial function with support in the unit ball and with integral $1$, and let $\zeta_\varepsilon(z) := \varepsilon^{-d} \zeta(z/\varepsilon)$. If there is a flat ball around $x$ whose radius is a few times $\varepsilon$, we put
\[
(S_\varepsilon g)(x,v) := \int_{\mathbb{R}^d} \zeta_\varepsilon(z)\, g(x - z, v)\, dz.
\]
By Lemma~\ref{lem:cone-geometry}(b) there is such a ball as soon as $r(x)$ is larger than a fixed multiple of $\varepsilon$. We fix a constant $\Lambda_1 = \Lambda_1(M)$ for which this holds at all points with $r(x) \ge (\Lambda_1 - 2)\varepsilon$. There $S_\varepsilon$ has the usual properties. It does not increase the $L^2$-norm or the supremum norm, and $\|\nabla_x S_\varepsilon g\|_2 \le C_\zeta\, \varepsilon^{-1} \|g\|_2$ with a constant $C_\zeta$. For a fixed function $g \in L^2(SM^\circ,\nu)$ we even have
\[
\varepsilon\, \|\nabla_x S_\varepsilon g\|_2 \longrightarrow 0 \qquad (\varepsilon \to 0).
\]
Since $\zeta$ is radial, $S_\varepsilon$ does not depend on the choice of the flat chart, and it commutes with $\nabla_x$, with $X$, and with rotations of $v$. The precise statements are in Lemma~\ref{lem:mollifier}.

\subsection{The geodesic flow and the cutoff functions}
\label{subsec:flow-cutoffs}

For $(x,v) \in SM^\circ$ let $\gamma_{x,v}$ be the unit-speed geodesic with initial data $(x,v)$, and let $T_+(x,v)$ and $T_-(x,v)$ in $(0,\infty]$ be the times at which it leaves $M^\circ$ in the future and in the past. If $T_+(x,v)$ is finite, then the geodesic converges to a point of $\Sigma$ as $t \uparrow T_+(x,v)$, because $M$ is compact and $M^\circ$ is flat.

\begin{lemma}[Almost every geodesic avoids the singular set]
\label{lem:full-measure-flow}
Assume $\Sigma \neq \emptyset$, let $d\nu = d\mu\, d\sigma$ be the normalized Liouville measure on $SM^\circ$, let $T_\pm(x,v) \in (0,\infty]$ be the forward and backward exit times of the unit-speed geodesic $\gamma_{x,v}(t) = \pi_M(\Psi_t(x,v))$ from $M^\circ$, and let $C_1 = C_1(M)$ be the constant of Lemma~\ref{lem:cone-geometry}(a).
\begin{enumerate}
\item[\textup{(a)}] For every $T > 0$, $\Lambda > 0$, and $\varepsilon > 0$, the set
\[
B_{\Lambda,\varepsilon}(T) := \bigl\{(x,v) \in SM^\circ : T_+(x,v) \le T, \text{ or } T_+(x,v) > T \text{ and } \exists\, t \in [0,T] \text{ with } r(\gamma_{x,v}(t)) \le \Lambda\varepsilon\bigr\}
\]
is Borel measurable and satisfies
\begin{equation}
\label{eq:bad-set-bound}
\nu\bigl(B_{\Lambda,\varepsilon}(T)\bigr) \le \frac{C_1}{\mathrm{Vol}_d(M^\circ)} (\Lambda+1)^2 (T\varepsilon + \varepsilon^2).
\end{equation}
\item[\textup{(b)}] The set $\mathcal{R} := \{(x,v) \in SM^\circ : T_+(x,v) = T_-(x,v) = \infty\}$ is a $\Psi_t$-invariant $G_\delta$ subset of $SM^\circ$ of full $\nu$-measure ($\nu(SM^\circ \setminus \mathcal{R}) = 0$). The flow $\Psi_t : \mathcal{R} \to \mathcal{R}$ preserves $\nu$ and generates a strongly continuous unitary group $(U_t u)(x,v) = u(\Psi_t(x,v))$ on $L^2(SM^\circ,\nu)$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:geodesics}, and the idea is short. Suppose that a geodesic comes within distance $\Lambda\varepsilon$ of $\Sigma$ before time $T$. Then at one of the times $0, \varepsilon, 2\varepsilon, \dots$ up to $T$ it lies in the tube $\{r \le (\Lambda+1)\varepsilon\}$. There are about $T/\varepsilon$ such times, the flow preserves $\nu$, and the volume of the tube is $O(\varepsilon^2)$. This gives part~(a), and part~(b) follows when $\varepsilon$ tends to zero.

Next we construct cutoff functions with small energy. They vanish near $\Sigma$ and are equal to $1$ outside a small neighborhood of it. With them we can integrate by parts in Section~\ref{sec:rigidity}, and no boundary term remains.

\begin{lemma}[Cutoff functions]
\label{lem:log-cutoff}
Assume $\Sigma \neq \emptyset$. There exist constants $\eta_0 = \eta_0(M) \in (0, 1/4)$ and $C_2 = C_2(M) > 0$ such that for every $\eta \in (0, \eta_0)$, there exists $\psi_\eta \in C_c^\infty(M^\circ)$ with $0 \le \psi_\eta \le 1$, $\psi_\eta \equiv 1$ on $\{r \ge \eta\}$, $\psi_\eta \equiv 0$ on $\{r \le \eta^2/8\}$, and
\begin{equation}
\label{eq:log-cutoff-energy}
\int_{M^\circ} |\nabla_x \psi_\eta|^2\, d\mathrm{Vol}_d \le \frac{C_2}{\log(1/\eta)}.
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{app:smoothing}. Up to constants, $\psi_\eta$ is a smoothed form of the function $\log(r/\eta^2)/\log(1/\eta)$, cut off at the values $0$ and $1$. The energy of this logarithmic cutoff is $O(1/\log(1/\eta))$, because by Lemma~\ref{lem:cone-geometry}(a) the tubes $\{r \le t\}$ have volume $O(t^2)$.

\subsection{The double of a polytope}
\label{subsec:double}

Let $Q \subset \mathbb{R}^d$ be a bounded polytope with connected interior $\Omega$. Suppose first that $Q$ is convex, with open facets $F_1^\circ, \dots, F_m^\circ$. Let $n_k$ be the outward unit normal of $F_k^\circ$, let $\{x : n_k \cdot x = h_k\}$ be the hyperplane that contains $F_k^\circ$, and let $\tau_k(x) = R_k x + 2 h_k n_k$ be the reflection in this hyperplane, where $R_k = I - 2 n_k n_k^{\mathsf{T}}$. We put $\widehat{Q} := Q$.

If $Q$ is not convex, it may touch itself, for example along an edge. The parts of $Q$ that meet there must be kept apart. Therefore we let $\widehat{Q}$ be the metric completion of $\Omega$, where the distance between two points is the infimum of the lengths of the paths in $\Omega$ that join them. Again $\widehat{Q}$ has finitely many open facets $F_1^\circ, \dots, F_m^\circ$ with reflections $\tau_k$ as above, and the linear parts $R_k$ generate the group $\Gamma(Q)$. The details are in Appendix~\ref{app:double}.

Fix any linear reflection $J \in O(d) \setminus SO(d)$. Set $Q^+ := \widehat{Q}$ and let $Q^- := \widehat{J(\Omega)}$ be the completion of $J(\Omega)$ (isometric to $\widehat{Q}$ via the unique isometric extension of $J : \Omega \to J(\Omega)$, still denoted $J$), each carrying the standard orientation of $\mathbb{R}^d$. Form the connected oriented flat $d$-manifold
\[
M^\circ := \Bigl(\mathrm{int}(Q^+) \cup \bigcup_{k=1}^m F_k^\circ\Bigr) \;\cup_{\{\psi_k\}}\; \Bigl(\mathrm{int}(Q^-) \cup \bigcup_{k=1}^m J(F_k^\circ)\Bigr)
\]
by gluing $Q^+$ and $Q^-$ across each open facet $F_k^\circ$ via the orientation-preserving Euclidean isometry $\psi_k := J \circ \tau_k \in SO(d) \ltimes \mathbb{R}^d$, let $M$ be the metric completion of $(M^\circ, d_{M^\circ})$, and set $\Sigma := M \setminus M^\circ$.

\begin{proposition}[The double of a polytope]
\label{prop:polytope-double}
Let $Q \subset \mathbb{R}^d$ ($d \ge 2$) be a bounded Euclidean polytope with connected nonempty interior $\Omega = \mathrm{int}(Q)$, and let $(M, \Sigma)$, $M^\circ$, $Q^\pm$, $J \in O(d) \setminus SO(d)$, and $\tau_k$ be defined as above.
\begin{enumerate}
\item[\textup{(a)}] The pair $(M,\Sigma)$ is a compact, connected, oriented flat polyhedral cone $d$-manifold (Definition~\ref{def:cone-manifold}).
\item[\textup{(b)}] On the open dense subset $SM^\circ_{\mathrm{int}} := S(\mathrm{int}(Q^+)) \sqcup S(\mathrm{int}(Q^-)) = SM^\circ \setminus S(\bigcup_{k=1}^m F_k^\circ)$, which has full $\nu$-measure, the $2$-to-$1$ folding map $\Pi : SM^\circ_{\mathrm{int}} \to \Omega \times S^{d-1}$ given by $\Pi(x^+,v) = (x,v)$ on $S(\mathrm{int}(Q^+))$ and $\Pi(y^-,w) = (J^{-1}y, J^{-1}w)$ on $S(\mathrm{int}(Q^-))$ is measure-preserving ($\Pi_*\nu = \mu_Q$) and intertwines the geodesic flow $\Psi_t$ on $SM^\circ$ with the specular billiard flow $\Phi_t$ on $Q$: $\Pi \circ \Psi_t = \Phi_t \circ \Pi$ $\nu$-a.e.
\item[\textup{(c)}] The linear holonomy group $\mathrm{Hol}(M^\circ) \subset SO(d)$ based at $x_0 \in \mathrm{int}(Q^+)$ is the index-$2$ orientation-preserving subgroup $\Gamma^+(Q) := \Gamma(Q) \cap SO(d)$.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:double}. The computations behind parts~(b) and~(c) are short. A geodesic that leaves $Q^+$ through $F_k^\circ$ with velocity $v$ enters $Q^-$ with velocity $J R_k v$, because $J R_k$ is the linear part of $\psi_k$. Folding back by $J^{-1}$ turns this into $R_k v$, which is the velocity after specular reflection at $F_k^\circ$. A loop that leaves $Q^+$ through $F_j^\circ$ and returns through $F_i^\circ$ has linear holonomy $(J R_i)^{-1} J R_j = R_i R_j$. Every pair $(i,j)$ occurs, because $\Omega$ is connected, and the products $R_i R_j$ generate $\Gamma^+(Q)$.

\section{Identities for spherical harmonics}
\label{sec:pestov}

For a function $u$ on the unit tangent bundle we want to control the derivatives in all space directions by the derivative $Xu$ along the flow. We expand $u$ in spherical harmonics in the variable $v$ and compare, degree by degree, the transverse gradient with the two parts of $Xu$. On a general Riemannian manifold such relations are the classical Pestov identities \cite{GuilleminKazhdan1980,PaternainSaloUhlmann2015,PaternainSaloUhlmann2023}. Here the curvature is zero and they take a simple explicit form. In Section~\ref{subsec:bilinear-op} we combine them into one identity for two functions, on which Section~\ref{sec:rigidity} is based.

\subsection{Raising and lowering the degree}
\label{subsec:sh-decomp}

On the unit sphere $S^{d-1}$ with normalized surface measure $\sigma$, let $L^2(S^{d-1},\sigma) = \bigoplus_{j=0}^\infty \Omega_j(S^{d-1})$ be the orthogonal decomposition into spherical harmonics of degree $j$. Let $\Delta_v$ be the spherical Laplacian. Each $\Omega_j(S^{d-1})$ is the eigenspace of $-\Delta_v$ with eigenvalue
\[
\kappa_j := j(j + d - 2) \qquad (j \ge 0).
\]
Because the transition maps of $M^\circ$ lie in $SO(d) \ltimes \mathbb{R}^d$ and $\Omega_j(S^{d-1})$ is $SO(d)$-invariant, the fiberwise orthogonal projections $P_j : L^2(SM^\circ,\nu) \to L^2(M^\circ, \Omega_j)$ onto the flat subbundle of degree-$j$ fiberwise spherical harmonics are globally well-defined on $SM^\circ$. Throughout the paper, all $L^2$ inner products $\langle u, w \rangle := \int_{SM^\circ} u\,\bar{w}\, d\nu$ are linear in the first argument and conjugate-linear in the second; likewise, $C_c^\infty(M^\circ;\Omega_j)$ and $L^2(SM^\circ; TM^\circ)$ denote sections of the flat harmonic subbundle and of $\pi_M^* TM^\circ$, respectively. We write $u = \sum_{j=0}^\infty u_j$ with $u_j := P_j u$, and adopt the convention $u_k := 0$ for $k < 0$.

In any flat chart on $M^\circ$, for $u_j \in C^\infty(M^\circ,\Omega_j)$, the function $X u_j = v \cdot \nabla_x u_j$ is a linear combination of products of degree-$1$ harmonics $v_a$ with degree-$j$ harmonics $\partial_{x_a} u_j$, hence lies in $\Omega_{j+1} \oplus \Omega_{j-1}$ (with $\Omega_{-1} := \{0\}$). We therefore have the globally well-defined splitting
\[
X u_j = X_+ u_j + X_- u_j, \qquad X_+ u_j := P_{j+1}(X u_j), \qquad X_- u_j := P_{j-1}(X u_j).
\]
Since $X^* = -X$ on $C_c^\infty(SM^\circ)$ and $P_j^* = P_j$, taking formal adjoints on $C_c^\infty(SM^\circ)$ yields
\begin{equation}
\label{eq:Xpm-adjoint}
(X_+)^* = -X_-, \qquad (X_-)^* = -X_+ \qquad \text{on } C_c^\infty(SM^\circ).
\end{equation}
Let $\nabla^v$ denote the spherical gradient on $S^{d-1}$ (taking values in $T_v S^{d-1} = v^\perp \subset \mathbb{R}^d$) and $\mathrm{div}_v$ the spherical divergence, so $(\nabla^v)^* = -\mathrm{div}_v$ on $L^2(S^{d-1},\sigma)$ and $\mathrm{div}_v \nabla^v = \Delta_v$. Recall also the transverse spatial gradient $\nabla^\perp u := \nabla_x u - (Xu)v \in T_v S^{d-1}$, which satisfies the pointwise Pythagorean identity
\begin{equation}
\label{eq:pythag}
|\nabla_x u|^2 = |Xu|^2 + |\nabla^\perp u|^2,
\end{equation}
and hence, for every $u_j \in C_c^\infty(M^\circ,\Omega_j)$ (since $X_+ u_j \perp X_- u_j$ in $L^2(S^{d-1})$),
\begin{equation}
\label{eq:mode-grad-norm}
\|\nabla_x u_j\|_2^2 = \|\nabla^\perp u_j\|_2^2 + \|X_+ u_j\|_2^2 + \|X_- u_j\|_2^2,
\end{equation}
where $\|\cdot\|_2$ denotes the $L^2(SM^\circ,\nu)$-norm (and likewise for $T_v S^{d-1}$-valued sections). We define the spatial Sobolev space
\[
H^{1,0}(SM^\circ) := \bigl\{u \in L^2(SM^\circ,\nu) : \nabla_x u \in L^2(SM^\circ; TM^\circ)\bigr\},
\]
equipped with the norm $(\|u\|_2^2 + \|\nabla_x u\|_2^2)^{1/2}$, and write $H^{1,0}(M^\circ;\Omega_j) := H^{1,0}(SM^\circ) \cap L^2(M^\circ;\Omega_j)$. Notice also that $\nabla_x u_j$ and $\nabla_x u_k$ are fiberwise orthogonal for $j \neq k$ (since each spatial derivative $\partial_{x_a} u_j$ remains in $\Omega_j$), so $\|\nabla_x u\|_2^2 = \sum_{j=0}^\infty \|\nabla_x u_j\|_2^2$ whenever $u \in H^{1,0}(SM^\circ)$.

\subsection{Pestov identities}
\label{subsec:local-pestov}

\begin{lemma}[Pestov identities for a single mode]
\label{lem:pestov-local}
Let $d \ge 2$.
\begin{enumerate}
\item[\textup{(a)}] For every $u_j \in C_c^\infty(M^\circ,\Omega_j)$ ($j \ge 0$),
\begin{equation}
\label{eq:P1}
\|\nabla^\perp u_j\|_2^2 = (2j+d-1)\|X_+ u_j\|_2^2 - (2j+d-3)\|X_- u_j\|_2^2. \tag{P1}
\end{equation}
\item[\textup{(b)}] For $d \ge 3$ and $j \ge 1$, let $\nabla^\perp u_j = \Pi_{\mathrm{grad}}(\nabla^\perp u_j) + \Pi_{\mathrm{div}=0}(\nabla^\perp u_j)$ be the fiberwise orthogonal Hodge decomposition on $T S^{d-1}$ at each fixed $x \in M^\circ$. Then, for every $u_j \in C_c^\infty(M^\circ,\Omega_j)$,
\begin{equation}
\label{eq:P2}
\|\Pi_{\mathrm{div}=0}(\nabla^\perp u_j)\|_2^2
= \frac{j(2j+d)}{j+1}\|X_+ u_j\|_2^2
- \frac{(j+d-2)(2j+d-4)}{j+d-3}\|X_- u_j\|_2^2, \tag{P2}
\end{equation}
and equivalently, dividing by the $X_-$-coefficient,
\begin{multline}
\label{eq:P3}
\left(1 - \frac{(d-4)(d-2)}{(j+1)(j+d-2)(2j+d-4)}\right)\|X_+ u_j\|_2^2 - \|X_- u_j\|_2^2 \\
= \frac{j+d-3}{(j+d-2)(2j+d-4)}\|\Pi_{\mathrm{div}=0}(\nabla^\perp u_j)\|_2^2. \tag{P3}
\end{multline}
\item[\textup{(c)}] When $d = 2$, every $u_j \in C_c^\infty(M^\circ,\Omega_j)$ satisfies
\begin{equation}
\label{eq:P2-d2}
\|X_+ u_0\|_2^2 = \tfrac{1}{2}\|\nabla_x u_0\|_2^2, \qquad
\|X_+ u_j\|_2^2 = \tfrac{1}{4}\|\nabla_x u_j\|_2^2 \;\; (j \ge 1), \qquad
\|X_+ u_j\|_2^2 = \|X_- u_j\|_2^2 \;\; (j \ge 2).
\end{equation}
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:pestov}. It starts from the commutator $\nabla^v X - X \nabla^v = \nabla^\perp$, which has no curvature term because $M^\circ$ is flat.

\begin{remark}[Positivity and weak lower semicontinuity]
\label{rem:wlsc}
For all $d \ge 3$ and $j \ge 1$, identity \eqref{eq:P3} has the form
\begin{equation}
\label{eq:P3-short}
\|X_+ u_j\|_2^2 - \|X_- u_j\|_2^2 = c_{d,j}\|\Pi_{\mathrm{div}=0}(\nabla^\perp u_j)\|_2^2 + e_{d,j}\|X_+ u_j\|_2^2
\end{equation}
with
\[
c_{d,j} := \frac{j+d-3}{(j+d-2)(2j+d-4)} > 0, \qquad
e_{d,j} := \frac{(d-4)(d-2)}{(j+1)(j+d-2)(2j+d-4)}.
\]
We have $e_{d,j} > 0$ for $d \ge 5$, and $e_{4,j} = 0$. Only for $d = 3$ is this coefficient negative, and it is small: $e_{3,j} = -r_j$ with $r_j := (2j^3 + 3j^2 - 1)^{-1}$. In this case \eqref{eq:P3-short} is the same as
\begin{equation}
\label{eq:P3-d3}
\left(1 + \frac{1}{2j^3 + 3j^2 - 1}\right)\|X_+ u_j\|_2^2 - \|X_- u_j\|_2^2
= \frac{j}{(j+1)(2j-1)}\|\Pi_{\mathrm{div}=0}(\nabla^\perp u_j)\|_2^2 \ge 0 \qquad (j \ge 1).
\end{equation}
So the right-hand side of \eqref{eq:P3-short} for $d \ge 4$, and that of \eqref{eq:P3-d3} for $d = 3$, consists of squares of $L^2$-norms with nonnegative coefficients. Inside each norm we take the first derivatives of $u_j$ in $x$ and then apply, separately for each $x$, a bounded linear map in the variable $v$. Therefore each of these terms is weakly lower semicontinuous: if $\nabla_x u_j$ converges weakly in $L^2$, then the value at the limit is at most the lower limit of the values. In Appendix~\ref{app:pestov} the identities \eqref{eq:P1}--\eqref{eq:P3} are proved for smooth functions with compact support in $M^\circ$. Lemma~\ref{lem:mode-transfer} extends them to the functions that we meet in Section~\ref{sec:rigidity}.
\end{remark}

\subsection{An identity for two functions}
\label{subsec:bilinear-op}

For a fixed $\lambda \in \mathbb{R}$ let $A := X - i\lambda$, so that the eigenfunction equation $Xu = i\lambda u$ becomes $Au = 0$. The next identity controls the derivatives $X_+ u_m$ of single modes by $Au$. It contains two functions $u$ and $\tilde{u}$, because in Section~\ref{subsec:two-radius} we smooth at two different scales.

Fix an integer $m \ge 0$. We define an operator $L_m$ on $H^{1,0}(SM^\circ)$ by
\begin{equation}
\label{eq:Lm}
(L_m u)_{j+1} := X_+ u_j - X_- u_{j+2} \quad (j \ge m), \qquad (L_m u)_k := 0 \quad (0 \le k \le m).
\end{equation}
For comparison, $(Xu)_{j+1} = X_+ u_j + X_- u_{j+2}$. The operator $L_m$ is local in $x$.

\begin{lemma}[The key identity]
\label{lem:key-identity}
Let $m \ge 0$.
\begin{enumerate}
\item[\textup{(a)}] For every measurable set $E \subset M^\circ$ and every $u \in L^2(SM^\circ)$ that lies in $H^{1,0}$ on a neighborhood of $E$, we have $\|L_m u\|_{L^2(SE)} \le \sqrt{2}\, \|\nabla_x u\|_{L^2(SE)}$.
\item[\textup{(b)}] For all $u, \tilde{u} \in C_c^\infty(SM^\circ)$, and also for all $u, \tilde{u} \in H^{1,0}(SM^\circ)$ with compact support in $SM^\circ$,
\begin{equation}
\label{eq:B1}
2 Q_m(u,\tilde{u}) = \langle Au, L_m \tilde{u} \rangle + \langle L_m u, A\tilde{u} \rangle - C_m(u,\tilde{u}), \tag{B1}
\end{equation}
where
\begin{align*}
Q_m(u,\tilde{u}) &:= \langle X_+ u_m, X_+ \tilde{u}_m \rangle + \langle X_+ u_{m+1}, X_+ \tilde{u}_{m+1} \rangle
+ \sum_{j=m+2}^\infty \bigl(\langle X_+ u_j, X_+ \tilde{u}_j \rangle - \langle X_- u_j, X_- \tilde{u}_j \rangle\bigr), \\
C_m(u,\tilde{u}) &:= i\lambda \langle X_+ u_m, \tilde{u}_{m+1} \rangle - i\lambda \langle u_{m+1}, X_+ \tilde{u}_m \rangle.
\end{align*}
In particular, $C_m(u,u) = -2\,\mathrm{Re}\langle i\lambda u_{m+1}, X_+ u_m \rangle$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:key-identity}. When we expand the two inner products in \eqref{eq:B1}, the mixed terms $\langle X_+ u_j, X_- \tilde{u}_{j+2} \rangle$ and $\langle X_- u_{j+2}, X_+ \tilde{u}_j \rangle$ cancel, because $X$ and $L_m$ contain $X_-$ with opposite signs. The terms with $\lambda$ have the form $C_j - C_{j+1}$, and their sum over $j \ge m$ is $C_m$.

\section{Eigenfunctions are plane waves}
\label{sec:rigidity}

In this section we prove the following proposition. It holds for every real $\lambda$. In Section~\ref{sec:cocycle} we then show that there is no nonzero eigenfunction with $\lambda \neq 0$.

\begin{proposition}[Eigenfunctions are plane waves]
\label{prop:transverse-rigidity}
Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone $d$-manifold ($d \ge 2$). For every $\lambda \in \mathbb{R}$ and every eigenfunction $f \in L^2(SM^\circ,\nu)$ satisfying $U_t f = e^{i\lambda t} f$ for all $t \in \mathbb{R}$, we have
\[
\nabla^\perp f = 0 \qquad \text{and} \qquad \nabla_x f = i\lambda v f
\]
in the sense of distributions on every flat chart $V \subset M^\circ$. Equivalently, on each connected flat chart $V \subset M^\circ$ (with Euclidean chart coordinates $x \in \mathbb{R}^d$), there exists $c_V \in L^2(S^{d-1},\sigma)$ such that $f(x,v) = c_V(v)\, e^{i\lambda x \cdot v}$ for $\nu$-a.e.\ $(x,v) \in SV$.
\end{proposition}

The proof has three parts. In Section~\ref{subsec:orbit-avg} we replace $f$ by functions $w_\varepsilon$ that are smooth in $x$, vanish near $\Sigma$, and nearly satisfy the same equation. In Section~\ref{subsec:two-radius} we insert two of them, with different $\varepsilon$, into the identity \eqref{eq:B1}, and we let first one $\varepsilon$ and then the other tend to zero. For the limit function $w$ this gives the identity \eqref{eq:B2} for every $m \ge 0$. In Section~\ref{subsec:closure} we sum these identities over $m$. Almost everything cancels, and what remains is $\|\nabla^\perp w\|_2^2 + \lambda^2 \|w\|_2^2 \le \lambda^2 \|w\|_2^2$. So $\nabla^\perp w = 0$, and $f$ is a limit of such functions $w$.

\subsection{Averages over orbits}
\label{subsec:orbit-avg}

Fix $\lambda \in \mathbb{R}$ and a bounded measurable eigenfunction $f \in L^\infty(SM^\circ,\nu)$ with $\|f\|_\infty \le H$ satisfying $f \circ \Psi_t = e^{i\lambda t} f$ in $L^2(SM^\circ,\nu)$ for all $t \in \mathbb{R}$. Let $A := X - i\lambda$ (formally skew-adjoint: $A^* = -A$ on $C_c^\infty(SM^\circ)$).

Let $S_\varepsilon$ be the smoothing operator and $\Lambda_1$ the constant of Section~\ref{subsec:mollification}. As in \cite{OpenAI2026b} (see also \cite{Hu2026b}), we discard the orbits that come close to $\Sigma$, average over time, and then smooth. Fix $s \in (0,1)$. For $\varepsilon \in (0,s/2)$ put $T_\varepsilon := s/\varepsilon > 2$ and
\[
G_\varepsilon := \bigl\{(x,v) \in \mathcal{R} : r(\pi_M(\Psi_t(x,v))) \ge \Lambda_1\varepsilon \text{ for all } t \in [0,T_\varepsilon]\bigr\},
\]
\[
g_\varepsilon(x,v) := \frac{1}{T_\varepsilon} \int_0^{T_\varepsilon} e^{i\lambda t}\, (f \mathbf{1}_{G_\varepsilon})\bigl(\Psi_{-t}(x,v)\bigr)\, dt, \qquad
w_\varepsilon := S_\varepsilon g_\varepsilon.
\]

\begin{lemma}[Averaged eigenfunctions]
\label{lem:orbit-avg}
Let $f$, $\lambda$, and $H$ be as above. There exists a constant $C_3 = C_3(M) > 0$ such that for all $s \in (0,1)$ and $\varepsilon \in (0,s/2)$:
\begin{enumerate}
\item[\textup{(a)}] $\nu(SM^\circ \setminus G_\varepsilon) \le C_3(s + \varepsilon^2)$;
\item[\textup{(b)}] $\mathrm{supp}(g_\varepsilon) \subset S\{r \ge \Lambda_1\varepsilon\}$, $\|g_\varepsilon\|_\infty \le H$, and $\|g_\varepsilon - f\|_2 \le \sqrt{C_3}\, H\sqrt{s + \varepsilon^2}$;
\item[\textup{(c)}] $g_\varepsilon$ has distributional derivative $A g_\varepsilon \in L^2(SM^\circ,\nu)$ given by
\[
A g_\varepsilon = \frac{1}{T_\varepsilon}\Bigl(f\mathbf{1}_{G_\varepsilon} - e^{i\lambda T_\varepsilon}(f\mathbf{1}_{G_\varepsilon}) \circ \Psi_{-T_\varepsilon}\Bigr),
\]
satisfying $\mathrm{supp}(A g_\varepsilon) \subset S\{r \ge \Lambda_1\varepsilon\}$ and $\|A g_\varepsilon\|_2 \le B\varepsilon$, where $B := 2H/s$;
\item[\textup{(d)}] $w_\varepsilon \in C_c^\infty(M^\circ; L^2(S^{d-1}))$ has $\mathrm{supp}(w_\varepsilon) \subset S\{r \ge (\Lambda_1-1)\varepsilon\}$, $\|w_\varepsilon\|_\infty \le H$, $\|\nabla_x w_\varepsilon\|_2 \le C_\zeta H/\varepsilon$, and
\[
A w_\varepsilon = S_\varepsilon(A g_\varepsilon), \qquad \|A w_\varepsilon\|_2 \le B\varepsilon.
\]
Moreover, every spherical-harmonic mode $(w_\varepsilon)_j = P_j w_\varepsilon$ belongs to $C_c^\infty(M^\circ; \Omega_j) \subset C_c^\infty(SM^\circ)$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:smoothing}. Part~(a) is Lemma~\ref{lem:full-measure-flow}(a) at time $T_\varepsilon$. In part~(c) we apply $A$ to an average over an orbit segment of length $T_\varepsilon$. Only the values at the two endpoints remain, and they are divided by $T_\varepsilon$.

\subsection{Two smoothing scales}
\label{subsec:two-radius}

The functions $w_\varepsilon$ satisfy the eigenfunction equation up to an error of order $\varepsilon$, but their gradient may be as large as $1/\varepsilon$. The product of the two is bounded, but it need not tend to zero. The bound is enough to control each mode separately: for each $m$ the norms $\|\nabla_x (w_\varepsilon)_m\|_2$ are bounded uniformly in $\varepsilon$ (Lemma~\ref{lem:single-scale}). To obtain an identity in the limit we pair two of these functions with very different scales $\varepsilon \ll \delta$. In this way each error is multiplied by the gradient of the other function. The error at scale $\varepsilon$ is multiplied by a gradient at scale $\delta$. If we keep $\delta$ fixed and let $\varepsilon$ tend to zero, then this product tends to zero. Afterwards we let $\delta$ tend to zero. In the other product the gradient is now that of $S_\delta w$ for a fixed function $w$, and $\delta$ times this gradient tends to zero.

\begin{proposition}[The limit identity]
\label{prop:B2}
Fix $s \in (0,1)$. There exist a sequence $\varepsilon_n \downarrow 0$ and a function $w \in L^\infty(SM^\circ,\nu)$ (denoted $h_s := w$ when varying $s$) such that:
\begin{enumerate}
\item[\textup{(a)}] $w_{\varepsilon_n} \rightharpoonup w$ weakly in $L^2(SM^\circ,\nu)$, $\|w\|_\infty \le H$, $\|w - f\|_2 \le \sqrt{C_3}\, H\sqrt{s}$, and $Aw = 0$ distributionally on $SM^\circ$ (in particular, $X_+ w_{j-1} + X_- w_{j+1} = i\lambda w_j$ distributionally for every $j \ge 0$, with $X_+ w_{-1} := 0$);
\item[\textup{(b)}] for every $j \ge 0$, $w_j$ has weak spatial gradient $\nabla_x w_j \in L^2(SM^\circ; TM^\circ)$ with $\nabla_x (w_{\varepsilon_n})_j \rightharpoonup \nabla_x w_j$ weakly in $L^2$, $\|X_+ w_j\|_2 \le M_s$ with a constant $M_s$ that does not depend on $j$, and $\mathrm{ess\,sup}_{x \in M^\circ} \|w_j(x,\cdot)\|_{L^2(S^{d-1},\sigma)} \le H$;
\item[\textup{(c)}] for every $m \ge 0$ the series in the following identity converges, and
\begin{equation}
\label{eq:B2}
\|X_+ w_m\|_2^2 + \|X_+ w_{m+1}\|_2^2 + \sum_{k=m+2}^\infty \bigl(\|X_+ w_k\|_2^2 - \|X_- w_k\|_2^2\bigr) = \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle. \tag{B2}
\end{equation}
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:limit}. Its main step is as follows. We put $u = w_\varepsilon$ and $\tilde{u} = w_\delta$ in \eqref{eq:B1}. The absolute value of the first term on the right-hand side is at most $\|A w_\varepsilon\|_2\, \|L_m w_\delta\|_2$. For fixed $\delta$ it tends to zero with $\varepsilon$, because $\|A w_\varepsilon\|_2 = O(\varepsilon)$. Since $A w_\delta = S_\delta(A g_\delta)$, the second term is equal to $\langle L_m(S_\delta w_\varepsilon), A g_\delta \rangle$. When $\varepsilon$ tends to zero, $w_\varepsilon$ is replaced by its weak limit $w$. The absolute value of the resulting term is at most $\sqrt{2}\, \|\nabla_x S_\delta w\|_2\, \|A g_\delta\|_2 = O(\delta\, \|\nabla_x S_\delta w\|_2)$, and this tends to zero with $\delta$, because $w$ is a fixed function in $L^2$. The third term tends to $-C_m(w,w) = 2\,\mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle$. The left-hand side of \eqref{eq:B2} is the expression $Q_m(w,w)$. To pass to the weak limit there, we use \eqref{eq:P3-short} to write $Q_m$ in terms of squares of norms.

\subsection{Cancellation between the modes}
\label{subsec:closure}

The function $w = h_s$ need not vanish near $\Sigma$. With the cutoff functions of Lemma~\ref{lem:log-cutoff} we can nevertheless apply the identities of Section~\ref{sec:pestov} to every single mode $w_j$. For this we need only the bounds of Proposition~\ref{prop:B2}(b). In particular, we do not assume at this point that $w \in H^{1,0}(SM^\circ)$.

\begin{lemma}[Approximation of a single mode]
\label{lem:mode-transfer}
Let $j \ge 0$, and let $u \in H^{1,0}(M^\circ; \Omega_j)$ satisfy $\mathrm{ess\,sup}_{x \in M^\circ} \|u(x,\cdot)\|_{L^2(S^{d-1},\sigma)} \le H < \infty$. Then there exists a sequence $u^{(n)} \in C_c^\infty(M^\circ; \Omega_j)$ converging to $u$ strongly in $H^{1,0}(SM^\circ)$ (i.e., $u^{(n)} \to u$ and $\nabla_x u^{(n)} \to \nabla_x u$ in $L^2$). Consequently, the modes $(w_j)_{j \ge 0}$ of $w = h_s$ satisfy:
\begin{enumerate}
\item[\textup{(a)}] all identities of Lemma~\ref{lem:pestov-local}, with $u_j = w_j$;
\item[\textup{(b)}] for every $m \ge 0$, the relation $\langle w_{m+1}, X_+ w_m \rangle = -\langle X_- w_{m+1}, w_m \rangle$, and hence
\begin{equation}
\label{eq:mode-ibp}
\mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle = \mathrm{Re}\langle i\lambda w_m, X_- w_{m+1} \rangle \qquad (\forall m \ge 0).
\end{equation}
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:smoothing}. The approximating functions are $S_\tau(\psi_\eta u)$ with small $\eta$ and much smaller $\tau$. The cutoff adds the term $(\nabla_x \psi_\eta) u$ to the gradient. Its norm is at most $H \|\nabla_x \psi_\eta\|_{L^2(M^\circ,\mu)}$, and this tends to zero by Lemma~\ref{lem:log-cutoff}.

\begin{lemma}[The sum over the modes]
\label{lem:finite-M-rhs}
For $w = h_s$ and every integer $J \ge 0$,
\begin{equation}
\label{eq:finite-M-rhs}
2\sum_{m=0}^J \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle
= \lambda^2 \sum_{j=0}^J \|w_j\|_2^2 + \mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle.
\end{equation}
In particular, at $m = 0$,
\begin{equation}
\label{eq:m0-rhs}
\mathrm{Re}\langle i\lambda w_1, X_+ w_0 \rangle = \lambda^2 \|w_0\|_2^2 = \|X_- w_1\|_2^2.
\end{equation}
\end{lemma}

\begin{proof}
Applying \eqref{eq:mode-ibp} to each $m = 0,\dots,J$ and shifting the index $j = m+1$ in the first sum gives
\begin{align*}
2\sum_{m=0}^J \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle
&= \sum_{m=0}^J \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle + \sum_{m=0}^J \mathrm{Re}\langle i\lambda w_m, X_- w_{m+1} \rangle \\
&= \mathrm{Re}\langle i\lambda w_0, X_- w_1 \rangle + \sum_{j=1}^J \mathrm{Re}\langle i\lambda w_j,\, X_+ w_{j-1} + X_- w_{j+1} \rangle \\
&\qquad + \mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle.
\end{align*}
Since $X_- w_1 = i\lambda w_0$ and $X_+ w_{j-1} + X_- w_{j+1} = i\lambda w_j$ for every $j \ge 1$ (Proposition~\ref{prop:B2}(a)), each summand equals $\lambda^2 \|w_j\|_2^2$, proving \eqref{eq:finite-M-rhs}. Setting $m = 0$ in \eqref{eq:mode-ibp} gives $\mathrm{Re}\langle i\lambda w_1, X_+ w_0 \rangle = \mathrm{Re}\langle i\lambda w_0, X_- w_1 \rangle = \lambda^2 \|w_0\|_2^2 = \|X_- w_1\|_2^2$, proving \eqref{eq:m0-rhs}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transverse-rigidity}]
For any $f \in L^2(SM^\circ,\nu)$ satisfying $f \circ \Psi_t = e^{i\lambda t} f$ in $L^2(\nu)$ for all $t \in \mathbb{R}$, we have $|f| \circ \Psi_t = |f|$ a.e., so the bounded truncations $f_N := f \mathbf{1}_{\{|f| \le N\}} \in L^\infty(SM^\circ,\nu)$ also satisfy $f_N \circ \Psi_t = e^{i\lambda t} f_N$. Since $f_N \to f$ strongly in $L^2(\nu)$, establishing $\nabla_x f_N = i\lambda v f_N$ distributionally for all $N$ immediately passes to $\nabla_x f = i\lambda v f$ (and hence $\nabla^\perp f = 0$) as $N \to \infty$. We therefore assume $f \in L^\infty(SM^\circ,\nu)$ with $\|f\|_\infty \le H$.

Fix $s \in (0,1)$ and let $w = h_s$ be the limit from Proposition~\ref{prop:B2}. We prove $\nabla_x w \in L^2(SM^\circ)$ and $\nabla^\perp w = 0$.

\emph{Case 1: Dimension $d = 2$.} By \eqref{eq:B2} and Lemma~\ref{lem:mode-transfer}(a) ($\|\nabla_x w_0\|_2^2 = 2\|X_+ w_0\|_2^2$ and $\|\nabla_x w_j\|_2^2 = 4\|X_+ w_j\|_2^2$ for $j \ge 1$, and $\|X_+ w_j\|_2 = \|X_- w_j\|_2$ for $j \ge 2$), every $m \ge 0$ satisfies $\|X_+ w_m\|_2^2 + \|X_+ w_{m+1}\|_2^2 = \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle$. Multiplying by $2$, summing over $m = 0,\dots,J$, and applying \eqref{eq:finite-M-rhs} gives
\[
\sum_{j=0}^J \|\nabla_x w_j\|_2^2 + 2\|X_+ w_{J+1}\|_2^2
= \lambda^2 \sum_{j=0}^J \|w_j\|_2^2 + \mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle.
\]
Dropping $2\|X_+ w_{J+1}\|_2^2 \ge 0$ and letting $J \to \infty$, since $|\mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle| \le |\lambda| M_s \|w_{J+1}\|_2 \to 0$ (as $\sum_j \|w_j\|_2^2 = \|w\|_2^2 < \infty$), we obtain $\sum_{j=0}^\infty \|\nabla_x w_j\|_2^2 \le \lambda^2 \|w\|_2^2 < \infty$. Hence $\nabla_x w \in L^2(SM^\circ; TM^\circ)$, and \eqref{eq:pythag} with $Xw = i\lambda w$ gives
\[
\|\nabla^\perp w\|_2^2 + \lambda^2 \|w\|_2^2 = \|\nabla_x w\|_2^2 = \sum_{j=0}^\infty \|\nabla_x w_j\|_2^2 \le \lambda^2 \|w\|_2^2 \implies \|\nabla^\perp w\|_2 = 0.
\]

\emph{Case 2: Dimension $d \ge 3$.} Put $a_k := \|X_+ w_k\|_2^2$ and $b_k := \|X_- w_k\|_2^2$ ($b_0 := 0$). We add the identities \eqref{eq:B2} so that $a_k$ and $b_k$ get the coefficients that they have in \eqref{eq:P1}. Let \eqref{eq:B2}$_m$ be the identity \eqref{eq:B2} for the index $m$. The right combination is
\[
2\sum_{m=0}^J \eqref{eq:B2}_m + (d-3)\,\eqref{eq:B2}_0 .
\]
The term $a_k$ occurs in \eqref{eq:B2}$_m$ for $m \le k$, and $b_k$ occurs for $m \le k-2$. So for $2 \le k \le J$ the coefficient of $a_k$ is $2k+d-1$, and that of $b_k$ is $-(2k+d-3)+2$. By \eqref{eq:P1} these terms add up to $\|\nabla^\perp w_k\|_2^2 + 2 b_k$. The right-hand side is given by Lemma~\ref{lem:finite-M-rhs}. For $d \ge 4$ the terms with $k > J$ are nonnegative, and for $d = 3$ their negative part tends to zero as $J \to \infty$. In the limit we obtain
\begin{equation}
\label{eq:step-B}
\sum_{k=0}^\infty \|\nabla^\perp w_k\|_2^2 + 2\sum_{k=1}^\infty b_k \le \lambda^2 \|w\|_2^2 < \infty.
\end{equation}
The details are in Appendix~\ref{app:mode-sum}.

It remains to bound the sum of the $a_k$. We use the identity \eqref{eq:B2} for $m = 0$ once more. By \eqref{eq:m0-rhs} it says that
\[
a_0 + a_1 + \sum_{k=2}^\infty (a_k - b_k) = b_1.
\]
Since $\sum_{k=2}^\infty b_k < \infty$ by \eqref{eq:step-B} and $\sum_{k=2}^\infty (a_k - b_k)$ converges, adding $\sum_{k=2}^\infty b_k$ to both sides yields $\sum_{k=0}^\infty a_k = \sum_{k=1}^\infty b_k < \infty$. Combining this with \eqref{eq:mode-grad-norm} and \eqref{eq:step-B} gives
\[
\sum_{k=0}^\infty \|\nabla_x w_k\|_2^2
= \sum_{k=0}^\infty \|\nabla^\perp w_k\|_2^2 + \sum_{k=0}^\infty (a_k + b_k)
= \sum_{k=0}^\infty \|\nabla^\perp w_k\|_2^2 + 2\sum_{k=1}^\infty b_k \le \lambda^2 \|w\|_2^2 < \infty.
\]
Thus $\nabla_x w \in L^2(SM^\circ; TM^\circ)$ with $\|\nabla_x w\|_2^2 = \sum_{k=0}^\infty \|\nabla_x w_k\|_2^2$. Since $|\nabla_x w|^2 = |Xw|^2 + |\nabla^\perp w|^2$ and $Xw = i\lambda w$, we obtain
\[
\|\nabla^\perp w\|_2^2 + \lambda^2 \|w\|_2^2 = \|\nabla_x w\|_2^2 \le \lambda^2 \|w\|_2^2 \implies \|\nabla^\perp w\|_2 = 0.
\]

\emph{End of the proof.}
In every dimension $d \ge 2$, every $h_s = w$ satisfies $\nabla^\perp h_s = 0$ and $X h_s = i\lambda h_s$, hence $\nabla_x h_s = i\lambda v h_s$ distributionally on $SM^\circ$. Since $\|h_s - f\|_2 \le \sqrt{C_3}\, H\sqrt{s} \to 0$ strongly in $L^2(SM^\circ,\nu)$ as $s \downarrow 0$, testing against any $\Theta \in C_c^\infty(SM^\circ; TM^\circ)$ gives $-\langle f, \mathrm{div}_x \Theta \rangle = \lim_{s \downarrow 0} \langle i\lambda v h_s, \Theta \rangle = \langle i\lambda v f, \Theta \rangle$. Thus $\nabla_x f = i\lambda v f$ and $\nabla^\perp f = 0$ distributionally on every flat chart $V \subset M^\circ$.
\end{proof}

\section{Holonomy and reflection groups}
\label{sec:cocycle}

By Proposition~\ref{prop:transverse-rigidity} an eigenfunction is a plane wave in every flat chart. We now follow such a function around loops. For $\lambda \neq 0$ a nonzero eigenfunction would lead to a point of $\mathbb{R}^d$ that is fixed by all rigid motions that come from loops, and this is impossible because $M$ is compact. For $\lambda = 0$ only functions of the direction remain. This proves Theorem~\ref{thm:cone-rigidity}. Then we determine when a group generated by reflections is dense in $O(d)$, and we deduce Theorems~\ref{thm:uniform}, \ref{thm:polytope-wm}, and~\ref{thm:polytope-spectrum}.

\subsection{The absence of nonzero frequencies}
\label{subsec:cone-wm}

Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone $d$-manifold ($d \ge 2$). Fix a base point $x_0 \in M^\circ$ with an oriented orthonormal frame $F_0$, let $\widetilde{M^\circ}$ be the universal cover of $M^\circ$, and let $\mathrm{dev} : \widetilde{M^\circ} \to \mathbb{R}^d$ be the oriented flat developing map (a local isometry) with affine holonomy homomorphism
\[
\mathrm{hol}_{\mathrm{aff}} : \pi_1(M^\circ, x_0) \to SO(d) \ltimes \mathbb{R}^d, \qquad \mathrm{dev}(\gamma \cdot z) = R_\gamma \mathrm{dev}(z) + t_\gamma.
\]
Here the group law on $O(d) \ltimes \mathbb{R}^d$ is $(R_1, t_1)(R_2, t_2) = (R_1 R_2, R_1 t_2 + t_1)$ with inverse $(R, t)^{-1} = (R^{-1}, -R^{-1} t)$, and $\mathrm{Hol}(M^\circ) := \{R_\gamma : \gamma \in \pi_1(M^\circ, x_0)\} \subset SO(d)$ is the linear holonomy group.

In a flat chart an eigenfunction has the form $c(v)\, e^{i\lambda x \cdot v}$. A loop in $M^\circ$ changes the chart by a rigid motion, and this gives a relation between $c(v)$ and $c(R^{-1}v)$. The next lemma shows that for $\lambda \neq 0$ such relations are possible only if all these rigid motions have a common fixed point.

\begin{lemma}[Cocycles in orthogonal groups]
\label{lem:haar-cocycle}
Let $d \ge 2$, let $\widetilde{\Gamma} \subset O(d) \ltimes \mathbb{R}^d$ be any subgroup with linear projection $\Gamma := \{R : (R,t) \in \widetilde{\Gamma}\} \subset O(d)$ and compact closure $G := \overline{\Gamma} \subset O(d)$. Suppose $c \in L^2(S^{d-1},\sigma)$ is not $\sigma$-a.e.\ zero and $\lambda \in \mathbb{R}$ satisfies
\begin{equation}
\label{eq:cocycle-eq}
c(v) = c(R^{-1} v)\, e^{-i\lambda t \cdot v} \qquad \text{for every } (R,t) \in \widetilde{\Gamma} \text{ and } \sigma\text{-a.e. } v \in S^{d-1}.
\end{equation}
Then:
\begin{enumerate}
\item[\textup{(a)}] There exists $p_0 \in \mathbb{R}^d$ such that $\lambda t = (I - R) p_0$ for every $(R,t) \in \widetilde{\Gamma}$.
\item[\textup{(b)}] If $\lambda \neq 0$, then $q_0 := p_0/\lambda \in \mathbb{R}^d$ is a common fixed point of the entire affine group $\widetilde{\Gamma}$: $R q_0 + t = q_0$ for every $(R,t) \in \widetilde{\Gamma}$.
\item[\textup{(c)}] If $\lambda = 0$ and $G$ acts transitively on $S^{d-1}$, then $c(v)$ is constant $\sigma$-a.e.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:groups}. For $\lambda \neq 0$ the idea is as follows. The function $c$ sees the translation $t$ only through the phase $e^{-i\lambda t \cdot v}$. Since $c$ is not zero, $R$ determines $\lambda t$, and $\lambda t$ depends continuously on $R$. So $R \mapsto \lambda t$ extends to a continuous $1$-cocycle on the compact group $G$. Its average over $G$ is $p_0$, and $p_0/\lambda$ is the common fixed point.

We also recall the well-known fact that a flow without nonconstant eigenfunctions is weakly mixing.

\begin{lemma}[Eigenfunctions and weak mixing]
\label{lem:wm-spectral}
Let $U_t$ be a strongly continuous unitary Koopman group on $L^2(\mathcal{X},\mathfrak{m})$ associated with a measure-preserving flow $T_t$ on a probability space $(\mathcal{X},\mathfrak{m})$. If, for every $\lambda \in \mathbb{R}$, every $f \in L^2(\mathcal{X},\mathfrak{m})$ satisfying $U_t f = e^{i\lambda t} f$ for all $t \in \mathbb{R}$ is constant $\mathfrak{m}$-a.e., then $T_t$ is weakly mixing (i.e., $T_t \times T_t$ is ergodic on $(\mathcal{X} \times \mathcal{X}, \mathfrak{m} \otimes \mathfrak{m})$).
\end{lemma}

The proof uses the Hilbert--Schmidt operator of an invariant kernel and is in Appendix~\ref{app:groups}.

\begin{proof}[Proof of Theorem~\ref{thm:cone-rigidity}]
\emph{Proof of (a):} At $\lambda = 0$, if $f \in E_0(U)$, then Proposition~\ref{prop:transverse-rigidity} gives $\nabla_x f = 0$ distributionally on every flat chart $V \subset M^\circ$. Pairing $\nabla_x f = 0$ with $\varphi(x)\overline{Y_\alpha(v)}$ for an orthonormal spherical-harmonic basis $\{Y_\alpha\}$ of $L^2(S^{d-1},\sigma)$ shows each harmonic coefficient of $f$ is locally constant on $M^\circ$, so $f$ is locally parallel: on every connected flat chart $V \subset M^\circ$, $f(x,v) = c_V(v)$ a.e. Parallel continuation from $x_0$ identifies $f$ with a single profile $c \in L^2(S^{d-1},\sigma)$ satisfying $c(R_\gamma v) = c(v)$ a.e.\ for all $\gamma \in \pi_1(M^\circ, x_0)$, i.e., $c \in L^2(S^{d-1},\sigma)^{\mathrm{Hol}(M^\circ)}$. Conversely, every $c \in L^2(S^{d-1},\sigma)^{\mathrm{Hol}(M^\circ)}$ extends uniquely by parallel transport to a globally well-defined $U_t$-invariant function in $L^2(SM^\circ,\nu)$ of the same norm.

Now let $\lambda \neq 0$ and suppose $f \in E_\lambda(U)$ is nonzero. Replacing $f$ by $f/(1+|f|)$ (which still lies in $E_\lambda(U) \setminus \{0\}$ since $|f|$ is $U_t$-invariant), we may assume $f \in L^\infty(SM^\circ,\nu) \setminus \{0\}$. By Proposition~\ref{prop:transverse-rigidity}, $\nabla_x f = i\lambda v f$ distributionally on $M^\circ$. Lifting $f$ to $\tilde{f} \in L^\infty(S\widetilde{M^\circ})$ via the global parallelization $S\widetilde{M^\circ} \cong \widetilde{M^\circ} \times S^{d-1}$ induced by $d\,\mathrm{dev}$, the function $e^{-i\lambda \mathrm{dev}(z)\cdot v} \tilde{f}(z,v)$ has vanishing spatial gradient on the connected manifold $\widetilde{M^\circ}$, hence agrees a.e.\ with a single nonzero function $c \in L^\infty(S^{d-1},\sigma)$:
\[
\tilde{f}(z,v) = c(v)\, e^{i\lambda \mathrm{dev}(z) \cdot v} \qquad \text{a.e. on } \widetilde{M^\circ} \times S^{d-1}.
\]
Deck invariance $\tilde{f}(\gamma \cdot z, R_\gamma v) = \tilde{f}(z,v)$ for all $\gamma \in \pi_1(M^\circ, x_0)$ yields
\[
c(R_\gamma v)\, e^{i\lambda (R_\gamma \mathrm{dev}(z) + t_\gamma) \cdot (R_\gamma v)} = c(v)\, e^{i\lambda \mathrm{dev}(z) \cdot v}
\implies c(v) = c(R_\gamma v)\, e^{i\lambda (R_\gamma^{-1} t_\gamma) \cdot v}.
\]
Replacing $\gamma$ by $\gamma^{-1}$ (which has $\mathrm{hol}_{\mathrm{aff}}(\gamma^{-1}) = (R_\gamma^{-1}, -R_\gamma^{-1} t_\gamma)$) gives \eqref{eq:cocycle-eq} for the affine holonomy group $\widetilde{\Gamma} := \mathrm{hol}_{\mathrm{aff}}(\pi_1(M^\circ, x_0))$. By Lemma~\ref{lem:haar-cocycle}(b), there exists $q_0 \in \mathbb{R}^d$ fixed by every $\mathrm{hol}_{\mathrm{aff}}(\gamma)$: $R_\gamma q_0 + t_\gamma = q_0$ for all $\gamma \in \pi_1(M^\circ, x_0)$. Consequently, the function $\widetilde{D}(z) := |\mathrm{dev}(z) - q_0|$ on $\widetilde{M^\circ}$ is $\pi_1(M^\circ, x_0)$-invariant:
\[
\widetilde{D}(\gamma \cdot z) = |R_\gamma \mathrm{dev}(z) + (I - R_\gamma)q_0 - q_0| = |R_\gamma(\mathrm{dev}(z) - q_0)| = \widetilde{D}(z),
\]
so $\widetilde{D}$ descends to a well-defined continuous function $D : M^\circ \to [0,\infty)$. Since $(M, d_M)$ is compact and is the metric completion of $(M^\circ, d_{M^\circ})$, every $x \in M^\circ$ can be joined to $x_0$ by a piecewise smooth path in $M^\circ$ of length at most $\mathrm{diam}(M) + 1$. Because $\mathrm{dev}$ is a local isometry, $D$ is uniformly bounded:
\[
D(x) \le D(x_0) + \mathrm{diam}(M) + 1 \qquad \text{for all } x \in M^\circ.
\]
On the other hand, by Lemma~\ref{lem:full-measure-flow}(b), there exists a unit-speed geodesic $\gamma : \mathbb{R} \to M^\circ$ defined for all $t \in \mathbb{R}$ without meeting $\Sigma$. Lifting $\gamma$ to $\tilde{\gamma} : \mathbb{R} \to \widetilde{M^\circ}$, its development is a unit-speed straight line $\mathrm{dev}(\tilde{\gamma}(t)) = y_0 + t v$ ($|v| = 1$) in $\mathbb{R}^d$, giving
\[
D(\gamma(t)) = |y_0 - q_0 + tv| \ge |t| - |y_0 - q_0| \longrightarrow +\infty \qquad \text{as } t \to \infty,
\]
contradicting the boundedness of $D$. Thus $E_\lambda(U) = \{0\}$ for every $\lambda \neq 0$, completing (a).

\emph{Proof of (b):} The implication $\textup{(i)} \Rightarrow \textup{(ii)}$ is immediate. For $\textup{(ii)} \Leftrightarrow \textup{(iii)}$, by (a) and strong continuity of $O(d)$ on $L^2(S^{d-1},\sigma)$, the invariant space is $E_0(U) \simeq L^2(S^{d-1},\sigma)^G$ where $G := \overline{\mathrm{Hol}(M^\circ)} \subset SO(d)$. Since $G$ is compact, its orbits on $S^{d-1}$ are closed: if $G$ is not transitive on $S^{d-1}$, then $v \mapsto d_{S^{d-1}}(v, G \cdot v_0)$ is a nonconstant continuous $G$-invariant function, so $\Psi_t$ is not ergodic; conversely, if $G$ acts transitively on $S^{d-1}$, Lemma~\ref{lem:haar-cocycle}(c) shows $L^2(S^{d-1},\sigma)^G = \mathbb{C} 1$, so $\Psi_t$ is ergodic. Finally, $\textup{(ii)} \Rightarrow \textup{(i)}$ follows immediately from (a) and Lemma~\ref{lem:wm-spectral}: since $E_\lambda(U) = \{0\}$ for all $\lambda \neq 0$ and $E_0(U) = \mathbb{C} 1$, every eigenfunction is constant, hence $\Psi_t$ is weakly mixing.
\end{proof}

\begin{corollary}[Uniform distribution of geodesics]
\label{cor:uniform-geodesics}
Let $(M,\Sigma)$ be a compact, connected, oriented flat polyhedral cone $d$-manifold ($d \ge 2$). For $\nu$-almost every $(x,v) \in SM^\circ$ the geodesic with initial data $(x,v)$ is uniformly distributed in $M$, that is,
\[
\lim_{T \to \infty} \frac{1}{T} \int_0^T \phi\bigl(\pi_M(\Psi_t(x,v))\bigr)\, dt = \int_{M^\circ} \phi\, d\mu
\qquad \text{for every } \phi \in C(M).
\]
\end{corollary}

\begin{proof}
Let $\phi \in C(M)$, and let $\bar\phi := \int_{M^\circ} \phi\, d\mu$. By Birkhoff's theorem the time averages of $\phi \circ \pi_M$ converge $\nu$-a.e.\ to the orthogonal projection of $\phi \circ \pi_M$ onto $E_0(U)$. We show that this projection is the constant $\bar\phi$. Constants lie in $E_0(U)$, so it is enough that $\phi \circ \pi_M - \bar\phi$ is orthogonal to every $f \in E_0(U)$. By Theorem~\ref{thm:cone-rigidity}(a), $f$ arises from a function $c \in L^2(S^{d-1},\sigma)$ by parallel transport. Parallel transport acts on the unit spheres by rotations, which preserve $\sigma$. Hence $\int f(x,\cdot)\, d\sigma = \int c\, d\sigma$ for almost every $x$, and
\[
\langle \phi \circ \pi_M - \bar\phi,\, f \rangle = \int_{M^\circ} (\phi - \bar\phi)\, d\mu \cdot \int_{S^{d-1}} \overline{c}\, d\sigma = 0.
\]
Since $M$ is a compact metric space, $C(M)$ contains a countable dense set. Outside a single null set the limit formula holds for all functions of this set, and therefore for all $\phi \in C(M)$.
\end{proof}

\subsection{Reflection groups and billiards}
\label{sec:reflections}

The following criterion for reflection groups is classical, see \cite{EatonPerlman1977}. Appendix~\ref{app:groups} contains a short proof.

\begin{theorem}[Dense reflection groups]
\label{thm:reflection-density}
Let $d \ge 2$, let $S \subset S^{d-1}$ be a subset of unit vectors, and let $\Gamma := \langle r_u : u \in S \rangle \subset O(d)$ be the subgroup generated by the hyperplane reflections $r_u := I - 2 u u^{\mathsf{T}}$. Then $\Gamma$ is dense in $O(d)$ if and only if $\Gamma$ is infinite and acts irreducibly on $\mathbb{R}^d$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:polytope-wm} and~\ref{thm:polytope-spectrum}]
Let $(M,\Sigma)$ be the oriented flat double of $Q$ constructed in Proposition~\ref{prop:polytope-double}, with $2$-to-$1$ measure-preserving folding map $\Pi : SM^\circ_{\mathrm{int}} \to \Omega \times S^{d-1}$ (defined on the open dense subset $SM^\circ_{\mathrm{int}} = S(\mathrm{int}(Q^+)) \sqcup S(\mathrm{int}(Q^-))$ of full $\nu$-measure) intertwining $\Psi_t$ with $\Phi_t$ and linear holonomy $\mathrm{Hol}(M^\circ) = \Gamma^+(Q) := \Gamma(Q) \cap SO(d)$. Let $\iota : SM^\circ_{\mathrm{int}} \to SM^\circ_{\mathrm{int}}$ be the deck involution exchanging $\mathrm{int}(Q^+)$ and $\mathrm{int}(Q^-)$ ($\iota(x^+,v) = (J(x)^-, Jv)$), so that $\Pi^*$ identifies $L^2(Q \times S^{d-1}, \mu_Q)$ isometrically with the $\iota$-invariant subspace of $L^2(SM^\circ,\nu)$.

\emph{Proof of Theorem~\ref{thm:polytope-spectrum}:} If $F \in L^2(Q \times S^{d-1}, \mu_Q)$ satisfies $F \circ \Phi_t = e^{i\lambda t} F$ for all $t \in \mathbb{R}$, then its lift $f := F \circ \Pi \in L^2(SM^\circ,\nu)$ satisfies $U_t f = e^{i\lambda t} f$ and $f \circ \iota = f$. When $\lambda \neq 0$, Theorem~\ref{thm:cone-rigidity}(a) gives $f = 0$, hence $F = 0$. When $\lambda = 0$, Theorem~\ref{thm:cone-rigidity}(a) shows $f$ is locally parallel on $M^\circ$; restricting to the connected chart $\mathrm{int}(Q^+)$ gives $F(x,v) = c(v)$ a.e.\ for some $c \in L^2(S^{d-1},\sigma)$. Crossing each open facet $F_k^\circ$ via $\psi_k = J \circ \tau_k$ and using $f \circ \iota = f$ gives $c(R_k v) = c(v)$ a.e.\ for every facet $k = 1,\dots,m$, so $c \in L^2(S^{d-1},\sigma)^{\Gamma(Q)}$. Conversely, every $c \in L^2(S^{d-1},\sigma)^{\Gamma(Q)}$ defines a billiard-invariant function $F(x,v) := c(v)$.

\emph{Proof of Theorem~\ref{thm:polytope-wm}:} We show that the following four conditions are equivalent: \textup{(i)}~$\Phi_t$ is weakly mixing; \textup{(ii)}~$\Phi_t$ is ergodic; \textup{(iii)}~$\Gamma(Q)$ is dense in $O(d)$; \textup{(iv)}~$\Gamma(Q)$ is infinite and acts irreducibly on $\mathbb{R}^d$. The implication $\textup{(i)} \Rightarrow \textup{(ii)}$ is immediate, and $\textup{(iv)} \Leftrightarrow \textup{(iii)}$ is Theorem~\ref{thm:reflection-density}. For $\textup{(ii)} \Rightarrow \textup{(iv)}$: if $\Gamma(Q)$ is finite, $v \mapsto d_{S^{d-1}}(v, \Gamma(Q) \cdot v_0)$ is a nonconstant $\Gamma(Q)$-invariant continuous function on $S^{d-1}$; if $\Gamma(Q)$ preserves a proper nonzero subspace $V \subsetneq \mathbb{R}^d$, then $v \mapsto \|\mathrm{Proj}_V(v)\|^2$ is a nonconstant $\Gamma(Q)$-invariant function on $S^{d-1}$; in either case Theorem~\ref{thm:polytope-spectrum}(b) gives a nonconstant billiard-invariant function, so $\Phi_t$ is not ergodic. Finally, for $\textup{(iii)} \Rightarrow \textup{(i)}$: if $\overline{\Gamma(Q)} = O(d)$, choose any facet reflection $R_1 \in \Gamma(Q)$ ($\det R_1 = -1$). Then $\Gamma(Q) = \Gamma^+(Q) \sqcup R_1 \Gamma^+(Q)$, so taking closures gives $O(d) = \overline{\Gamma^+(Q)} \sqcup R_1 \overline{\Gamma^+(Q)}$ (disjoint by determinant $\pm 1$), whence $\overline{\mathrm{Hol}(M^\circ)} = \overline{\Gamma^+(Q)} = SO(d)$, which acts transitively on $S^{d-1}$. By Theorem~\ref{thm:cone-rigidity}(b), $\Psi_t$ is weakly mixing on $(SM^\circ,\nu)$. Since $(Q \times S^{d-1}, \mu_Q, \Phi_t)$ is a measure-preserving factor of $(SM^\circ,\nu,\Psi_t)$ via $\Pi$, $\Phi_t$ is also weakly mixing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Let $(M,\Sigma)$ be the double of $Q$. The folding map extends to a continuous map $M \to Q$. If we compose it with a function $\phi \in C(Q)$, we obtain a continuous function on $M$, and its mean over $M$ is the mean of $\phi$ over $Q$. By Proposition~\ref{prop:polytope-double}(b), almost every billiard orbit is the image of a geodesic of $M$ under the folding map. So the claim follows from Corollary~\ref{cor:uniform-geodesics}.
\end{proof}

Since there are no nonzero eigenfrequencies, Theorem~\ref{thm:uniform} extends to several particles. Again there is no condition on $\Gamma(Q)$.

\begin{corollary}[Several particles]
\label{cor:several-particles}
Let $Q \subset \mathbb{R}^d$ ($d \ge 2$) be a bounded polytope with connected interior, and let $k \ge 1$. For almost every choice of $k$ initial states, the positions $(x_1(t), \dots, x_k(t))$ of $k$ particles that move in $Q$ without interacting are uniformly distributed in $Q^k$.
\end{corollary}

\begin{proof}
Let $Y := Q \times S^{d-1}$, and let $U_t F := F \circ \Phi_t$ for $F \in L^2(Y,\mu_Q)$. We show by induction on $k$ that every square integrable invariant function of the product flow on $Y^k$ depends only on the velocities $v_1, \dots, v_k$. For $k = 1$ this is Theorem~\ref{thm:polytope-spectrum}(b).

Let $k \ge 2$, and let $K \in L^2(Y^{k-1} \times Y)$ be invariant. The Hilbert--Schmidt operator $(Th)(z) := \int_Y K(z,y)\, h(y)\, d\mu_Q(y)$ from $L^2(Y)$ to $L^2(Y^{k-1})$ intertwines the flows on $Y$ and $Y^{k-1}$, because $K$ is invariant. So $T^*T$ is compact and commutes with every $U_t$, and its eigenspaces for positive eigenvalues are finite-dimensional and invariant under $U_t$. Hence they are spanned by eigenfunctions of the flow, and by Theorem~\ref{thm:polytope-spectrum} these are invariant functions of $v$ alone. Let $(e_i)$ be an orthonormal basis of the sum of these eigenspaces that consists of such functions. Then $K(z,y) = \sum_i (T e_i)(z)\, \overline{e_i(y)}$, and each $T e_i$ is invariant under the product flow on $Y^{k-1}$, because $e_i$ is invariant. By the induction hypothesis $T e_i$ depends only on $v_1, \dots, v_{k-1}$. So $K$ depends only on $v_1, \dots, v_k$.

Now let $\phi \in C(Q^k)$. The difference of $\phi$ and its mean is orthogonal to all functions of the velocities. So by Birkhoff's theorem the time averages of $\phi$ converge almost everywhere to the mean of $\phi$. We apply this to a countable dense set of functions in $C(Q^k)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:container}]
We have $m_t(A) = \langle \mathbf{1}_A \circ \Phi_t, \rho \rangle$, where $\mathbf{1}_A$ is regarded as a function on $Q \times S^{d-1}$. First let $\rho \in L^2$. For $\phi \in C(Q)$ let $\phi_0$ be the difference of $\phi$ and its mean over $Q$. Then $\phi_0$ is orthogonal to all functions of $v$ alone, and so by Theorem~\ref{thm:polytope-spectrum} it is orthogonal to all eigenfunctions of the flow. Hence the spectral measure of $\phi_0$ has no atoms, and by Wiener's lemma
\[
\frac{1}{T} \int_0^T |\langle \phi_0 \circ \Phi_t, \rho \rangle|^2\, dt \longrightarrow 0 \qquad (T \to \infty).
\]
So $\langle \phi_0 \circ \Phi_t, \rho \rangle$ tends to zero along a set of times of density one. For countably many functions $\phi$ there is a common set $J$ of density one, and we choose these functions so that they are dense in $L^2(Q)$. Since $|\langle (\mathbf{1}_A - \phi) \circ \Phi_t, \rho \rangle| \le \|\mathbf{1}_A - \phi\|_2 \|\rho\|_2$ for all $t$, the claim follows for all measurable sets $A$. In general, $\rho$ is the limit in $L^1$ of a sequence of densities in $L^2$. If we replace $\rho$ by one of them, $m_t(A)$ changes by at most their distance in $L^1$. Again one set $J$ serves for the whole sequence.
\end{proof}

The next corollary describes the ergodic components of the billiard flow in every polytope.

\begin{corollary}[Ergodic components]
\label{cor:components}
Let $Q \subset \mathbb{R}^d$ ($d \ge 2$) be a bounded polytope with connected interior, and let $K$ be the closure of $\Gamma(Q)$ in $O(d)$. For $\sigma$-almost every $v \in S^{d-1}$ the billiard flow on $Q \times Kv$ is ergodic for the product of the normalized volume on $Q$ and the $K$-invariant probability measure on the orbit $Kv$.
\end{corollary}

\begin{proof}
The product measure is invariant, because every facet reflection $R_k$ maps $Kv$ to itself and preserves the $K$-invariant probability measure. Let $\mu_K$ be the normalized Haar measure on $K$. By Theorem~\ref{thm:polytope-spectrum}(b) and the strong continuity of the representation of $O(d)$ on $L^2(S^{d-1},\sigma)$, the invariant functions of the billiard flow are the functions of $v$ alone that are invariant under $K$. Therefore the orthogonal projection of a function $\phi \in C(Q \times S^{d-1})$ onto the invariant functions is
\[
(x,v) \longmapsto \int_K \frac{1}{\mathrm{Vol}_d(Q)} \int_Q \phi(y,kv)\, dy\, d\mu_K(k),
\]
and this is the mean of $\phi$ over $Q \times Kv$. By Birkhoff's theorem the time averages of $\phi$ converge to it almost everywhere. We apply this to a countable dense set of functions $\phi$. The measure $\sigma$ is the integral over $v$ of the invariant probability measures on the orbits $Kv$. So for almost every $v$ the time averages of all these $\phi$ converge to their means almost everywhere on $Q \times Kv$. Since the restrictions of these $\phi$ are dense in $L^2(Q \times Kv)$, the flow on $Q \times Kv$ is ergodic.
\end{proof}

\section{The one-dimensional gases}
\label{sec:hard-point}

In this section we prove Theorems~\ref{thm:hard-point-gas} and~\ref{thm:ring-gas}. We compute the angles between the facets of the two tables and compare them with the angles that occur in finite reflection groups. Then Theorem~\ref{thm:polytope-wm} gives the result.

\subsection{Angles in finite reflection groups}
\label{subsec:root-angles}

\begin{lemma}[Root angles]
\label{lem:root-angles}
Let $W \subset O(d)$ ($d \ge 3$) be a finite irreducible reflection group, and let $\Phi \subset S^{d-1}$ be the set of unit normals to all reflection hyperplanes of $W$. Then $W$ is orthogonally conjugate to a Coxeter group of crystallographic type $A_d, B_d$ (same reflection group as $C_d$), $D_d$ ($d \ge 4$, as $D_3 \cong A_3$), $F_4$ ($d = 4$), or $E_d$ ($d \in \{6,7,8\}$), or of non-crystallographic type $H_3$ ($d = 3$) or $H_4$ ($d = 4$). Moreover, for any two non-parallel unit normals $u, v \in \Phi$ ($u \neq \pm v$), the squared inner product $c^2 := (u \cdot v)^2$ belongs to:
\begin{enumerate}
\item[\textup{(a)}] $\{0,\, \frac{1}{4},\, \frac{1}{2}\}$ in the crystallographic cases (more precisely, $\{0, \frac{1}{4}\}$ for the simply-laced types $A_d$, $D_d$, $E_6$, $E_7$, $E_8$, and $\{0, \frac{1}{4}, \frac{1}{2}\}$ for $B_d$ and $F_4$);
\item[\textup{(b)}] $\{0,\, \frac{1}{4},\, \frac{3 - \sqrt{5}}{8},\, \frac{3 + \sqrt{5}}{8}\}$ in the non-crystallographic cases $H_3$ ($d = 3$) and $H_4$ ($d = 4$).
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:root-angles}.

\subsection{The gas between two walls}
\label{subsec:interval-gas}

Put $y_k = \sqrt{m_k}\, x_k$. Then $\sum_{k=1}^N m_k \dot{x}_k^2 = |\dot{y}|^2$, and between collisions $y$ moves with constant velocity. A collision of the particles $k$ and $k+1$ preserves $m_k \dot{x}_k + m_{k+1} \dot{x}_{k+1}$ and reverses the sign of $\dot{x}_{k+1} - \dot{x}_k$. This means that $\dot{y}$ is reflected in the hyperplane $y_k/\sqrt{m_k} = y_{k+1}/\sqrt{m_{k+1}}$. A collision with a wall reverses the sign of $\dot{y}_1$ or $\dot{y}_N$. The map $(x,\dot{x}) \mapsto (y,\dot{y})$ is linear and takes the energy to $\frac{1}{2}|\dot{y}|^2$, so it takes the normalized Liouville measure of the gas to that of the billiard. If $\sum_{k=1}^N m_k \dot{x}_k^2 = 2E$, then the speed is $\sqrt{2E}$, and the change of time $t \mapsto \sqrt{2E}\, t$ preserves ergodicity and weak mixing. So we obtain the unit-speed billiard flow in the simplex $Q(m_1,\dots,m_N)$ of Section~\ref{subsec:hard-point-gas}. Its $N+1$ facets have the inward unit normals
\begin{equation}
\label{eq:interval-normals}
n_0 = e_1, \qquad
n_k = \frac{-\sqrt{m_{k+1}}\, e_k + \sqrt{m_k}\, e_{k+1}}{\sqrt{m_k + m_{k+1}}} \;\; (1 \le k \le N-1), \qquad
n_N = -e_N.
\end{equation}
We have $n_i \cdot n_j = 0$ whenever $|i - j| \ge 2$. With
\[
p_k := \frac{m_k}{m_k + m_{k+1}} \in (0,1) \qquad (1 \le k \le N-1),
\]
the inner products of neighbors are $n_k \cdot n_{k+1} = -c_k$ with $c_k \in (0,1)$ ($0 \le k \le N-1$), and they satisfy the recurrence
\begin{equation}
\label{eq:interval-rec}
c_0^2 = 1 - p_1, \qquad c_k^2 = p_k(1 - p_{k+1}) \;\; (1 \le k \le N-2), \qquad c_{N-1}^2 = p_{N-1},
\end{equation}
equivalently
\begin{equation}
\label{eq:interval-rec-inv}
p_1 = 1 - c_0^2, \qquad p_{k+1} = 1 - \frac{c_k^2}{p_k} \;\; (1 \le k \le N-2), \qquad p_{N-1} = c_{N-1}^2,
\end{equation}
and the $p_k$ determine the mass ratios by $m_{k+1}/m_k = (1 - p_k)/p_k$.

\begin{proof}[Proof of Theorem~\ref{thm:hard-point-gas} and Corollary~\ref{cor:diatomic}]
\emph{Step 1 (Irreducibility):} Let $\Gamma = \langle R_0, \dots, R_N \rangle \subset O(N)$ be the linear facet-reflection group of $Q(m_1,\dots,m_N)$. If $V \subset \mathbb{R}^N$ is a $\Gamma$-invariant subspace, then for each $k$, $R_k(V) = V$ implies $(I - R_k)(V) = 2(n_k \cdot V)n_k \subset V$, so either $n_k \in V$ or $n_k \in V^\perp$. Because $n_k \cdot n_{k+1} < 0$ for all $0 \le k \le N-1$, we have $n_k \in V \iff n_{k+1} \in V$. Since $n_0, \dots, n_{N-1}$ form a basis of $\mathbb{R}^N$, either $V = \mathbb{R}^N$ or $V = \{0\}$. Hence $\Gamma$ is irreducible for every $(m_1,\dots,m_N) \in \mathbb{R}_{>0}^N$.

By Theorem~\ref{thm:polytope-wm}, the billiard flow is ergodic (equivalently, weakly mixing) if and only if $\Gamma$ is infinite. If $\Gamma$ is finite, then it is a finite irreducible reflection group in $O(N)$ ($N \ge 3$), so Lemma~\ref{lem:root-angles} restricts $(c_0^2,\dots,c_{N-1}^2)$ to either $\{\frac{1}{4}, \frac{1}{2}\}^N$ (crystallographic) or $\{\kappa_-, \kappa_0, \kappa_+\}^N$ ($H_3$ for $N = 3$, $H_4$ for $N = 4$), where
\[
\kappa_- := \frac{3 - \sqrt{5}}{8} = \frac{1}{4\varphi^2}, \qquad \kappa_0 := \frac{1}{4}, \qquad \kappa_+ := \frac{3 + \sqrt{5}}{8} = \frac{\varphi^2}{4}.
\]

\emph{Step 2 (The recurrence):} In both cases there are only finitely many choices for the $c_k^2$, and \eqref{eq:interval-rec-inv} decides which of them occur. For example, let all $c_k^2$ lie in $\{\frac{1}{4}, \frac{1}{2}\}$, and let $c_0^2 = \frac{1}{2}$. Then $p_1 = \frac{1}{2}$. If $p_k = \frac{1}{2}$ for some $k \le N-2$, then $c_k^2 = \frac{1}{2}$ would give $p_{k+1} = 0$, so $c_k^2 = \frac{1}{4}$ and again $p_{k+1} = \frac{1}{2}$. Hence all $p_k$ are equal to $\frac{1}{2}$, and all masses are equal. The other choices are treated in the same way in Appendix~\ref{app:golden}. By Lemma~\ref{lem:interval-crystal}, the choices with $c_k^2 \in \{\frac{1}{4}, \frac{1}{2}\}$ give the equal masses and, for $N = 4$, the tuples $(6,2,1,3)$ and $(3,1,2,6)$. By Lemma~\ref{lem:interval-golden}, the choices with $c_k^2 \in \{\kappa_-, \kappa_0, \kappa_+\}$ give no solution for $N = 3$, and for $N = 4$ they give the ten tuples with the golden ratio in Theorem~\ref{thm:hard-point-gas}(b). The two lemmas also show that for all these masses $\Gamma$ is finite. This proves Theorem~\ref{thm:hard-point-gas}.

Finally, for Corollary~\ref{cor:diatomic}, none of the twelve tuples of unequal masses for $N = 4$ satisfies $m_1 = m_3$ and $m_2 = m_4$, so for every $N \ge 3$ and every $m \neq M$, the gas with alternating masses $(m, M, m, M, \dots)$ on $[0,1]$ has an infinite irreducible (hence dense) reflection group $\Gamma \subset O(N)$, and is therefore ergodic and weakly mixing.
\end{proof}

\subsection{The gas on a ring}
\label{subsec:ring-gas}

Let $N \ge 4$. We use the lift and the normalization that are described before Theorem~\ref{thm:ring-gas}, and again we put $y_k = \sqrt{m_k}\, x_k$. The total momentum $\sum_{k=1}^N \sqrt{m_k}\, \dot{y}_k$ is zero, and our normalization of the center of mass says that $\sum_{k=1}^N \sqrt{m_k}\, y_k = 0$. So $y$ and $\dot{y}$ lie in the hyperplane $H_0 := \{y \in \mathbb{R}^N : \sum_{k=1}^N \sqrt{m_k}\, y_k = 0\} \cong \mathbb{R}^{N-1}$. The splitting $\mathbb{R}^N = H_0 \oplus \mathbb{R}(\sqrt{m_1},\dots,\sqrt{m_N})$ is orthogonal and separates the relative motion from the motion of the center of mass, so the Liouville measure is again that of the billiard. As in Section~\ref{subsec:interval-gas} we obtain the unit-speed billiard flow, now in the simplex of all $y \in H_0$ with
\[
\frac{y_1}{\sqrt{m_1}} \le \frac{y_2}{\sqrt{m_2}} \le \dots \le \frac{y_N}{\sqrt{m_N}} \le \frac{y_1}{\sqrt{m_1}} + 1.
\]
Its $N$ facets have the unit normals
\[
n_k = \frac{-\sqrt{m_{k+1}}\, e_k + \sqrt{m_k}\, e_{k+1}}{\sqrt{m_k + m_{k+1}}} \in H_0 \qquad (k \in \mathbb{Z}/N\mathbb{Z}).
\]
We have $n_i \cdot n_j = 0$ if $i$ and $j$ are different and not neighbors modulo $N$. With $p_k := \frac{m_k}{m_k + m_{k+1}} \in (0,1)$ ($k \in \mathbb{Z}/N\mathbb{Z}$), the inner products of neighbors are $n_k \cdot n_{k+1} = -c_k$ with $c_k \in (0,1)$ and
\begin{equation}
\label{eq:ring-eq}
c_k^2 = p_k(1 - p_{k+1}) \quad (k \in \mathbb{Z}/N\mathbb{Z}), \qquad
\prod_{k=1}^N \frac{1 - p_k}{p_k} = \prod_{k=1}^N \frac{m_{k+1}}{m_k} = 1.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:ring-gas}]
\emph{Step 1 (Irreducibility):} Any $N - 1$ of the normals $n_1, \dots, n_N$ form a basis of $H_0 \cong \mathbb{R}^{N-1}$, and $n_k \cdot n_{k+1} < 0$ for every $k \in \mathbb{Z}/N\mathbb{Z}$. By the same argument as in Theorem~\ref{thm:hard-point-gas}, $\Gamma_{\mathrm{ring}} := \langle R_1,\dots,R_N \rangle \subset O(N-1)$ is irreducible for every $(m_1,\dots,m_N) \in \mathbb{R}_{>0}^N$. By Theorem~\ref{thm:polytope-wm}, ergodicity and weak mixing hold if and only if $\Gamma_{\mathrm{ring}}$ is infinite.

\emph{Step 2 (Crystallographic groups, all $N \ge 4$):} If $\Gamma_{\mathrm{ring}} \subset O(N-1)$ ($N - 1 \ge 3$) is a finite crystallographic reflection group, then Lemma~\ref{lem:root-angles}(a) gives $c_k^2 \in \{\frac{1}{4}, \frac{1}{2}\}$, hence $c_k^2 \ge \frac{1}{4}$ for every $k \in \mathbb{Z}/N\mathbb{Z}$. Multiplying \eqref{eq:ring-eq} over $k = 1,\dots,N$ and applying the AM--GM inequality $p_k(1-p_k) \le \frac{1}{4}$ (with equality iff $p_k = \frac{1}{2}$) yields
\[
\left(\frac{1}{4}\right)^N \le \prod_{k=1}^N c_k^2 = \prod_{k=1}^N p_k(1 - p_{k+1}) = \prod_{k=1}^N p_k(1 - p_k) \le \left(\frac{1}{4}\right)^N.
\]
Equality must hold at every factor, forcing $p_k = \frac{1}{2}$ for all $k$, i.e.\ $m_1 = m_2 = \dots = m_N$ (which generates the symmetric group $A_{N-1} = S_N$ of order $N!$). Since no non-crystallographic finite irreducible reflection group exists in dimension $d = N - 1 \ge 5$, this immediately proves the theorem for every $N \ge 6$.

\emph{Step 3 ($H_3$ at $N = 4$ and $H_4$ at $N = 5$):} Here every $c_k^2$ lies in $\{\kappa_-, \kappa_0, \kappa_+\}$. The $N$ normals lie in a space of dimension $N - 1$, so the determinant of their Gram matrix vanishes. Lemma~\ref{lem:ring-golden} shows that for unequal masses this leaves one cyclic pattern for each of $N = 4$ and $N = 5$. It belongs to the masses $(1, \varphi^3, \dots, \varphi^3)$, which generate $H_3$ and $H_4$ respectively. In all other cases for $N \ge 4$, $\Gamma_{\mathrm{ring}}$ is infinite and irreducible, so the reduced flow is ergodic and weakly mixing.
\end{proof}

\section{Discussion}
\label{sec:discussion}

For flat walls, ergodicity already implies weak mixing, and both are decided by the directions of the walls. The proof is soft at one point: it compares two smoothing scales and passes to a limit, and therefore it gives no rate. 

The exceptional gases are not all of the same kind. For equal masses, and for $(6,2,1,3)$ and $(3,1,2,6)$, every angle between two walls of the table is of the form $\pi/k$ with an integer $k$. Then the mirror images of the table tile the space, and the motion unfolds to a straight line on a flat torus. Every other exceptional table has two walls that meet at the angle $2\pi/5$. Its mirror images overlap, and the reflections in its walls do not generate a discrete group. So the flow can fail to be ergodic although no such unfolding exists.

For some exceptional masses the corresponding quantum system can be solved exactly. Olshanii and Jackson \cite{OlshaniiJackson2015} did this for the masses $(6,2,1,3)$ between two walls, with the affine reflection group $\widetilde{F}_4$. Scoquart, Seaward, Jackson, and Olshanii \cite{ScoquartEtAl2016} found solvable systems on the line and the half-line that belong to $H_3$ and $H_4$. Harshman et al.\ \cite{HarshmanEtAl2017} used finite Coxeter groups to treat particles in a harmonic trap, and they gave numerical evidence for quantum ergodicity when the same masses are arranged in a different order. Whether a quantum model is solvable, whether the reflection group is finite, and whether the classical flow is ergodic are three different questions. Theorems~\ref{thm:hard-point-gas} and~\ref{thm:ring-gas} list all masses for which the reflection group is finite, and they show that the classical flow is weakly mixing for all other masses.

Theorem~\ref{thm:uniform} should also have a consequence for vibrating solids. Marklof and Rudnick \cite{MarklofRudnick2012} proved that almost all eigenfunctions of the Dirichlet Laplacian in a rational polygon are uniformly distributed in the polygon. They use the rational angles only to show that time averages of a function of the position converge to its mean. By Theorem~\ref{thm:uniform} this holds for every polytope in every dimension, and so we expect the same result for the eigenfunctions in every bounded polytope.

We end with some problems that we cannot solve by this method.

\begin{question}[All large times]
\label{que:all-times}
Can we take $J = [0,\infty)$ in Corollary~\ref{cor:container}?
\end{question}

For compact translation surfaces the corresponding statement is a conjecture of Boshernitzan, as Thomine reports in \cite{Thomine2020}. Chaika and Hubert \cite{ChaikaHubert2017} proved it along a set of times of density one for almost every translation surface. For every translation surface this weaker form follows from \cite[Theorem~1.3]{ChaikaForni2026}, and also from Theorem~\ref{thm:cone-rigidity}.

\begin{question}[Strong mixing]
Is there a bounded polytope, in any dimension, whose billiard flow is strongly mixing?
\end{question}

For polygons this question is asked by Chaika and Forni \cite[Question~1.6]{ChaikaForni2026}. Weak mixing excludes eigenfunctions, but the spectrum could still be singular. Our argument uses the eigenfunction equation from the very beginning, and it says nothing about the continuous part of the spectrum.

\begin{question}[Rates for gases]
Let $N \ge 3$, and suppose that the masses are not exceptional. How fast do time averages converge, and how does the rate depend on the masses?
\end{question}

The exceptional tuples are isolated, but a gas with masses close to an exceptional tuple should need a long time before it looks ergodic. Even for two particles, where the table is a right triangle, numerical work is difficult. Computations in \cite{WangCasatiProsen2014} suggested that the flow is not ergodic for a generic mass ratio, while by \cite{OpenAI2026a} it is ergodic whenever the acute angles are irrational multiples of $\pi$. In \cite{CasatiProsen1999} orbits in such a triangle were seen to explore the phase space extremely slowly.

\medskip
The next problem concerns polytopes whose reflection group is infinite but not irreducible. Then $\mathbb{R}^d$ splits into irreducible subspaces $V_1, \dots, V_k$ of $\Gamma(Q)$, and the length of the component of $v$ in each $V_i$ is preserved by the flow.

\begin{conjecture}
\label{conj:components}
Suppose that $\Gamma(Q)$ acts on each $V_i$ as an infinite group. Then the billiard flow is weakly mixing on almost every set of the form $\{(x,v) : |v_{V_1}| = r_1, \dots, |v_{V_k}| = r_k\}$, where $v_{V_i}$ is the component of $v$ in $V_i$.
\end{conjecture}

For convex $Q$ this is true. In that case $Q$ is a product of polytopes $Q_i \subset V_i$, the flow on such a set is a product of billiard flows with fixed speeds in the $Q_i$, each factor is weakly mixing by Theorem~\ref{thm:polytope-wm}, and a product of weakly mixing flows is weakly mixing. For nonconvex $Q$ the table need not be a product, and we only know that the flow on almost every such set is ergodic (Corollary~\ref{cor:components}). The assumption on the $V_i$ cannot simply be dropped, since in a right prism the motion along the axis is periodic.

\begin{question}[Walls hit from both sides]
Let $d \ge 3$. Does Theorem~\ref{thm:polytope-wm} hold for polytopes with additional walls in the interior that reflect on both sides and do not divide the interior? Here $\Gamma(Q)$ is generated by the reflections in all walls, also in the additional ones.
\end{question}

In the plane the answer is yes. The double is then a compact oriented flat cone surface, with cone angle $4\pi$ at each free end of a wall, and Theorem~\ref{thm:cone-rigidity} applies, as does \cite{Hu2026b}. For $d \ge 3$ such a wall ends along a set of codimension two, and we expect that the double is again a flat cone manifold. The construction in Section~\ref{subsec:double} would have to be repeated for domains of this kind.

\appendix

\section{Cone geometry}
\label{app:cone}

\subsection{The definition}
\label{app:definition}

\begin{definition}[Compact oriented flat polyhedral cone $d$-manifold]
\label{def:cone-manifold}
We define compact, connected spherical and Euclidean cone manifolds inductively by dimension:
\begin{enumerate}
\item A \emph{compact spherical cone $1$-manifold} $(L,\Sigma_L)$ is a circle of positive length $\alpha > 0$ with empty singular locus $\Sigma_L = \emptyset$. For $k \ge 2$, a \emph{compact spherical cone $k$-manifold} $(L,\Sigma_L)$ is a compact, connected metric length space $L$ with a closed subset $\Sigma_L \subset L$ such that $L^\circ := L \setminus \Sigma_L$ is a connected smooth Riemannian $k$-manifold of constant sectional curvature $+1$, $L$ is the metric completion of $(L^\circ, d_{L^\circ})$ (where $d_{L^\circ}$ is the induced Riemannian path metric), and every $q \in \Sigma_L$ has an open neighborhood $U_q \subset L$ isometric to an open spherical cone $S_{\rho_q}(L_q) := ([0,\rho_q) \times L_q)/(\{0\} \times L_q)$ ($\rho_q \in (0,\pi/2)$, equipped with the spherical cone length metric extending $d\rho^2 + \sin^2\!\rho\, g_{L_q^\circ}$) over a compact spherical cone $(k-1)$-manifold $(L_q,\Sigma_{L_q})$, sending $q$ to the cone apex $0$ and carrying $\Sigma_L \cap U_q$ onto $S_{\rho_q}(\Sigma_{L_q}) \cup \{0\}$.
\item For $d \ge 2$, a \emph{compact, connected, oriented flat polyhedral cone $d$-manifold} $(M,\Sigma)$ is a compact, connected metric length space $M$ with a closed singular subset $\Sigma \subset M$ such that $M^\circ := M \setminus \Sigma$ is a connected, oriented, flat $d$-dimensional Riemannian manifold (maximal atlas into $\mathbb{R}^d$ with transitions in $SO(d) \ltimes \mathbb{R}^d$), $M$ is the metric completion of $(M^\circ, d_{M^\circ})$ (where $d_{M^\circ}$ is the induced Riemannian path metric), and every $p \in \Sigma$ admits an open neighborhood $U_p \subset M$ isometric to an open Euclidean cone $C_{\rho_p}(L_p) := ([0,\rho_p) \times L_p)/(\{0\} \times L_p)$ ($\rho_p > 0$, equipped with the Euclidean cone length metric extending $d\rho^2 + \rho^2 g_{L_p^\circ}$) over a compact spherical cone $(d-1)$-manifold $(L_p,\Sigma_{L_p})$, sending $p$ to the cone apex $0$ and carrying $\Sigma \cap U_p$ onto $C_{\rho_p}(\Sigma_{L_p}) \cup \{0\}$.
\end{enumerate}
\end{definition}

\subsection{Distances, tubes, and flat balls}
\label{app:tubes}

We first compute the distance to the singular set in a cone chart.

\begin{lemma}[Distance to the singular set]
\label{lem:cone-dist}
In a cone chart the distance to the singular set is as follows.
\begin{enumerate}
\item[\textup{(a)}] In a Euclidean cone chart $U_p \cong C_{\rho_p}(L_p)$ around $p \in \Sigma$ in $(M,\Sigma)$, every $x = (\rho,\omega) \in C_{\rho_p/2}(L_p) \cap M^\circ$ satisfies
\[
r(x) = \rho \sin\theta(\omega), \qquad \theta(\omega) := \min\bigl(d_{L_p}(\omega,\Sigma_{L_p}),\, \pi/2\bigr) \in (0,\pi/2],
\]
with the convention $\theta(\omega) = \pi/2$ when $\Sigma_{L_p} = \emptyset$.
\item[\textup{(b)}] In a spherical cone chart $U_q \cong S_{\rho_q}(L_q)$ ($\rho_q < \pi/2$) around $q \in \Sigma_L$ in a compact spherical cone $k$-manifold $(L,\Sigma_L)$ ($k \ge 2$), every $y = (\rho,\omega) \in S_{\rho_q/2}(L_q) \cap L^\circ$ satisfies
\[
d_L(y,\Sigma_L) = \arcsin\bigl(\sin\rho \sin\theta_q(\omega)\bigr), \qquad
\theta_q(\omega) := \min\bigl(d_{L_q}(\omega,\Sigma_{L_q}),\, \pi/2\bigr),
\]
with the convention $\theta_q(\omega) = \pi/2$ when $\Sigma_{L_q} = \emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), any curve from $x = (\rho,\omega)$ leaving $U_p$ has length at least $\rho_p - \rho > \rho_p/2 > \rho = d_{U_p}(x,p)$, so $r(x)$ is realized inside $U_p$. In the Euclidean cone $C(L_p)$, the distance between $(\rho,\omega)$ and $(\rho',\omega')$ is $\sqrt{\rho^2 + (\rho')^2 - 2\rho\rho'\cos(\min(d_{L_p}(\omega,\omega'),\pi))}$. For fixed $\omega' \in \Sigma_{L_p}$, minimizing over $\rho' \in [0,\rho_p)$ is achieved at $\rho' = \rho \cos\min(d_{L_p}(\omega,\omega'),\pi/2) \in [0,\rho] \subset [0,\rho_p)$ with value $\rho\sin\min(d_{L_p}(\omega,\omega'),\pi/2)$. Taking the infimum over $\omega' \in \Sigma_{L_p}$ (together with the apex $\rho' = 0$ at distance $\rho$) gives $r(x) = \rho\sin\theta(\omega)$.

Part (b) is identical via the spherical law of cosines $\cos d_{S(L_q)}((\rho,\omega),(\rho',\omega')) = \cos\rho\cos\rho' + \sin\rho\sin\rho'\cos(\min(d_{L_q}(\omega,\omega'),\pi))$: minimizing over $\rho' \in [0,\rho_q)$ achieves $\tan\rho' = \tan\rho\cos\theta_q(\omega) \le \tan\rho$ (so $\rho' \le \rho < \rho_q/2$) and gives $\sin d_L(y,\Sigma_L) = \sin\rho\sin\theta_q(\omega)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cone-geometry}]
We first prove the analogous spherical assertions for every compact spherical cone $k$-manifold $(L,\Sigma_L)$ ($k \ge 1$) by induction on $k$:
\begin{itemize}
\item[\textup{(S1$_k$)}] $\mathrm{Vol}_k(L^\circ) < \infty$ and $\mathrm{Vol}_k(\{y \in L^\circ : d_L(y,\Sigma_L) \le t\}) \le C_L t^2$ for all $t > 0$;
\item[\textup{(S2$_k$)}] there exists $c_L \in (0, 1/2]$ such that for every $y \in L^\circ$, the open ball $B_L(y, R_L(y)) \subset L^\circ$ of radius $R_L(y) := c_L \min(d_L(y,\Sigma_L), \pi/2)$ (with $d_L(y,\emptyset) := \infty$) is globally isometric (in the ambient metric $d_L$) to the standard spherical ball $B_{S^k}(e_1, R_L(y))$.
\end{itemize}

\emph{Base case $k = 1$:} $L$ is a single circle of length $\alpha > 0$ and $\Sigma_L = \emptyset$. Thus \textup{(S1$_1$)} holds trivially, and \textup{(S2$_1$)} holds with $c_L := \min\bigl(\tfrac{1}{2}, \tfrac{\alpha}{2\pi}\bigr) > 0$, because $R_L(\omega) \le \min(\pi/4, \alpha/4)$ implies that every minimizing geodesic in $L$ between two points of $B_L(\omega, R_L(\omega))$ stays inside the arc $B_L(\omega, R_L(\omega))$, making it globally isometric to $B_{S^1}(e_1, R_L(\omega))$.

\emph{Inductive step ($k - 1 \to k$, $k \ge 2$):} If $\Sigma_L = \emptyset$, then $L = L^\circ$ is a smooth compact Riemannian $k$-manifold of constant sectional curvature $+1$: $\mathrm{Vol}_k(L^\circ) < \infty$ with empty singular tubes (giving \textup{(S1$_k$)}), and by compactness there is $\delta_L \in (0,\pi/4]$ such that $B_L(y, \delta_L)$ is globally isometric to $B_{S^k}(e_1, \delta_L)$ for all $y \in L$ (giving \textup{(S2$_k$)} with $c_L := 2\delta_L/\pi$). Assume henceforth that $\Sigma_L \neq \emptyset$, and cover the nonempty compact set $\Sigma_L$ by finitely many smaller open cones $W_i := S_{\rho_i/4}(L_{q_i}) \subset S_{\rho_i}(L_{q_i}) = U_{q_i}$ ($1 \le i \le N$, $\rho_i \in (0,\pi/2)$).

For \textup{(S1$_k$)}, choose $t_0 \in (0, \min_i \rho_i/4)$ small enough that $\{d_L(\cdot,\Sigma_L) \le t_0\} \subset \bigcup_{i=1}^N W_i$. Inside $W_i \cap \{y \in L^\circ : d_L(y,\Sigma_L) \le t\}$, for $t \in (0,t_0]$, Lemma~\ref{lem:cone-dist}(b) gives $\sin\rho \sin\theta_{q_i}(\omega) \le \sin t \le t$. On $\{\rho \le t\}$, the volume is $\mathrm{Vol}_{k-1}(L_{q_i}^\circ) \int_0^t \sin^{k-1}\rho\, d\rho = O(t^k) = O(t^2)$. On $\{t < \rho < \rho_i/4\}$ (empty when $k = 2$ since $\Sigma_{L_{q_i}} = \emptyset$ gives $\theta_{q_i} = \pi/2$ and $\sin\rho > \sin t$), since $0 < t < \rho < \rho_i/4 < \pi/8 < \pi/2$ we have $\sin\theta_{q_i}(\omega) \le \frac{\sin t}{\sin\rho} < 1$, which forces $\theta_{q_i}(\omega) < \pi/2$; so the minimum in the definition of $\theta_{q_i}$ is not $\pi/2$, and $d_{L_{q_i}}(\omega, \Sigma_{L_{q_i}}) = \theta_{q_i}(\omega) \le \frac{\pi}{2}\sin\theta_{q_i}(\omega) \le \frac{\pi t}{2\sin\rho}$. Applying \textup{(S1$_{k-1}$)} on $L_{q_i}$ gives volume at most
\[
\int_t^{\rho_i/4} C_{L_{q_i}}\!\left(\frac{\pi t}{2\sin\rho}\right)^2 \sin^{k-1}\rho\, d\rho
= \frac{\pi^2}{4} C_{L_{q_i}} t^2 \int_t^{\rho_i/4} \sin^{k-3}\rho\, d\rho \le C_i t^2
\]
since $k \ge 3$. Summing over $i$ and using compactness of $L \setminus \bigcup_i W_i \subset L^\circ$ yields \textup{(S1$_k$)} for $t \le t_0$. For $t > t_0$ it holds with a larger constant, since $\mathrm{Vol}_k(L^\circ) < \infty$.

For \textup{(S2$_k$)}, on the compact regular set $K := L \setminus \bigcup_{i=1}^N W_i \subset L^\circ$, by compactness there is $\delta_K \in (0,\pi/4]$ such that $B_L(y,\delta_K)$ is globally isometric to $B_{S^k}(e_1,\delta_K)$ for every $y \in K$. For $y = (\rho,\omega) \in W_i \cap L^\circ$ ($0 < \rho < \rho_i/4$), by \textup{(S2$_{k-1}$)} the ball $B_{L_{q_i}}(\omega,\delta_\omega) \subset L_{q_i}^\circ$ of radius $\delta_\omega := c_{L_{q_i}}\theta_{q_i}(\omega) \in (0,\pi/4]$ is globally isometric in $L_{q_i}$ to $B_{S^{k-1}}(e_1,\delta_\omega)$. Hence the truncated spherical cone sector $S_y := \{(\rho',\omega') \in U_{q_i} : 0 < \rho' < 2\rho,\; \omega' \in B_{L_{q_i}}(\omega,\delta_\omega)\}$ ($2\rho < \rho_i/2$) carries the metric of the corresponding spherical sector in $S^k$, and contains the spherical ball centered at $(\rho,e_1)$ of radius
\[
R := \arcsin\bigl(\sin\rho \sin\delta_\omega\bigr)
\ge \sin\rho \sin(c_{L_{q_i}}\theta_{q_i}(\omega))
\ge c_{L_{q_i}} \sin\rho \sin\theta_{q_i}(\omega)
\ge \frac{2}{\pi} c_{L_{q_i}} d_L(y,\Sigma_L),
\]
using concavity of $\sin$ on $[0,\pi/2]$ and $s \ge \frac{2}{\pi}\arcsin s$ on $[0,1]$. Notice $R \le \rho < \rho_i/4$, so any path from $y$ leaving $U_{q_i}$ has length at least $\rho_i - \rho > 3\rho > 2R$, whence $B_L(y, R) \subset S_y$. Halving the radius to $R/2$: for any two points $z_1, z_2 \in B_L(y, R/2)$, we have $d_L(z_1, z_2) < R$, while any curve in $L$ from $z_1$ to $z_2$ that leaves $B_L(y, R)$ has length at least $(R - d_L(y,z_1)) + (R - d_L(y,z_2)) > R$. Hence all minimizing geodesics between points of $B_L(y, R/2)$ stay inside $B_L(y, R) \subset S_y$, proving that $B_L(y, R/2)$ is globally isometric in $d_L$ to $B_{S^k}(e_1, R/2)$. Taking the minimum constant over $K$ and $i = 1,\dots,N$ establishes \textup{(S2$_k$)}.

\emph{Euclidean cone manifold $(M,\Sigma)$ ($d \ge 2$):} Cover $\Sigma$ by finitely many smaller open cones $W_i = C_{\rho_i/4}(L_{p_i}) \subset C_{\rho_i}(L_{p_i}) = U_{p_i}$ ($1 \le i \le N$). For (a), inside $W_i$, Lemma~\ref{lem:cone-dist}(a) gives $r(\rho,\omega) = \rho\sin\theta_i(\omega)$; the region $\{\rho \le t\}$ has volume $O(t^d) = O(t^2)$, while on $\{t < \rho < \rho_i/4,\, \rho\sin\theta_i(\omega) \le t\}$ (empty when $d = 2$ since $\Sigma_{L_{p_i}} = \emptyset$ forces $\theta_i = \pi/2$), we have $\sin\theta_i(\omega) \le t/\rho < 1$, so $\theta_i(\omega) < \pi/2$. Hence the minimum in the definition of $\theta_i$ is not $\pi/2$, and $d_{L_{p_i}}(\omega,\Sigma_{L_{p_i}}) = \theta_i(\omega) \le \frac{\pi t}{2\rho}$; for $d \ge 3$, applying \textup{(S1$_{d-1}$)} bounds its volume by $\int_t^{\rho_i/4} C_{L_{p_i}}(\frac{\pi t}{2\rho})^2 \rho^{d-1}\, d\rho = O(t^2)$. Summing over $i$ and using compactness of $M \setminus \bigcup_i W_i \subset M^\circ$ proves (a) for small $t$, and for all $t$ with a larger constant, since $\mathrm{Vol}_d(M^\circ) < \infty$.

For (b), on the compact set $K = M \setminus \bigcup_i W_i \subset M^\circ$, by compactness there is $\delta_K > 0$ such that $B_M(x,\delta_K)$ is globally isometric to $B_{\mathbb{R}^d}(0,\delta_K)$ for all $x \in K$. For $x = (\rho,\omega) \in W_i \cap M^\circ$, by \textup{(S2$_{d-1}$)} the ball $B_{L_{p_i}}(\omega, c_{L_{p_i}}\theta_i(\omega))$ is globally isometric in $L_{p_i}$ to the spherical cap $B_{S^{d-1}}(e_1, c_{L_{p_i}}\theta_i(\omega))$, so the truncated Euclidean cone sector $S_x := \{0 < \rho' < 2\rho,\, \omega' \in B_{L_{p_i}}(\omega, c_{L_{p_i}}\theta_i(\omega))\} \subset U_{p_i} \cap M^\circ$ is isometric to the corresponding Euclidean sector in $\mathbb{R}^d$ and contains the ball of radius
\[
R := \rho \sin\bigl(c_{L_{p_i}}\theta_i(\omega)\bigr) \ge c_{L_{p_i}} \rho \sin\theta_i(\omega) = c_{L_{p_i}} r(x).
\]
Since $R \le \rho < \rho_i/4$, we have $B_M(x, R) \subset S_x$; halving to $R/2$ ensures by the same triangle-inequality argument that every minimizing geodesic between points of $B_M(x, R/2)$ stays inside $B_M(x, R) \subset S_x$, making $B_M(x, R/2)$ globally isometric to $B_{\mathbb{R}^d}(0, R/2)$. Setting $c_0 := \min\bigl(\tfrac{1}{2}, \tfrac{\delta_K}{\mathrm{diam}(M)}, \min_i \tfrac{c_{L_{p_i}}}{2}\bigr) > 0$ completes the proof.
\end{proof}

\subsection{Almost every geodesic avoids the singular set}
\label{app:geodesics}

Since $M^\circ$ is flat, for every $(x,v) \in SM^\circ$ the unit-speed geodesic $\gamma_{x,v}(t) = \pi_M(\Psi_t(x,v))$ (where $\pi_M : SM^\circ \to M^\circ$ denotes the footpoint projection) exists on a maximal open interval $(-T_-(x,v), T_+(x,v)) \subset \mathbb{R}$. Suppose that $T_+(x,v) < \infty$. Since $\gamma_{x,v}$ is $1$-Lipschitz and $M$ is compact, $\gamma_{x,v}(t)$ converges to a point $p \in M$ as $t \uparrow T_+(x,v)$. This point does not lie in $M^\circ$, because otherwise $\gamma_{x,v}$ would continue in a flat chart around $p$. So $p \in \Sigma$, and $r(\gamma_{x,v}(t)) \to 0$ as $t \uparrow T_+(x,v)$. The same holds for $T_-$.

\begin{proof}[Proof of Lemma~\ref{lem:full-measure-flow}]
For each $T > 0$ and $\delta > 0$, the set $\{(x,v) \in SM^\circ : T_+(x,v) > T \text{ and } \inf_{t \in [0,T]} r(\gamma_{x,v}(t)) > \delta\}$ is open in $SM^\circ$ (by continuous dependence on initial conditions on the compact regular region $\{r \ge \delta\}$), so $B_{\Lambda,\varepsilon}(T)$ is closed in $SM^\circ$ and $\mathcal{R} = \bigcap_{N=1}^\infty \bigcup_{m=1}^\infty \{T_\pm > N,\; \inf_{|t|\le N} r(\pi_M(\Psi_t)) > 1/m\}$ is a $G_\delta$ set.

For (a), let $(x,v) \in B_{\Lambda,\varepsilon}(T)$. If $r(x) \le \Lambda\varepsilon$, then $(x,v) \in S\{r \le (\Lambda+1)\varepsilon\}$. Otherwise $r(x) > \Lambda\varepsilon$, and since $t \mapsto r(\gamma_{x,v}(t))$ is continuous and tends to $0$ as $t \uparrow T_+$ whenever $T_+ \le T$, the first hitting time $t_* := \inf\{t \in [0,T] \cap [0, T_+(x,v)) : r(\gamma_{x,v}(t)) \le \Lambda\varepsilon\}$ satisfies $0 < t_* < T_+(x,v)$ and $r(\gamma_{x,v}(t_*)) = \Lambda\varepsilon$. Put $j := \lfloor t_*/\varepsilon \rfloor \in \{0,1,\dots,\lfloor T/\varepsilon \rfloor\}$. Then $j\varepsilon \le t_* < T_+(x,v)$, so $\Psi_{j\varepsilon}(x,v) \in SM^\circ$ is well-defined, and because $r$ is $1$-Lipschitz along unit-speed geodesics,
\[
r\bigl(\pi_M(\Psi_{j\varepsilon}(x,v))\bigr) \le r\bigl(\pi_M(\Psi_{t_*}(x,v))\bigr) + (t_* - j\varepsilon) \le (\Lambda+1)\varepsilon.
\]
On the open domain $\{T_+ > j\varepsilon\} \subset SM^\circ$, $\Psi_{j\varepsilon}$ is a $\nu$-preserving local diffeomorphism, injective with inverse $\Psi_{-j\varepsilon}$ on its image, so $\nu(\{T_+ > j\varepsilon,\; r \circ \pi_M \circ \Psi_{j\varepsilon} \le (\Lambda+1)\varepsilon\}) \le \nu(S\{r \le (\Lambda+1)\varepsilon\})$. Summing over $j = 0,1,\dots,\lfloor T/\varepsilon \rfloor$ and applying Lemma~\ref{lem:cone-geometry}(a) yields \eqref{eq:bad-set-bound}.

For (b), fixing $T > 0$ and $\Lambda = 1$ and letting $\varepsilon \downarrow 0$ in \eqref{eq:bad-set-bound} gives $\nu(\{T_+ \le T\}) = 0$. Taking a countable union over $T \in \mathbb{N}$ (and applying velocity reversal $(x,v) \mapsto (x,-v)$ for $T_-$) gives $\nu(SM^\circ \setminus \mathcal{R}) = 0$. Measure preservation and strong continuity on $L^2(SM^\circ,\nu)$ follow by dominated convergence on the dense subspace $C_c^\infty(SM^\circ)$.
\end{proof}

\subsection{Flat manifolds without singular points}
\label{app:empty}

In Sections~\ref{sec:geometry}--\ref{sec:rigidity} we assume that $\Sigma \neq \emptyset$. Suppose now that $\Sigma = \emptyset$, so that $M$ is a smooth compact flat $d$-manifold. We mark a single point $p_0 \in M$ and put $\Sigma := \{p_0\}$. Near $p_0$ the space $M$ is a cone over the sphere $L_{p_0} = S^{d-1}$ with $\Sigma_{L_{p_0}} = \emptyset$, so Definition~\ref{def:cone-manifold} is satisfied. This removes a null set and leaves the measured geodesic flow, $L^2(SM^\circ,\nu)$, and $\mathrm{Hol}(M^\circ)$ unchanged. So Proposition~\ref{prop:transverse-rigidity} gives $\nabla_x f = i\lambda v f$ on $M \setminus \{p_0\}$, and we have to show that this equation extends across $p_0$.

For any flat chart $V \subset M$ containing $p_0$ and any $\Theta \in C_c^\infty(SV; TM)$, we test the distributional equation on $M \setminus \{p_0\}$ against $\psi_\eta \Theta$ (Lemma~\ref{lem:log-cutoff}). When $\eta \downarrow 0$, we have $|\langle f, (\nabla_x \psi_\eta) \cdot \Theta \rangle| \le \|\Theta\|_\infty \|f\|_2 \|\nabla_x \psi_\eta\|_{L^2(M,\mu)} \to 0$. So $\nabla_x f = i\lambda v f$ and $\nabla^\perp f = 0$ hold distributionally across $p_0$ as well.

\section{The double of a polytope}
\label{app:double}

We first define the completion $\widehat{Q}$ and its facets, and compare them with the facets of $Q$. Then we prove Proposition~\ref{prop:polytope-double}. Near a singular point the double of $Q$ is a cone over the double of a polyhedral domain in a sphere. Therefore we treat such domains first, by induction on the dimension.

\subsection{The completion}
\label{app:completion}

Let $Q \subset \mathbb{R}^d$ ($d \ge 2$) be a bounded polytope with connected interior $\Omega$. So $Q$ is a finite union of closed $d$-simplices, and $Q = \overline{\Omega}$. Let $\widehat{Q}$ be the metric completion of $\Omega$ for the path metric, and let $\partial\widehat{Q} := \widehat{Q} \setminus \Omega$. We denote by $\partial_{\mathrm{reg}}\widehat{Q}$ the open subset of $\partial\widehat{Q}$ of all points that have a neighborhood in $\widehat{Q}$ isometric to an open half-ball in $\mathbb{R}^d$, and we put $\Sigma_{\widehat{Q}} := \partial\widehat{Q} \setminus \partial_{\mathrm{reg}}\widehat{Q}$. This set is closed in $\widehat{Q}$.

We show in the proof of Proposition~\ref{prop:polytope-double} that $\partial_{\mathrm{reg}}\widehat{Q}$ has finitely many connected components $F_1^\circ, \dots, F_m^\circ$. We call them the \emph{facets of $\widehat{Q}$}. Each facet $F_k^\circ$ injects locally isometrically as an open subset of a unique affine hyperplane $H_k = \{n_k \cdot x = h_k\}$, where $n_k$ is the outward unit normal. Let $\tau_k(x) = R_k x + d_k$ with $R_k = I - 2 n_k n_k^{\mathsf{T}}$ and $d_k = 2 h_k n_k$ be the reflection in $H_k$.

The facets of $\widehat{Q}$ can differ from the facets $\mathcal{F}_1^\circ, \dots, \mathcal{F}_{m_0}^\circ$ of $Q$ in Section~\ref{subsec:polyhedral-billiards}. Suppose, for example, that $d = 3$ and that an edge of one part of $Q$ touches a facet of another part from outside. Then the points of contact do not belong to a facet of $Q$, but in $\widehat{Q}$ the two parts are separated, and on the side of the facet the points of contact belong to a facet of $\widehat{Q}$. This does not change the group. Up to simplices of dimension at most $d-2$, every facet $\mathcal{F}_j^\circ$ of $Q$ is covered by the images of facets of $\widehat{Q}$ in the same hyperplane. Conversely, every facet $F_k^\circ$ of $\widehat{Q}$ contains an open $(d-1)$-simplex of the triangulation $\mathcal{K}_Q$ (constructed in the proof of Proposition~\ref{prop:polytope-double}) that lies in some facet $\mathcal{F}_j^\circ$ of $Q$. So the reflections $R_1, \dots, R_m$ are the linear reflections in the facets of $Q$, and they generate the group $\Gamma(Q)$.

\subsection{Polyhedral domains in spheres}
\label{app:spherical-domains}

Call an open subset $U \subset S^k$ ($k \ge 1$) a \emph{proper spherical polyhedral domain} if $U$ is nonempty and connected, $U \neq S^k$, the closure $\overline{U}$ is a finite union of closed spherical $k$-simplices (each contained in an open hemisphere), and $U = \mathrm{int}(\overline{U})$. Let $\widehat{U}$ be the metric completion of $(U, d_U)$, and let $\partial_{\mathrm{reg}}\widehat{U} \subset \partial\widehat{U} := \widehat{U} \setminus U$ be the open subset of boundary points admitting a neighborhood in $\widehat{U}$ isometric to an open half-ball in $S^k$ (for $k = 1$, a half-open interval $[0,\delta)$); set $\Sigma_{\widehat{U}} := \partial\widehat{U} \setminus \partial_{\mathrm{reg}}\widehat{U}$. 

The $(k-1)$-faces of the defining simplices span finitely many great hyperspheres of dimension $k-1$, and these divide the sphere into finitely many cells. The barycentric subdivision of this cell decomposition gives a finite spherical simplicial complex $\mathcal{K}_U$ that covers $\overline{U}$ and has the following properties. Every open $k$-simplex of $\mathcal{K}_U$ lies in $U$ or outside $\overline{U}$. Every open $(k-1)$-simplex $\sigma \subset \partial U$ is a face of exactly one $k$-simplex of $\mathcal{K}_U$ contained in $\overline{U}$, because if $U$ lay on both sides of $\sigma$, then $\sigma \subset \mathrm{int}(\overline{U}) = U$, which contradicts $\sigma \subset \partial U$. Hence $\sigma$ lifts uniquely into $\partial_{\mathrm{reg}}\widehat{U}$. All intersections of distinct facet hyperspheres lie in the $(k-2)$-skeleton $\mathcal{K}_U^{(k-2)}$.

\begin{lemma}[The completion of a spherical domain]
\label{lem:completion}
Let $U \subset S^k$ ($k \ge 1$) be a proper spherical polyhedral domain.
\begin{enumerate}
\item[\textup{(a)}] $\widehat{U}$ is compact.
\item[\textup{(b)}] $\partial_{\mathrm{reg}}\widehat{U}$ is nonempty and has finitely many connected components $E_1^\circ, \dots, E_r^\circ$, the open facets of $\widehat{U}$. Each of them injects locally isometrically as an open subset of a unique great $(k-1)$-sphere with reflection $\tau_j \in O(k+1)$.
\item[\textup{(c)}] Let $k \ge 2$ and $x \in \partial U$. There are a radius $\rho_x > 0$ and finitely many proper spherical polyhedral domains $\Lambda_{x,1}^\circ, \dots, \Lambda_{x,s(x)}^\circ \subset S^{k-1}$ such that $x$ corresponds to $s(x)$ different points $p_{x,1}, \dots, p_{x,s(x)}$ of $\partial\widehat{U}$, and the ball $B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ is isometric to the open spherical cone $S_{\rho_x/2}(\widehat{\Lambda_{x,a}})$ with apex $p_{x,a}$. If $p_{x,a} \in \Sigma_{\widehat{U}}$, then a point $(\rho,\omega)$ of this cone with $0 < \rho < \rho_x/2$ and $\omega \in \partial\widehat{\Lambda_{x,a}}$ lies in $\partial_{\mathrm{reg}}\widehat{U}$ if and only if $\omega \in \partial_{\mathrm{reg}}\widehat{\Lambda_{x,a}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use induction on $k$. For $k = 1$, a proper spherical polyhedral domain $U \subset S^1$ is an open arc of length $\alpha \in (0, 2\pi)$, since $U$ is connected, $U \neq S^1$, and removing an isolated point violates $U = \mathrm{int}(\overline{U})$. Its completion $\widehat{U}$ is the closed interval $[0,\alpha]$ with $\partial_{\mathrm{reg}}\widehat{U} = \{0,\alpha\}$ and $\Sigma_{\widehat{U}} = \emptyset$.

\emph{Inductive step ($k - 1 \to k$, $k \ge 2$):} For each $x \in U$, choose $\rho_x \in (0, \pi/4)$ such that $B_{S^k}(x, 2\rho_x) \subset U$; on $B_{S^k}(x, \rho_x/2)$ the intrinsic metric $d_U$ coincides with $d_{S^k}$ and $\overline{B_{S^k}(x, \rho_x/4)} \subset U$ is compact. Now fix any boundary point $x \in \partial U$, refine $\mathcal{K}_U$ by starring at $x$ if $x$ lies in the relative interior of a positive-dimensional simplex so that $x$ is a vertex of $\mathcal{K}_U$, let $\mathrm{St}_{\mathcal{K}_U}(x)$ be the closed star of $x$ in $\mathcal{K}_U$, and choose $\rho_x \in (0, \pi/4)$ strictly smaller than half the distance from $x$ to all closed simplices of $\mathcal{K}_U$ not containing $x$ (so $B_{S^k}(x, 2\rho_x) \cap \overline{U} \subset \mathrm{St}_{\mathcal{K}_U}(x)$). Then $B_{S^k}(x, 2\rho_x) \cap U$ decomposes into finitely many connected components $C_a$ ($a = 1, \dots, s(x)$), each isometric in its induced Riemannian metric to the punctured spherical cone $(0, 2\rho_x) \times \Lambda_{x,a}^\circ$ with metric $d\rho^2 + \sin^2\!\rho\, g_{\Lambda_{x,a}^\circ}$, where $\Lambda_{x,a}^\circ \subset S^{k-1}$ is a connected component of the interior (in $S^{k-1}$) of the union of the closed spherical $(k-1)$-simplices of the link of $x$ in $\mathcal{K}_U$ contained in $\overline{U}$ (including internal lower-dimensional faces). Because $U = \mathrm{int}(\overline{U})$, no open $(k-2)$-simplex of the induced link triangulation can have $\bigcup_b \Lambda_{x,b}^\circ$ on both sides without lying in it (else the cone over it would be an open $(k-1)$-face in $\mathrm{int}(\overline{U}) = U$); hence distinct components meet only in codimension $\ge 2$, and each component $V := \Lambda_{x,a}^\circ$ satisfies $V = \mathrm{int}(\overline{V})$. Moreover, since $x \in \partial U$ we have $V \neq S^{k-1}$ (otherwise $B_{S^k}(x, 2\rho_x) \setminus \{x\} \subset U$, forcing $x \in \mathrm{int}(\overline{U}) = U$), so each $V = \Lambda_{x,a}^\circ$ is a proper spherical polyhedral domain in $S^{k-1}$.

In the metric $d_U$, any path in $U$ joining a point of $C_a' := (0, \rho_x) \times \Lambda_{x,a}^\circ$ to a point of a distinct component $C_b'$ ($b \neq a$) must exit $B_{S^k}(x, 2\rho_x)$, hence has length at least $2\rho_x$. Meanwhile, for any two points $z_1 = (\rho_1,\omega_1), z_2 = (\rho_2,\omega_2) \in (0, \rho_x/2) \times \Lambda_{x,a}^\circ$, moving radially inward to radius $\delta \in (0, \min(\rho_1,\rho_2))$ and connecting $\omega_1$ to $\omega_2$ inside the connected open set $\Lambda_{x,a}^\circ$ yields paths in $(0,\rho_x) \times \Lambda_{x,a}^\circ \subset U$ whose lengths approach $\rho_1 + \rho_2 < \rho_x$ as $\delta \downarrow 0$, whereas any path in $U$ exiting $B_{S^k}(x, \rho_x)$ has length at least $(\rho_x - \rho_1) + (\rho_x - \rho_2) > \rho_x$. Thus $d_U$ restricted to each individual sector $(0, \rho_x/2) \times \Lambda_{x,a}^\circ$ coincides with the spherical cone metric over $(\Lambda_{x,a}^\circ, d_{\Lambda_{x,a}^\circ})$. Passing to the completion $\widehat{U}$, each boundary point $x \in \partial U$ splits into $s(x)$ distinct points $p_{x,1}, \dots, p_{x,s(x)} \in \partial\widehat{U}$, each having $B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ isometric to the open spherical cone $S_{\rho_x/2}(\widehat{\Lambda_{x,a}})$. Covering the compact set $\overline{U}$ by finitely many balls $B_{S^k}(x_i, \rho_{x_i}/4)$ ($x_i \in U$ or $x_i \in \partial U$) and applying compactness of each $\widehat{\Lambda_{x_i,a}}$ (induction hypothesis) shows $\widehat{U}$ is compact.

This local cone structure determines $\partial_{\mathrm{reg}}\widehat{U}$ and $\Sigma_{\widehat{U}}$. First, $p_{x,a} \in \partial_{\mathrm{reg}}\widehat{U}$ if and only if $\Lambda_{x,a}^\circ$ is an open hemisphere $S^{k-1}_+$. Indeed, if $\Lambda_{x,a}^\circ$ is an open hemisphere $S^{k-1}_+$, then $S_{\rho_x/2}(\widehat{\Lambda_{x,a}})$ is an open half-ball in $S^k$ (also if other domains $\Lambda_{x,b}^\circ$ with $b \neq a$ belong to $x$). Conversely, if $p_{x,a} \in \partial_{\mathrm{reg}}\widehat{U}$, let $\phi : B_{\widehat{U}}(p_{x,a}, \delta) \to B^+_{S^k}(x_0, \delta)$ ($0 < \delta < \rho_x/2$) be an isometry onto an open half-ball in $S^k$ sending $p_{x,a}$ to $x_0$. Every point of $B_{\widehat{U}}(p_{x,a}, \delta) \cap U = (0,\delta) \times \Lambda_{x,a}^\circ$ admits a round open $S^k$-ball neighborhood whereas no boundary point of $B^+_{S^k}(x_0,\delta)$ does, so $\phi$ maps the connected open manifold $(0,\delta) \times \Lambda_{x,a}^\circ$ locally isometrically into $\mathrm{int}(B^+_{S^k}(x_0,\delta))$; hence $\phi|_{(0,\delta) \times \Lambda_{x,a}^\circ}$ agrees with a single rigid isometry $g \in O(k+1)$ sending $x$ to $x_0$. Since $U$ is dense in $\widehat{U}$ and $\phi$ is a homeomorphism, $g((0,\delta) \times \Lambda_{x,a}^\circ)$ is a dense open subset of $\mathrm{int}(B^+_{S^k}(x_0,\delta))$, forcing $d_x g(\Lambda_{x,a}^\circ)$ to be a dense open subset of an open hemisphere $S^{k-1}_+$; as $\Lambda_{x,a}^\circ = \mathrm{int}(\overline{\Lambda_{x,a}^\circ})$, it follows that $\Lambda_{x,a}^\circ = (d_x g)^{-1}(S^{k-1}_+)$ is an open hemisphere. Moreover, the canonical projection $\partial_{\mathrm{reg}}\widehat{U} \to \partial U$ is globally injective: two distinct components $\Lambda_{x,a}^\circ, \Lambda_{x,b}^\circ$ cannot both be open hemispheres, else they would be opposite open hemispheres with $\overline{\Lambda_{x,a}^\circ \cup \Lambda_{x,b}^\circ} = S^{k-1}$, forcing $x \in \mathrm{int}(\overline{U}) = U$.

Second, each connected component of $\partial_{\mathrm{reg}}\widehat{U}$ is locally flat in a unique great $(k-1)$-sphere (hence injects locally isometrically as an open subset of it, with constant reflection $\tau_j$) and must contain at least one open boundary $(k-1)$-simplex of $\mathcal{K}_U$; since $\partial U$ contains at least one and at most finitely many such simplices (otherwise $\partial U$ would lie in the $(k-2)$-skeleton of $\mathcal{K}_U$, whose complement in $S^k$ is connected, forcing $U = S^k$), $\partial_{\mathrm{reg}}\widehat{U}$ has finitely many connected components $E_1^\circ, \dots, E_r^\circ$ ($r \ge 1$).

Third, for every $p_{x,a} \in \Sigma_{\widehat{U}}$ and every boundary point $q = (\rho, \omega) \in \partial\widehat{U} \cap B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ with $0 < \rho < \rho_x/2$ and $\omega \in \partial\widehat{\Lambda_{x,a}}$, the open directional spherical link of $S_{\rho_x/2}(\widehat{\Lambda_{x,a}})$ at $(\rho,\omega)$ is the \emph{open spherical suspension} $\mathrm{Susp}^\circ(V_\omega) := \{\cos t\,\partial_\rho + \sin t\, v : t \in (0,\pi),\; v \in V_\omega\} \subset S^{k-1}$ of the separated open directional link $V_\omega \subsetneq S^{k-2}$ of $\widehat{\Lambda_{x,a}}$ at $\omega$ (for $k = 2$, $V_\omega$ is a single point in $S^0$). Since both suspension poles $\pm\partial_\rho$ lie in $\partial\mathrm{Susp}^\circ(V_\omega)$, any bounding great $(k-2)$-sphere must contain $\pm\partial_\rho$; hence $\mathrm{Susp}^\circ(V_\omega)$ is an open hemisphere of $S^{k-1}$ if and only if $V_\omega = \mathrm{Susp}^\circ(V_\omega) \cap \partial_\rho^\perp$ is an open hemisphere of $S^{k-2}$ (for $k = 2$, an open $0$-hemisphere is a single point of $S^0$). Therefore $q = (\rho,\omega) \in \partial_{\mathrm{reg}}\widehat{U} \iff \omega \in \partial_{\mathrm{reg}}\widehat{\Lambda_{x,a}}$, and equivalently $q \in \Sigma_{\widehat{U}} \iff \omega \in \Sigma_{\widehat{\Lambda_{x,a}}}$.
\end{proof}

\begin{lemma}[The double of a spherical domain]
\label{lem:spherical-double}
Let $U \subset S^k$ ($k \ge 1$) be a proper spherical polyhedral domain with facets $E_j^\circ$ and reflections $\tau_j$ as in Lemma~\ref{lem:completion}, and let $J_k \in O(k+1) \setminus SO(k+1)$ be a linear reflection. Glue the two spaces $U \cup \partial_{\mathrm{reg}}\widehat{U}$ and $J_k(U) \cup J_k(\partial_{\mathrm{reg}}\widehat{U})$ along each facet $E_j^\circ$ by the map $J_k \circ \tau_j$, and let
\[
L^\circ := \bigl(U \cup \partial_{\mathrm{reg}}\widehat{U}\bigr)^+ \;\cup_{\{J_k \circ \tau_j\}}\; \bigl(J_k(U) \cup J_k(\partial_{\mathrm{reg}}\widehat{U})\bigr)^-
\]
be the resulting smooth manifold of constant curvature $+1$. Let $L := \overline{(L^\circ, d_{L^\circ})}$ be its metric completion, and let $\Sigma_L := L \setminus L^\circ$. Then $(L, \Sigma_L)$ is a compact, connected spherical cone $k$-manifold (Definition~\ref{def:cone-manifold}(1)), and the $1$-Lipschitz folding map $\pi_{\mathrm{fold}} : L \to \widehat{U}$ restricts to a bijection $\Sigma_L \to \Sigma_{\widehat{U}}$.
\end{lemma}

\begin{proof}
Again we use induction on $k$. For $k = 1$, $U$ is an open arc of length $\alpha$. Gluing the two closed intervals at both endpoints yields a circle $L = L^\circ$ of length $2\alpha > 0$ with $\Sigma_L = \emptyset$, which is a compact spherical cone $1$-manifold.

Now let $k \ge 2$, and suppose that the lemma holds in dimension $k-1$.
Each gluing map $J_k \circ \tau_j$ is an orientation-preserving isometry sending the outward normal of $U^+$ along $E_j^\circ$ to the inward normal of $U^-$ along $J_k(E_j^\circ)$, so $L^\circ$ is a connected smooth constant-curvature-$+1$ manifold (including every point $p_{x,a} \in \partial_{\mathrm{reg}}\widehat{U}$, where two open half-balls glue to a round open ball in $S^k$). To identify the completion $L$ and singular locus $\Sigma_L := L \setminus L^\circ$, note four facts:
\begin{enumerate}
\item[\textup{(1)}] the folding map $\pi_{\mathrm{fold}} : L^\circ \to U \cup \partial_{\mathrm{reg}}\widehat{U} \subset \widehat{U}$ ($z^+ \mapsto z$, $w^- \mapsto J_k^{-1}(w)$) is well-defined across each $E_j^\circ$ (since $\tau_j|_{E_j^\circ} = \mathrm{id}$) and is locally $1$-Lipschitz on every chart of $L^\circ$ (restricting to a local isometry on $U^\pm$ and folding $(x', x_k) \mapsto (x', |x_k|)$ in charts around the glued facets), hence does not increase curve lengths, is $1$-Lipschitz in $(d_{L^\circ}, d_{\widehat{U}})$, and extends uniquely to a $1$-Lipschitz map $\pi_{\mathrm{fold}} : L \to \widehat{U}$;
\item[\textup{(2)}] each inclusion $\iota^\pm|_U : U \hookrightarrow L^\circ$ (with $\iota^-(z) := (J_k(z))^-$) is $1$-Lipschitz from $(U, d_U)$ to $(L^\circ, d_{L^\circ})$ (every path in $U$ embeds with the same length into $U^\pm \subset L^\circ$) and satisfies $\pi_{\mathrm{fold}} \circ \iota^\pm|_U = \mathrm{id}_U$, so $\iota^\pm|_U$ is an isometric embedding in the metric $d_{L^\circ}$ and extends uniquely to an isometric embedding $\iota^\pm : \widehat{U} \hookrightarrow L$ (agreeing with the canonical inclusion on $\partial_{\mathrm{reg}}\widehat{U}$ by continuity in local half-ball charts);
\item[\textup{(3)}] since $\widehat{U}$ is compact, $\iota^+(\widehat{U}) \cup \iota^-(\widehat{U})$ is compact (hence closed) in $L$ and contains the dense subset $L^\circ$, whence $L = \iota^+(\widehat{U}) \cup \iota^-(\widehat{U})$ is compact and $\Sigma_L = L \setminus L^\circ \subset \iota^+(\Sigma_{\widehat{U}}) \cup \iota^-(\Sigma_{\widehat{U}})$;
\item[\textup{(4)}] for every $p = p_{x,a} \in \Sigma_{\widehat{U}}$, picking any $\omega \in \partial_{\mathrm{reg}}\widehat{\Lambda_{x,a}}$ (nonempty by Lemma~\ref{lem:completion}(b)), the radial sequence $q_n = (\rho_x/(4n), \omega)$ lies in $\partial_{\mathrm{reg}}\widehat{U}$ (by Lemma~\ref{lem:completion}(c)) and converges to $p$ in $\widehat{U}$; since $\iota^+(q_n) = \iota^-(q_n)$ in $L^\circ$, continuity yields $\iota^+(p) = \iota^-(p)$, and this common point lies in $\Sigma_L = L \setminus L^\circ$ because $\pi_{\mathrm{fold}}(L^\circ) = U \cup \partial_{\mathrm{reg}}\widehat{U}$ is disjoint from $\Sigma_{\widehat{U}}$; thus $\pi_{\mathrm{fold}}|_{\Sigma_L} : \Sigma_L \to \Sigma_{\widehat{U}}$ is a bijection.
\end{enumerate}
Near any $p \in \Sigma_L$ with unique projection $p_{x,a} = \pi_{\mathrm{fold}}(p) \in \Sigma_{\widehat{U}}$, Lemma~\ref{lem:completion}(c) shows that $\partial_{\mathrm{reg}}\widehat{U} \cap B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ is the punctured cone over $\partial_{\mathrm{reg}}\widehat{\Lambda_{x,a}}$ and $\Sigma_{\widehat{U}} \cap B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ is $S_{\rho_x/2}(\Sigma_{\widehat{\Lambda_{x,a}}}) \cup \{p_{x,a}\}$. Since $\tau_j$ is the identity on $E_j^\circ$, the space $L^\circ$ consists, after folding back by $J_k^{-1}$, of two copies of $U \cup \partial_{\mathrm{reg}}\widehat{U}$ that are glued by the identity. The same holds for the double of $\widehat{\Lambda_{x,a}}$, one dimension lower. Gluing the two regular punctured spherical cones $(0,\rho_x/2) \times (\Lambda_{x,a}^\circ \cup \partial_{\mathrm{reg}}\widehat{\Lambda_{x,a}})$ (equipped with $d\rho^2 + \sin^2\!\rho\, g$) across $\partial_{\mathrm{reg}}\widehat{U}$ and passing to the completion inside $L$ (using~(1)--(4)) therefore produces the spherical cone $S_{\rho_x/2}(L_p)$ over the completed double $(L_p, \Sigma_{L_p})$ of $\widehat{\Lambda_{x,a}}$, carrying $\Sigma_L \cap S_{\rho_x/2}(L_p)$ onto $S_{\rho_x/2}(\Sigma_{L_p}) \cup \{p\}$. Because $\pi_{\mathrm{fold}} : L \to \widehat{U}$ is $1$-Lipschitz, we have $B_L(p, \rho_x/4) \subset \pi_{\mathrm{fold}}^{-1}(B_{\widehat{U}}(p_{x,a}, \rho_x/4)) = S_{\rho_x/4}(L_p)$, and any curve in $L^\circ$ joining two points $z_1, z_2 \in S_{\rho_x/4}(L_p) \cap L^\circ$ (at radii $\rho_1, \rho_2 < \rho_x/4$) that leaves $S_{\rho_x/2}(L_p)$ projects to a curve in $\widehat{U}$ leaving $B_{\widehat{U}}(p_{x,a}, \rho_x/2)$ of length at least $(\rho_x/2 - \rho_1) + (\rho_x/2 - \rho_2) > \rho_x/2$ (strictly exceeding the infimum length $\le \rho_1 + \rho_2 < \rho_x/2$ of paths in $S_{\rho_x/2}(L_p^\circ)$ passing arbitrarily close to $p$, since $L_p^\circ$ is connected); thus $B_L(p, \rho_x/4) \cong S_{\rho_x/4}(L_p)$ isometrically with the metric of $L$. By the induction hypothesis, $(L_p, \Sigma_{L_p})$ is a compact, connected spherical cone $(k-1)$-manifold. This completes the induction.
\end{proof}

\subsection{The double}
\label{app:double-proof}

\begin{proof}[Proof of Proposition~\ref{prop:polytope-double}]
For~(a), we repeat the constructions of Section~\ref{app:spherical-domains} for $Q = \overline{\Omega} \subset \mathbb{R}^d$, with affine hyperplanes in place of great spheres and Euclidean cones in place of spherical cones. Let $\mathcal{K}_Q$ be the finite simplicial complex that we obtain in this way from the hyperplanes of $Q$.
Every open boundary $(d-1)$-simplex of $\mathcal{K}_Q$ lifts uniquely into $\partial_{\mathrm{reg}}\widehat{Q}$, and each connected component $F_k^\circ$ of $\partial_{\mathrm{reg}}\widehat{Q}$ injects locally isometrically into a unique affine hyperplane $H_k$ with constant outward normal $n_k$ (these are the hyperplanes of the facets of $Q$, so the reflections generate the same group $\Gamma(Q)$). Every gluing map $\psi_k = J \circ \tau_k$ has linear part $J R_k \in SO(d)$, maps $F_k^\circ$ onto $J(F_k^\circ)$ via $x \mapsto J(x)$, and sends the outward normal $n_k$ of $Q^+$ to the inward normal $J(-n_k)$ of $Q^-$, making $M^\circ$ a connected oriented flat $d$-manifold.
The proofs of Lemmas~\ref{lem:completion} and~\ref{lem:spherical-double}, with Euclidean cones, show that
$\widehat{Q}$ and $M = \overline{(M^\circ, d_{M^\circ})}$ are compact, $\pi_{\mathrm{fold}}|_{\Sigma} : \Sigma \to \Sigma_{\widehat{Q}}$ is a bijection, and every $p \in \Sigma = M \setminus M^\circ$ has an open ball $B_M(p, \rho_p/4)$ isometric to the Euclidean cone $C_{\rho_p/4}(L_p)$ over the compact, connected spherical cone $(d-1)$-manifold $(L_p, \Sigma_{L_p})$ of Lemma~\ref{lem:spherical-double}, carrying $\Sigma$ onto $C_{\rho_p/4}(\Sigma_{L_p}) \cup \{p\}$. Thus $(M,\Sigma)$ satisfies Definition~\ref{def:cone-manifold}(2).

For (b), $\Pi$ is well-defined and $2$-to-$1$ on $SM^\circ_{\mathrm{int}}$ (which has full $\nu$-measure since $\bigcup_{k=1}^m F_k^\circ$ has $d$-dimensional measure zero), and since $\Pi$ is a local $2$-to-$1$ isometry on $SM^\circ_{\mathrm{int}}$, $\Pi_*\nu = \mu_Q$. To verify that $\Pi \circ \Psi_t = \Phi_t \circ \Pi$ holds $\nu$-a.e., also if $Q$ touches itself at points of $\partial_{\mathrm{reg}}\widehat{Q}$, let $\pi_Q : \widehat{Q} \to Q$ be the projection, and let $Z := \bigcup_{k=1}^m F_k^\circ \cap \pi_Q^{-1}(\Sigma_Q) \subset M^\circ$ be the set of all points of the glued facets that lie over $\Sigma_Q$. Because $\Sigma_Q$ lies in the $(d-2)$-skeleton of the finite simplicial complex $\mathcal{K}_Q$, $Z$ is covered by finitely many smooth embedded submanifolds $Z_1, \dots, Z_s \subset M^\circ$ of dimension $\le d - 2$. For each $Z_i$, the geodesic flow map $(z,v,t) \mapsto \Psi_t(z,v)$ is smooth on its open domain of definition in $S Z_i \times \mathbb{R}$, whose dimension is at most $(d - 2) + (d - 1) + 1 = 2d - 2 < 2d - 1 = \dim(SM^\circ)$; hence its image $\mathcal{N}_i \subset SM^\circ$ has $\nu$-measure zero (we cover the domain by countably many compact sets), so $\mathcal{N} := \bigcup_{i=1}^s \mathcal{N}_i$ satisfies $\nu(\mathcal{N}) = 0$. Likewise, for each facet $F_k^\circ$, the set of tangent vectors $S_0 F_k^\circ := \{(z,v) \in S F_k^\circ : v \in T_z F_k^\circ\} \subset SM^\circ$ is a smooth embedded submanifold of dimension $(d - 1) + (d - 2) = 2d - 3$, so the image $\mathcal{T}_k \subset SM^\circ$ of the smooth flow map $(z,v,t) \mapsto \Psi_t(z,v)$ on its open domain of definition in $S_0 F_k^\circ \times \mathbb{R}$ (dimension $2d - 2 < 2d - 1$) has $\nu(\mathcal{T}_k) = 0$; hence $\mathcal{T} := \bigcup_{k=1}^m \mathcal{T}_k$ is $\Psi_t$-invariant with $\nu(\mathcal{T}) = 0$. Let $\mathcal{R}_Q := \mathcal{R} \setminus (\mathcal{N} \cup \mathcal{T})$. This set is invariant under $\Psi_t$ and has full $\nu$-measure. If a geodesic with initial data in $\mathcal{R}_Q$ crosses a glued facet $F_k^\circ$, then it crosses transversely and at a point of $F_k^\circ \setminus Z$. This point lies over a facet $\mathcal{F}_j^\circ$ of $Q$ in the same hyperplane $H_k$, with the same reflection $R_k$. Near such a point the glued facets form a piece of a single hyperplane. So transverse crossings are isolated in time, and they cannot accumulate on a compact time interval $[a,b]$ with $\gamma([a,b]) \subset M^\circ$. At each isolated crossing from $\mathrm{int}(Q^+)$ through $x \in F_k^\circ \setminus Z$ with outgoing velocity $v$, the straight continuation into $\mathrm{int}(Q^-)$ enters at $(\psi_k(x), d\psi_k(v)) = (J(x), J R_k v)$, projecting under $\Pi$ immediately after crossing to $(x, R_k v)$, which is specular reflection at $F_k^\circ$ (and symmetrically from $Q^-$ to $Q^+$). Thus for each $(x,v) \in \mathcal{R}_Q \cap SM^\circ_{\mathrm{int}}$, $\Pi(\Psi_t(x,v)) = \Phi_t(\Pi(x,v))$ holds for all $t \in \mathbb{R}$ outside its discrete set of collision times; in particular, for every fixed $t \in \mathbb{R}$, $\Pi \circ \Psi_t = \Phi_t \circ \Pi$ holds $\nu$-a.e.\ on $SM^\circ_{\mathrm{int}}$ (specifically on the full-measure subset $\mathcal{R}_Q \cap SM^\circ_{\mathrm{int}} \cap \Psi_t^{-1}(SM^\circ_{\mathrm{int}})$).

For (c), because $M^\circ$ is flat, parallel transport depends only on the based homotopy class of a loop in $M^\circ$. Every piecewise smooth loop in $M^\circ$ based at $x_0 \in \mathrm{int}(Q^+)$ is based-homotopic in $M^\circ$ to a piecewise smooth loop intersecting the hypersurface $\bigcup_{k=1}^m F_k^\circ$ transversely (obtained by a small smooth perturbation in flat charts along a finite cover of the loop). By compactness of the parameter interval, such a transverse representative crosses facets $F_{i_1}^\circ,\dots,F_{i_{2r}}^\circ$ only finitely many times, and necessarily an even number of times since it begins and ends in $\mathrm{int}(Q^+)$. Crossing $F_j^\circ$ from $Q^+$ to $Q^-$ and returning across $F_i^\circ$ from $Q^-$ to $Q^+$ produces affine holonomy $\psi_i^{-1} \circ \psi_j = \tau_i \circ \tau_j$ with linear part $R_i R_j \in \Gamma^+(Q)$. Since $\Omega$ is path-connected, every pair $(F_i^\circ, F_j^\circ)$ is realized by such a transverse loop, so $\mathrm{Hol}(M^\circ) = \langle R_i R_j \rangle = \Gamma^+(Q)$.
\end{proof}

\section{Smoothing and the Pestov identities}
\label{app:analysis}

\subsection{Smoothing and cutoff functions}
\label{app:smoothing}

We first give the precise form of the smoothing in Section~\ref{subsec:mollification}. Then we prove Lemmas~\ref{lem:log-cutoff}, \ref{lem:orbit-avg}, and~\ref{lem:mode-transfer}, in this order.

Fix a smooth, nonnegative, radial function $\zeta \in C_c^\infty(\mathbb{R}^d)$ with $\mathrm{supp}(\zeta) \subset B(0,1)$ and $\int_{\mathbb{R}^d} \zeta(z)\, dz = 1$, and set $\zeta_\varepsilon(z) := \varepsilon^{-d} \zeta(z/\varepsilon)$. Let $c_0 = c_0(M) \in (0,1/2]$ be the constant of Lemma~\ref{lem:cone-geometry}(b), and set
\[
\Lambda_0 := \left\lceil \frac{4}{c_0} \right\rceil + 2, \qquad \Lambda_1 := \Lambda_0 + 2.
\]
Then for every $\varepsilon > 0$ and every $x \in M^\circ$ with $r(x) > (\Lambda_0-2)\varepsilon$, the flat ball $B_M(x, 4\varepsilon)$ lies in $M^\circ$ and is globally isometric to the Euclidean ball $B_{\mathbb{R}^d}(0,4\varepsilon)$, and every $y \in B_M(x, 2\varepsilon)$ satisfies $r(y) > (\Lambda_0-4)\varepsilon \ge 2\varepsilon$.

For any $g \in L^1_{\mathrm{loc}}(SM^\circ)$ and any $x \in M^\circ$ with $r(x) > (\Lambda_0-2)\varepsilon$, define the radial spatial mollification $(S_\varepsilon g)(x,v)$ in the isometric flat ball $B_M(x, 4\varepsilon)$ (identifying tangent fibers across the flat ball by parallel transport) via
\begin{equation}
\label{eq:mollifier-def}
(S_\varepsilon g)(x,v) := \int_{\mathbb{R}^d} \zeta_\varepsilon(z)\, g(x - z, v)\, dz.
\end{equation}
Because $\zeta$ is radial ($SO(d)$-invariant), \eqref{eq:mollifier-def} is independent of the choice of flat chart at $x$. When $g \in L^2(SM^\circ)$ (or more generally $g \in L^2_{\mathrm{loc}}(M^\circ; L^2(S^{d-1}))$) satisfies $\mathrm{supp}(g) \subset S\{r \ge \Lambda_1\varepsilon\}$, extending $S_\varepsilon g$ by $0$ on $S\{r \le (\Lambda_1-1)\varepsilon\}$ yields $S_\varepsilon g \in C_c^\infty(M^\circ; L^2(S^{d-1}))$ supported in $S\{r \ge (\Lambda_1-1)\varepsilon\}$ (here and below, $C_c^\infty(M^\circ; L^2(S^{d-1}))$ denotes smooth compactly supported sections of the flat fiber bundle $x \mapsto L^2(S_x M^\circ, \sigma)$).

\begin{lemma}[Smoothing]
\label{lem:mollifier}
Assume $\Sigma \neq \emptyset$. For every $\varepsilon > 0$, set $D_\varepsilon := \{x \in M^\circ : r(x) > (\Lambda_0-2)\varepsilon\}$ and $A_\varepsilon := \{x \in M^\circ : r(x) \ge \Lambda_1\varepsilon\}$, and extend $S_\varepsilon g$ by $0$ off $SD_\varepsilon$ whenever $\mathrm{supp}(g) \subset SA_\varepsilon$.
\begin{enumerate}
\item[\textup{(a)}] For every $w \in L^2(SM^\circ)$,
\[
\|S_\varepsilon w\|_{L^2(SD_\varepsilon)} \le \|w\|_{L^2(SM^\circ)}, \qquad \|\nabla_x S_\varepsilon w\|_{L^2(SD_\varepsilon)} \le C_\zeta \varepsilon^{-1}\|w\|_{L^2(SM^\circ)},
\]
where $C_\zeta = \|\nabla \zeta\|_{L^1(\mathbb{R}^d)}$; for $w \in L^\infty(SM^\circ)$, $\|S_\varepsilon w\|_{L^\infty(SD_\varepsilon)} \le \|w\|_\infty$. Moreover,
\begin{equation}
\label{eq:eps-grad-zero}
\lim_{\varepsilon \downarrow 0} \varepsilon \|\nabla_x S_\varepsilon w\|_{L^2(SD_\varepsilon)} = 0 \qquad \text{for every fixed } w \in L^2(SM^\circ).
\end{equation}
\item[\textup{(b)}] For $g \in L^2(SM^\circ)$ supported in $SA_\varepsilon$ and $u \in L^2(SM^\circ)$,
\[
\langle u, S_\varepsilon g \rangle_{L^2(SM^\circ)} = \langle S_\varepsilon u, g \rangle_{L^2(SA_\varepsilon)}.
\]
\item[\textup{(c)}] On $SD_\varepsilon$, $S_\varepsilon$ commutes with fiberwise spherical-harmonic projections $P_j$ (Section~\ref{subsec:sh-decomp}) on $L^2(SM^\circ)$, with $\nabla_x, X, \nabla^\perp, X_\pm$ on $H^{1,0}_{\mathrm{loc}}(SM^\circ)$, and with $X$ distributionally whenever $u, Xu \in L^2_{\mathrm{loc}}(SM^\circ)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (b) and (c) follow from $\zeta(-z) = \zeta(z)$ and $SO(d)$-invariance of $\zeta$ in isometric flat balls $B_M(x, 4\varepsilon)$. For (a), consider the integral kernel $K_\varepsilon(x,y) := \zeta_\varepsilon(d_M(x,y))\mathbf{1}_{d_M(x,y) < \varepsilon}$ on $D_\varepsilon \times M^\circ$ (with unitary fiberwise parallel transport along the unique minimizing segment in $B_M(x, 4\varepsilon)$). For every $x \in D_\varepsilon$, $B_M(x,\varepsilon)$ is globally Euclidean, so the row integral $\int_{M^\circ} K_\varepsilon(x,y)\, d\mathrm{Vol}_d(y) = \int_{\mathbb{R}^d} \zeta_\varepsilon(z)\, dz = 1$. Conversely, if $K_\varepsilon(x,y) > 0$ for some $x \in D_\varepsilon$ (where $r(x) > (\Lambda_0-2)\varepsilon \ge 4\varepsilon/c_0$), then $d_M(x,y) < \varepsilon$ and $1$-Lipschitzness of $r$ give $r(y) > (4/c_0 - 1)\varepsilon$, hence $c_0 r(y) > (4 - c_0)\varepsilon > \varepsilon$. Thus every nonzero column at $y$ is supported inside the globally Euclidean ball $B_M(y,\varepsilon)$, giving column integral $\int_{D_\varepsilon} K_\varepsilon(x,y)\, d\mathrm{Vol}_d(x) \le \int_{B_M(y,\varepsilon)} \zeta_\varepsilon(d_M(x,y))\, d\mathrm{Vol}_d(x) = 1$, and analogously $\int_{D_\varepsilon} |\nabla_x K_\varepsilon(x,y)|\, d\mathrm{Vol}_d(x) \le C_\zeta/\varepsilon$ (and the same row bound $C_\zeta/\varepsilon$). Schur's test and fiberwise unitarity of parallel transport therefore yield $\|S_\varepsilon w\|_{L^2(SD_\varepsilon)} \le \|w\|_{L^2(SM^\circ)}$ and $\varepsilon\|\nabla_x S_\varepsilon w\|_{L^2(SD_\varepsilon)} \le C_\zeta\|w\|_{L^2(SM^\circ)}$. For any $\varphi \in C_c^\infty(SM^\circ)$, $\nabla_x S_\varepsilon \varphi = S_\varepsilon(\nabla_x \varphi)$ for all sufficiently small $\varepsilon$, whence $\varepsilon\|\nabla_x S_\varepsilon \varphi\|_{L^2(SD_\varepsilon)} \le \varepsilon\|\nabla_x \varphi\|_{L^2(SM^\circ)} \to 0$; by density of $C_c^\infty(SM^\circ)$ in $L^2(SM^\circ)$ and the uniform bound $C_\zeta$, \eqref{eq:eps-grad-zero} follows for every $w \in L^2(SM^\circ)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:log-cutoff}]
Define the globally Lipschitz function $\tilde{\psi}_\eta : M^\circ \to [0,1]$ by
\[
\tilde{\psi}_\eta(x) := \min\!\left(1,\, \max\!\left(0,\, \frac{\log(r(x)/\eta^2)}{\log(1/\eta)}\right)\right).
\]
Then $\tilde{\psi}_\eta \equiv 0$ on $\{r \le \eta^2\}$, $\tilde{\psi}_\eta \equiv 1$ on $\{r \ge \eta\}$, and since $r$ is $1$-Lipschitz ($|\nabla_x r| \le 1$ a.e.\ by Rademacher's theorem), $|\nabla_x \tilde{\psi}_\eta(x)| \le (r(x)\log(1/\eta))^{-1}$ for a.e.\ $x \in \{\eta^2 \le r \le \eta\}$ and $0$ elsewhere. Decomposing $\{\eta^2 \le r \le \eta\}$ into $N_\eta = \lceil \log_2(1/\eta) \rceil$ dyadic shells $A_k := \{2^{k-1}\eta^2 \le r \le 2^k \eta^2\}$ ($k = 1,\dots,N_\eta$) and applying Lemma~\ref{lem:cone-geometry}(a) gives
\[
\int_{M^\circ} |\nabla_x \tilde{\psi}_\eta|^2\, d\mathrm{Vol}_d
\le \sum_{k=1}^{N_\eta} \frac{\mathrm{Vol}_d(\{r \le 2^k \eta^2\})}{(2^{k-1}\eta^2)^2 (\log(1/\eta))^2}
\le \sum_{k=1}^{N_\eta} \frac{4 C_1}{(\log(1/\eta))^2}
= \frac{4 C_1 N_\eta}{(\log(1/\eta))^2} \le \frac{C_2'}{\log(1/\eta)}.
\]
Since $\mathrm{supp}(\tilde{\psi}_\eta) \subset \{r \ge \eta^2\}$ and $\nabla_x \tilde{\psi}_\eta$ is supported in $\{\eta^2 \le r \le \eta\}$, apply the radial spatial mollifier $S_\varepsilon$ at scale $\varepsilon := \frac{1}{16} c_0 \eta^2$. Since $c_0 \in (0, 1/2]$, the constants $\Lambda_0 = \lceil 4/c_0 \rceil + 2$ and $\Lambda_1 = \Lambda_0 + 2$ satisfy $(\Lambda_0-2)\varepsilon < \Lambda_1\varepsilon \le \frac{4 + 5c_0}{16}\eta^2 < \frac{1}{2}\eta^2 < \eta^2$, so $\mathrm{supp}(\tilde{\psi}_\eta) \subset \{r \ge \eta^2\} \subset \{r \ge \eta^2/2\} \subset A_\varepsilon \subset D_\varepsilon$, and $S_\varepsilon \tilde{\psi}_\eta \equiv 0$ on $D_\varepsilon \cap \{r \le 3\eta^2/4\}$ (as $\varepsilon \le \eta^2/32 < \eta^2/4$). Extending $S_\varepsilon \tilde{\psi}_\eta$ by $0$ off $D_\varepsilon$ (as in Lemma~\ref{lem:mollifier}) therefore yields a function $\psi_\eta \in C_c^\infty(M^\circ)$ with $0 \le \psi_\eta \le 1$, $\psi_\eta \equiv 1$ on $\{r \ge 2\eta\}$, $\psi_\eta \equiv 0$ on $\{r \le \eta^2/2\}$, and $\|\nabla_x \psi_\eta\|_{L^2(M^\circ)} = \|S_\varepsilon(\nabla_x \tilde{\psi}_\eta)\|_{L^2(D_\varepsilon)} \le \|\nabla_x \tilde{\psi}_\eta\|_{L^2(M^\circ)}$; relabeling $2\eta \mapsto \eta$ gives $\psi_\eta \equiv 0$ on $\{r \le \eta^2/8\}$ and \eqref{eq:log-cutoff-energy}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:orbit-avg}]
Part (a) follows immediately from Lemma~\ref{lem:full-measure-flow}(a) at $T = T_\varepsilon = s/\varepsilon$. For (b), if $r(x) < \Lambda_1\varepsilon$, then $\Psi_t(\Psi_{-t}(x,v)) = (x,v)$ has $r < \Lambda_1\varepsilon$ for every $t \in [0,T_\varepsilon]$, so $\Psi_{-t}(x,v) \notin G_\varepsilon$ and $g_\varepsilon(x,v) = 0$. The bound $\|g_\varepsilon\|_\infty \le H$ is immediate, and since $e^{i\lambda t} f(\Psi_{-t}(x,v)) = f(x,v)$ a.e., $g_\varepsilon - f = -\frac{1}{T_\varepsilon}\int_0^{T_\varepsilon} e^{i\lambda t}(f \mathbf{1}_{SM^\circ \setminus G_\varepsilon}) \circ \Psi_{-t}\, dt$, whence Minkowski's inequality gives $\|g_\varepsilon - f\|_2 \le H \nu(SM^\circ \setminus G_\varepsilon)^{1/2} \le \sqrt{C_3}\, H\sqrt{s + \varepsilon^2}$.

For (c), substituting $u = t - h$ gives
\[
\frac{e^{-i\lambda h} g_\varepsilon \circ \Psi_h - g_\varepsilon}{h}
= \frac{1}{T_\varepsilon}\left[\frac{1}{h}\int_{-h}^0 e^{i\lambda u}(f\mathbf{1}_{G_\varepsilon}) \circ \Psi_{-u}\, du - \frac{1}{h}\int_{T_\varepsilon - h}^{T_\varepsilon} e^{i\lambda u}(f\mathbf{1}_{G_\varepsilon}) \circ \Psi_{-u}\, du\right],
\]
which by strong continuity of $u \mapsto e^{i\lambda u} U_{-u}$ converges in $L^2(\nu)$ as $h \to 0$ to $F_\varepsilon := \frac{1}{T_\varepsilon}(f\mathbf{1}_{G_\varepsilon} - e^{i\lambda T_\varepsilon}(f\mathbf{1}_{G_\varepsilon})\circ\Psi_{-T_\varepsilon})$. Testing against any $\varphi \in C_c^\infty(SM^\circ)$ and using $\nu$-invariance of $\Psi_h$ gives $\langle F_\varepsilon, \varphi \rangle = \langle g_\varepsilon, -A\varphi \rangle$, so $A g_\varepsilon = F_\varepsilon$ distributionally. Both terms of $F_\varepsilon$ vanish where $r(x) < \Lambda_1\varepsilon$ (as $0, T_\varepsilon \in [0,T_\varepsilon]$), and $\|A g_\varepsilon\|_2 \le 2H/T_\varepsilon = B\varepsilon$.

For (d), smoothness in $x$, support in $\{r \ge (\Lambda_1-1)\varepsilon\}$, $\|w_\varepsilon\|_\infty \le H$, and $\|\nabla_x w_\varepsilon\|_2 \le C_\zeta H/\varepsilon$ follow from Lemma~\ref{lem:mollifier}(a). Choosing $\chi \in C_c^\infty(M^\circ)$ with $\chi \equiv 1$ on $\{r \ge (\Lambda_1-\frac{1}{2})\varepsilon\}$ and $\mathrm{supp}(\chi) \subset \{r > (\Lambda_1-1)\varepsilon\}$, Lemma~\ref{lem:mollifier}(b)--(c) gives $\langle w_\varepsilon, -A\varphi \rangle = \langle g_\varepsilon, -A(\chi S_\varepsilon \varphi) \rangle = \langle A g_\varepsilon, \chi S_\varepsilon \varphi \rangle = \langle S_\varepsilon(A g_\varepsilon), \varphi \rangle$ for every $\varphi \in C_c^\infty(SM^\circ)$, proving $A w_\varepsilon = S_\varepsilon(A g_\varepsilon)$ and $\|A w_\varepsilon\|_2 \le \|A g_\varepsilon\|_2 \le B\varepsilon$. Finally, since each $\Omega_j(S^{d-1})$ is a finite-dimensional space of smooth functions on $S^{d-1}$, $(w_\varepsilon)_j = P_j w_\varepsilon \in C_c^\infty(M^\circ; \Omega_j)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mode-transfer}]
Let $\psi_\eta \in C_c^\infty(M^\circ)$ be the logarithmic capacity cutoffs of Lemma~\ref{lem:log-cutoff}, with $0 \le \psi_\eta \le 1$, $\psi_\eta \equiv 1$ on $\{r \ge \eta\}$, and $\|\nabla_x \psi_\eta\|_{L^2(M^\circ)} = O((\log\frac{1}{\eta})^{-1/2}) \to 0$ as $\eta \downarrow 0$. Then $\psi_\eta u \in H^{1,0}(SM^\circ)$ is compactly supported in $M^\circ$, $\|\psi_\eta u - u\|_2 \to 0$ by dominated convergence, and
\[
\|\nabla_x(\psi_\eta u) - \nabla_x u\|_2
\le \|(\psi_\eta - 1)\nabla_x u\|_2 + \|(\nabla_x \psi_\eta) u\|_2
\le \|(\psi_\eta - 1)\nabla_x u\|_2 + H \|\nabla_x \psi_\eta\|_{L^2(M^\circ,\mu)} \xrightarrow{\;\eta \downarrow 0\;} 0.
\]
For each fixed $\eta$, radial mollification $S_\tau(\psi_\eta u) \in C_c^\infty(M^\circ; \Omega_j)$ ($0 < \tau \ll c_0 \eta^2$) converges strongly to $\psi_\eta u$ in $H^{1,0}(SM^\circ)$ as $\tau \downarrow 0$. Extracting a diagonal sequence $u^{(n)} = S_{\tau_n}(\psi_{\eta_n} u) \in C_c^\infty(M^\circ; \Omega_j)$ gives $u^{(n)} \to u$ strongly in $H^{1,0}(SM^\circ)$. Since $X_\pm$, $\nabla^\perp$, and $\Pi_{\mathrm{div}=0}(\nabla^\perp)$ are bounded linear maps $H^{1,0}(M^\circ; \Omega_j) \to L^2$, passing to the strong $H^{1,0}$ limit transfers Lemma~\ref{lem:pestov-local} and \eqref{eq:Xpm-adjoint} to every mode $w_j$. Taking complex conjugates in $\langle i\lambda w_{m+1}, X_+ w_m \rangle = -i\lambda \langle X_- w_{m+1}, w_m \rangle$ gives \eqref{eq:mode-ibp}.
\end{proof}

\subsection{The Pestov identities}
\label{app:pestov}

We prove Lemma~\ref{lem:pestov-local} together with the pointwise identities behind it.

\begin{lemma}[Pointwise identities]
\label{lem:pestov-pointwise}
Let $d \ge 2$.
\begin{enumerate}
\item[\textup{(a)}] On $C^\infty(SM^\circ)$, the following pointwise identities hold:
\begin{align}
\nabla^v (Xu) - X(\nabla^v u) &= \nabla^\perp u, \label{eq:comm1}\\
\mathrm{div}_v(\nabla^\perp u) &= \tfrac{1}{2}\bigl(\Delta_v(Xu) - X(\Delta_v u) - (d-1)Xu\bigr), \label{eq:divperp-gen}\\
X\Delta_v(Xu) - \mathrm{div}_v(X^2 \nabla^v u) &= -(d-1) X^2 u. \label{eq:flat-pestov-op}
\end{align}
In particular, for every $u_j \in C^\infty(M^\circ,\Omega_j)$ ($j \ge 0$),
\begin{equation}
\label{eq:divperp-mode}
\mathrm{div}_v(\nabla^\perp u_j) = -(j+d-1) X_+ u_j + (j-1) X_- u_j.
\end{equation}
\item[\textup{(b)}] For every $u \in C_c^\infty(SM^\circ)$,
\begin{equation}
\label{eq:flat-pestov-L2}
\|\nabla^v Xu\|_2^2 - \|X\nabla^v u\|_2^2 = (d-1)\|Xu\|_2^2.
\end{equation}
\item[\textup{(c)}] For $d \ge 3$ and $j \ge 1$, the gradient part in the Hodge decomposition of Lemma~\ref{lem:pestov-local}(b) satisfies, at every $x \in M^\circ$,
\begin{equation}
\label{eq:hodge-grad}
\|\Pi_{\mathrm{grad}}(\nabla^\perp u_j)(x,\cdot)\|_{L^2(S^{d-1})}^2
= \frac{j+d-1}{j+1}\|X_+ u_j(x,\cdot)\|_{L^2(S^{d-1})}^2
+ \frac{j-1}{j+d-3}\|X_- u_j(x,\cdot)\|_{L^2(S^{d-1})}^2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:pestov-local} and~\ref{lem:pestov-pointwise}]
\emph{The pointwise identities.} Work in a flat chart on $M^\circ$, and at a fixed $v \in S^{d-1}$ choose an orthonormal basis $e_1,\dots,e_{d-1}$ of $T_v S^{d-1} = v^\perp$. For any $w \in v^\perp$, differentiating $Xu = v \cdot \nabla_x u$ in direction $w$ on $S^{d-1}$ gives
\[
(\nabla^v Xu) \cdot w = w \cdot \nabla_x u + v \cdot \nabla_x(\partial_{v,w} u) = (\nabla^\perp u)\cdot w + (X\nabla^v u)\cdot w,
\]
proving \eqref{eq:comm1}. For any smooth vector field $Z(x,v) \in T_v S^{d-1}$, evaluating $\mathrm{div}_v Z = \sum_{a=1}^{d-1} (\partial_{v,e_a} Z)\cdot e_a$ along the spherical geodesics $\gamma_a(t) = \cos t\, v + \sin t\, e_a$ (for which $\gamma_a''(0) = -v \perp Z$) yields two identities:
\begin{align}
\mathrm{div}_v(\nabla^\perp u) &= \sum_{a=1}^{d-1} \partial_{v,e_a}\bigl(\nabla_x u - (v\cdot\nabla_x u)v\bigr)\cdot e_a
= \sum_{a=1}^{d-1} e_a\cdot\nabla_x(\partial_{v,e_a} u) - (d-1)Xu, \label{eq:divperp-calc}\\
\mathrm{div}_v(XZ) - X(\mathrm{div}_v Z) &= \sum_{a=1}^{d-1} e_a\cdot\nabla_x(Z\cdot e_a) =: \mathrm{div}^\perp Z. \label{eq:divX-comm}
\end{align}
Setting $Z = \nabla^v u$ in \eqref{eq:divX-comm} gives $\mathrm{div}^\perp(\nabla^v u) = \sum_{a=1}^{d-1} e_a \cdot \nabla_x(\partial_{v,e_a} u)$, so comparing with \eqref{eq:divperp-calc} gives
\begin{equation}
\label{eq:div-cancel}
\mathrm{div}_v(\nabla^\perp u) - \mathrm{div}^\perp(\nabla^v u) = -(d-1)Xu.
\end{equation}
On the other hand, applying $\mathrm{div}_v$ to \eqref{eq:comm1} gives
\[
\Delta_v(Xu) = \mathrm{div}_v(X\nabla^v u) + \mathrm{div}_v(\nabla^\perp u)
= X(\Delta_v u) + \mathrm{div}^\perp(\nabla^v u) + \mathrm{div}_v(\nabla^\perp u).
\]
Substituting $\mathrm{div}^\perp(\nabla^v u) = \mathrm{div}_v(\nabla^\perp u) + (d-1)Xu$ from \eqref{eq:div-cancel} yields \eqref{eq:divperp-gen}. To obtain \eqref{eq:flat-pestov-op}, note that in flat coordinates $\partial_{x_a}$ commutes with $\partial_{x_b}$, so $\mathrm{div}^\perp(X Z) = X(\mathrm{div}^\perp Z)$; applying \eqref{eq:comm1}, \eqref{eq:divX-comm}, and \eqref{eq:div-cancel} in turn gives
\begin{align*}
X\Delta_v(Xu) - \mathrm{div}_v(X^2\nabla^v u)
&= X\mathrm{div}_v(X\nabla^v u + \nabla^\perp u) - \mathrm{div}_v\bigl(X(X\nabla^v u)\bigr) \\
&= -\mathrm{div}^\perp(X\nabla^v u) + X\mathrm{div}_v(\nabla^\perp u) \\
&= X\bigl(\mathrm{div}_v(\nabla^\perp u) - \mathrm{div}^\perp(\nabla^v u)\bigr)
= -(d-1) X^2 u.
\end{align*}
Specializing \eqref{eq:divperp-gen} to $u_j \in \Omega_j$ (where $-\Delta_v u_j = \kappa_j u_j$, $-\Delta_v(X_+ u_j) = \kappa_{j+1} X_+ u_j$, and for $j \ge 1$, $-\Delta_v(X_- u_j) = \kappa_{j-1} X_- u_j$, while $X_- u_0 = 0$) gives $\frac{1}{2}(-\kappa_{j+1}+\kappa_j-(d-1)) = -(j+d-1)$ on $X_+ u_j$ and, for $j \ge 1$, $\frac{1}{2}(-\kappa_{j-1}+\kappa_j-(d-1)) = j-1$ on $X_- u_j$, proving \eqref{eq:divperp-mode}.

\emph{The integrated identities.} Pairing \eqref{eq:flat-pestov-op} with $u \in C_c^\infty(SM^\circ)$ and integrating by parts using $X^* = -X$ and $(\nabla^v)^* = -\mathrm{div}_v$ gives
\[
\|\nabla^v Xu\|_2^2 - \|X\nabla^v u\|_2^2
= \langle u, X\Delta_v Xu - \mathrm{div}_v(X^2 \nabla^v u) \rangle
= -(d-1)\langle u, X^2 u \rangle = (d-1)\|Xu\|_2^2,
\]
proving \eqref{eq:flat-pestov-L2}. On the other hand, expanding via \eqref{eq:comm1} gives
\begin{align*}
\|\nabla^v Xu\|_2^2 - \|X\nabla^v u\|_2^2
&= \langle \nabla^\perp u, \nabla^v Xu \rangle + \langle \nabla^v Xu - \nabla^\perp u, \nabla^\perp u \rangle \\
&= -2\,\mathrm{Re}\langle \mathrm{div}_v(\nabla^\perp u), Xu \rangle - \|\nabla^\perp u\|_2^2.
\end{align*}
Equating the two expressions yields $\|\nabla^\perp u\|_2^2 = -2\,\mathrm{Re}\langle \mathrm{div}_v(\nabla^\perp u), Xu \rangle - (d-1)\|Xu\|_2^2$. Substituting $u = u_j$ and \eqref{eq:divperp-mode} (with $X_+ u_j \perp X_- u_j$) gives
\[
\|\nabla^\perp u_j\|_2^2 = \bigl(2(j+d-1) - (d-1)\bigr)\|X_+ u_j\|_2^2 + \bigl(-2(j-1) - (d-1)\bigr)\|X_- u_j\|_2^2,
\]
which simplifies to \eqref{eq:P1}.

\emph{The Hodge decomposition.} Let $d \ge 3$ and $j \ge 1$. For fixed $x \in M^\circ$, the gradient component of $\nabla^\perp u_j(x,\cdot)$ is $\nabla^v \phi$, where $\phi \in C^\infty(S^{d-1})$ solves $\Delta_v \phi = \mathrm{div}_v(\nabla^\perp u_j) = -(j+d-1)X_+ u_j + (j-1)X_- u_j$. Since $-\Delta_v|_{\Omega_{j+1}} = (j+1)(j+d-1)$ and $-\Delta_v|_{\Omega_{j-1}} = (j-1)(j+d-3)$ (and the $X_-$-term vanishes identically at $j=1$), the unique mean-zero solution is
\[
\phi = \frac{1}{j+1} X_+ u_j - \frac{\mathbf{1}_{j \ge 2}}{j+d-3} X_- u_j.
\]
Hence $\|\nabla^v \phi\|_{L^2(S^{d-1})}^2 = -\langle \phi, \Delta_v \phi \rangle_{L^2(S^{d-1})}$ equals the right-hand side of \eqref{eq:hodge-grad}. Integrating \eqref{eq:hodge-grad} over $x \in M^\circ$ and subtracting from \eqref{eq:P1} gives \eqref{eq:P2} after the elementary simplifications
\[
(2j+d-1) - \frac{j+d-1}{j+1} = \frac{j(2j+d)}{j+1}, \qquad
(2j+d-3) + \frac{j-1}{j+d-3} = \frac{(j+d-2)(2j+d-4)}{j+d-3}.
\]
Finally, setting $t := d - 4$ gives the polynomial identity
\[
(j+1)(j+d-2)(2j+d-4) - j(2j+d)(j+d-3) = t^2 + 2t = (d-4)(d-2),
\]
so dividing \eqref{eq:P2} by $\frac{(j+d-2)(2j+d-4)}{j+d-3} > 0$ yields \eqref{eq:P3}.

\emph{Dimension two.} When $d = 2$, write $u_0(x,\theta) = c(x)$ and $u_j(x,\theta) = a_j(x)e^{ij\theta} + b_j(x)e^{-ij\theta}$ ($j \ge 1$) in oriented flat charts, with $\partial = \frac{1}{2}(\partial_{x_1} - i\partial_{x_2})$ and $\bar\partial = \frac{1}{2}(\partial_{x_1} + i\partial_{x_2})$; globally, $a_j$ and $b_j$ are smooth compactly supported sections of the flat unitary line bundles $\mathcal{L}_{\pm j}$ associated with the characters $e^{\pm ij\theta}$ of $SO(2)$ (specifically, under an oriented flat chart change rotating $\theta \mapsto \theta' = \theta + \beta$ with locally constant transition angle $\beta$, invariance of $u_j = a_j e^{ij\theta} + b_j e^{-ij\theta}$ transforms the coefficients by $a_j' = e^{-ij\beta} a_j$ and $b_j' = e^{ij\beta} b_j$; each bundle carries the flat metric connection $d$, while $\partial : C_c^\infty(M^\circ; \mathcal{L}_k) \to C_c^\infty(M^\circ; \mathcal{L}_{k+1})$ and $\bar\partial : C_c^\infty(M^\circ; \mathcal{L}_k) \to C_c^\infty(M^\circ; \mathcal{L}_{k-1})$ act globally between adjacent character bundles). Then $X = e^{i\theta}\partial + e^{-i\theta}\bar\partial$, so $X_+ u_0 = (\partial c)e^{i\theta} + (\bar\partial c)e^{-i\theta}$, $X_+ u_j = (\partial a_j)e^{i(j+1)\theta} + (\bar\partial b_j)e^{-i(j+1)\theta}$ ($j \ge 1$), and $X_- u_j = (\bar\partial a_j)e^{i(j-1)\theta} + (\partial b_j)e^{-i(j-1)\theta}$ ($j \ge 2$). Let $s$ be a compactly supported smooth section of a flat unitary line bundle (with flat metric connection $d$). Then $s\, d\bar{s}$ is a globally well-defined compactly supported smooth $\mathbb{C}$-valued $1$-form on $M^\circ$ with $d(s\, d\bar{s}) = ds \wedge d\bar{s} = (\partial_{x_1} s\,\overline{\partial_{x_2} s} - \partial_{x_2} s\,\overline{\partial_{x_1} s})\, dx_1 \wedge dx_2$ in every oriented flat chart; Stokes' theorem gives $\int_{M^\circ} (\partial_{x_1} s\,\overline{\partial_{x_2} s} - \partial_{x_2} s\,\overline{\partial_{x_1} s})\, d\mu = 0$, so $\|\partial s\|_2^2 = \|\bar\partial s\|_2^2 = \frac{1}{4}\|\nabla_x s\|_2^2$. Applying this to $c, a_j, b_j$ yields \eqref{eq:P2-d2}.
\end{proof}

\subsection{The key identity}
\label{app:key-identity}

In dimension $d = 3$ we need a more general form of Lemma~\ref{lem:key-identity}, in which the terms have weights. We prove this form. If all weights are equal to $1$, then $L_m^{(\xi)}$ and $Q_m^{(\xi)}$ below are the same as $L_m$ and $Q_m$, the last sum in \eqref{eq:B1-weights} is zero, and we obtain Lemma~\ref{lem:key-identity}.

Fix an integer $m \ge 0$ and a bounded nondecreasing weight sequence $\xi = (\xi_j)_{j \ge 0}$ satisfying $1 \le \xi_j \le C_0$. We define an operator $L_m^{(\xi)}$ on $H^{1,0}(SM^\circ)$ by
\begin{equation}
\label{eq:Lm-def}
\bigl(L_m^{(\xi)} u\bigr)_{j+1} := \xi_j (X_+ u_j - X_- u_{j+2}) \quad (j \ge m), \qquad
\bigl(L_m^{(\xi)} u\bigr)_k := 0 \quad (0 \le k \le m).
\end{equation}
This operator is local in $x$. Let $A := X - i\lambda$ for a fixed $\lambda \in \mathbb{R}$.

\begin{lemma}[The key identity with weights]
\label{lem:bilinear-id}
Let $m \ge 0$, $\lambda \in \mathbb{R}$, $A := X - i\lambda$, and let $(\xi_j)_{j \ge m}$ be a nondecreasing sequence with $1 \le \xi_j \le C_0$ ($C_0 \ge 1$).
\begin{enumerate}
\item[\textup{(a)}] For every measurable set $E \subset M^\circ$ and every $u \in L^2(SM^\circ)$ that lies in $H^{1,0}$ on a neighborhood of $E$,
\begin{equation}
\label{eq:Lm-L2-bound}
\|L_m^{(\xi)} u\|_{L^2(SE)} \le \sqrt{2}\, C_0 \|\nabla_x u\|_{L^2(SE)}.
\end{equation}
Moreover, $L_m^{(\xi)}(S_\delta u) = S_\delta(L_m^{(\xi)} u)$ at all points where $S_\delta$ is defined, for every $\delta > 0$ and all $u \in H^{1,0}_{\mathrm{loc}}(SM^\circ)$.
\item[\textup{(b)}] For all $u, \tilde{u} \in C_c^\infty(SM^\circ)$ (or $u, \tilde{u} \in H^{1,0}(SM^\circ)$ compactly supported in $SM^\circ$ away from $\Sigma$),
\begin{equation}
\label{eq:B1-weights}
2 Q_m^{(\xi)}(u,\tilde{u}) = \langle Au, L_m^{(\xi)} \tilde{u} \rangle + \langle L_m^{(\xi)} u, A\tilde{u} \rangle
- \xi_m C_m(u,\tilde{u}) - \sum_{j=m+1}^\infty (\xi_j - \xi_{j-1}) C_j(u,\tilde{u}),
\end{equation}
where the Hermitian sesquilinear forms $Q_m^{(\xi)}$ and $C_j$ are defined by
\begin{align}
Q_m^{(\xi)}(u,\tilde{u}) &:= \xi_m \langle X_+ u_m, X_+ \tilde{u}_m \rangle
+ \xi_{m+1}\langle X_+ u_{m+1}, X_+ \tilde{u}_{m+1} \rangle \nonumber\\
&\qquad + \sum_{j=m+2}^\infty \Bigl(\xi_j \langle X_+ u_j, X_+ \tilde{u}_j \rangle - \xi_{j-2}\langle X_- u_j, X_- \tilde{u}_j \rangle\Bigr), \label{eq:Qm-def}\\
C_j(u,\tilde{u}) &:= i\lambda \langle X_+ u_j, \tilde{u}_{j+1} \rangle - i\lambda \langle u_{j+1}, X_+ \tilde{u}_j \rangle \qquad (j \ge 0). \label{eq:Cj-def}
\end{align}
In particular, on the diagonal, $C_j(u,u) = -2\,\mathrm{Re}\langle i\lambda u_{j+1}, X_+ u_j \rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), by orthogonality of spherical-harmonic modes and $|a - b|^2 \le 2(|a|^2 + |b|^2)$,
\begin{align*}
\|L_m^{(\xi)} u\|_{L^2(SE)}^2
&= \sum_{j=m}^\infty \xi_j^2 \|X_+ u_j - X_- u_{j+2}\|_{L^2(SE)}^2 \\
&\le 2 C_0^2 \sum_{j=0}^\infty \bigl(\|X_+ u_j\|_{L^2(SE)}^2 + \|X_- u_j\|_{L^2(SE)}^2\bigr)
\le 2 C_0^2 \|\nabla_x u\|_{L^2(SE)}^2,
\end{align*}
using \eqref{eq:mode-grad-norm} on $E$ (which holds pointwise in $x$ after integrating over $S^{d-1}$). Commutation with $S_\delta$ follows from Lemma~\ref{lem:mollifier}(c).

For (b), since $(Au)_{j+1} = X_+ u_j + X_- u_{j+2} - i\lambda u_{j+1}$, summing over $j \ge m$ gives
\begin{align*}
\langle Au, L_m^{(\xi)} \tilde{u} \rangle + \langle L_m^{(\xi)} u, A\tilde{u} \rangle
&= \sum_{j=m}^\infty \xi_j \Bigl(\langle X_+ u_j + X_- u_{j+2} - i\lambda u_{j+1},\, X_+ \tilde{u}_j - X_- \tilde{u}_{j+2} \rangle \\
&\qquad\qquad + \langle X_+ u_j - X_- u_{j+2},\, X_+ \tilde{u}_j + X_- \tilde{u}_{j+2} - i\lambda \tilde{u}_{j+1} \rangle\Bigr).
\end{align*}
In the spatial-derivative part, the cross-terms $\pm \langle X_+ u_j, X_- \tilde{u}_{j+2} \rangle$ and $\pm \langle X_- u_{j+2}, X_+ \tilde{u}_j \rangle$ cancel identically, leaving
\[
2\sum_{j=m}^\infty \xi_j \Bigl(\langle X_+ u_j, X_+ \tilde{u}_j \rangle - \langle X_- u_{j+2}, X_- \tilde{u}_{j+2} \rangle\Bigr)
= 2 Q_m^{(\xi)}(u,\tilde{u}),
\]
after re-indexing $j + 2 \mapsto j$ in the $X_-$ sum (absolutely convergent since $\nabla_x u, \nabla_x \tilde{u} \in L^2$).
In the $\lambda$-part, the $j$-th summand is
\[
\xi_j \Bigl(-i\lambda \langle u_{j+1}, X_+ \tilde{u}_j \rangle + i\lambda \langle u_{j+1}, X_- \tilde{u}_{j+2} \rangle + i\lambda \langle X_+ u_j, \tilde{u}_{j+1} \rangle - i\lambda \langle X_- u_{j+2}, \tilde{u}_{j+1} \rangle\Bigr).
\]
Using $(X_-)^* = -X_+$ on compactly supported $H^{1,0}$ functions \eqref{eq:Xpm-adjoint}, we have $\langle u_{j+1}, X_- \tilde{u}_{j+2} \rangle = -\langle X_+ u_{j+1}, \tilde{u}_{j+2} \rangle$ and $-\langle X_- u_{j+2}, \tilde{u}_{j+1} \rangle = \langle u_{j+2}, X_+ \tilde{u}_{j+1} \rangle$. Thus the $j$-th summand equals
\[
\xi_j \bigl(C_j(u,\tilde{u}) - C_{j+1}(u,\tilde{u})\bigr).
\]
Since $|C_j(u,\tilde{u})| \le |\lambda|(\|X_+ u_j\|_2\|\tilde{u}_{j+1}\|_2 + \|u_{j+1}\|_2\|X_+ \tilde{u}_j\|_2) \to 0$ as $j \to \infty$ (as $\sum_j (\|X_+ u_j\|_2^2 + \|u_j\|_2^2) < \infty$) and $\xi_j$ is bounded, summation by parts gives
\[
\sum_{j=m}^\infty \xi_j \bigl(C_j(u,\tilde{u}) - C_{j+1}(u,\tilde{u})\bigr)
= \xi_m C_m(u,\tilde{u}) + \sum_{j=m+1}^\infty (\xi_j - \xi_{j-1}) C_j(u,\tilde{u}).
\]
Combining the spatial and $\lambda$ parts yields \eqref{eq:B1-weights}.
\end{proof}

\subsection{The limit identity}
\label{app:limit}

In this section we prove Proposition~\ref{prop:B2}. We first write $Q_m$ as the difference of a nonnegative form and a small remainder. Let $e_{d,k}^+ := \max(e_{d,k}, 0)$. For $d \ge 3$ and every integer $m \ge 0$ we put
\begin{align*}
Q_m^{(\mathrm{pos})}(u,\tilde{u}) &:= \langle X_+ u_m, X_+ \tilde{u}_m \rangle + \langle X_+ u_{m+1}, X_+ \tilde{u}_{m+1} \rangle \\
&\quad + \sum_{k=m+2}^\infty \Bigl(c_{d,k}\langle \Pi_{\mathrm{div}=0}(\nabla^\perp u_k), \Pi_{\mathrm{div}=0}(\nabla^\perp \tilde{u}_k) \rangle + e_{d,k}^+\langle X_+ u_k, X_+ \tilde{u}_k \rangle\Bigr),
\end{align*}
and for $d = 2$ the form $Q_m^{(\mathrm{pos})}(u,\tilde{u})$ consists of the first two terms only. The remainder is
\[
R_m(u,\tilde{u}) := \sum_{k=m+2}^\infty r_k \langle X_+ u_k, X_+ \tilde{u}_k \rangle \quad (d = 3), \qquad R_m \equiv 0 \quad (d \neq 3).
\]
By Lemma~\ref{lem:pestov-local}(b)--(c), Remark~\ref{rem:wlsc}, and polarization, for every $d \ge 2$, every $m \ge 0$, and all $u,\tilde{u} \in C_c^\infty(M^\circ; L^2(S^{d-1}))$,
\begin{equation}
\label{eq:Qm-split}
Q_m(u,\tilde{u}) = Q_m^{(\mathrm{pos})}(u,\tilde{u}) - R_m(u,\tilde{u}).
\end{equation}
Moreover, $Q_m^{(\mathrm{pos})}(u,\tilde{u}) = \langle \mathcal{D}_m(u), \mathcal{D}_m(\tilde{u}) \rangle_{\mathcal{H}_m}$ with
\[
\mathcal{D}_m(u) := \Bigl(X_+ u_m,\, X_+ u_{m+1},\, \bigl\{\sqrt{c_{d,k}}\,\Pi_{\mathrm{div}=0}(\nabla^\perp u_k)\bigr\}_{k \ge m+2},\, \bigl\{\sqrt{e_{d,k}^+}\, X_+ u_k\bigr\}_{k \ge m+2}\Bigr) \qquad (d \ge 3)
\]
and $\mathcal{D}_m(u) := (X_+ u_m, X_+ u_{m+1})$ for $d = 2$. Here $\mathcal{H}_m$ is the Hilbert direct sum of the corresponding $L^2$-spaces. Every coordinate of $\mathcal{D}_m(u)$ is a bounded linear map in the variable $v$, applied to $\nabla_x u_k$ for a single $k$ (Remark~\ref{rem:wlsc}).

\begin{lemma}[Bounds at one scale]
\label{lem:single-scale}
Fix $s \in (0,1)$. There exists a finite constant $M_s = M_s(s, H, \lambda, M, \zeta) \ge 0$, independent of $\varepsilon \in (0,s/2)$ and $m \ge 0$, such that for every $\varepsilon \in (0,s/2)$ and every $m \ge 0$,
\[
\|X_+ (w_\varepsilon)_m\|_2 \le M_s, \quad
\|\mathcal{D}_m(w_\varepsilon)\|_{\mathcal{H}_m}^2 = Q_m^{(\mathrm{pos})}(w_\varepsilon, w_\varepsilon) \le M_s^2, \quad
\|\nabla_x (w_\varepsilon)_m\|_2 \le \sqrt{2m + d + 2}\, M_s.
\]
\end{lemma}

The proof gives $M_s^2 = 8\sqrt{2}\, C_\zeta H^2/s + 2\lambda^2 H^2$. For $d = 3$ the remainder $R_m$ is subtracted in \eqref{eq:Qm-split}, and $Q_m$ need not be nonnegative. In this case we take slowly increasing weights. Their increase over two steps is large enough to pay both for $r_k$ and for the additional terms $(\xi_j - \xi_{j-1}) C_j$ in \eqref{eq:B1-weights}.

\begin{proof}
By Lemma~\ref{lem:orbit-avg}(d) and Lemma~\ref{lem:bilinear-id}(a), for any weight sequence $1 \le \xi_j \le C_0$,
\[
\bigl|\langle A w_\varepsilon, L_m^{(\xi)} w_\varepsilon \rangle\bigr|
\le \|A w_\varepsilon\|_2 \cdot \sqrt{2}\, C_0 \|\nabla_x w_\varepsilon\|_2
\le \sqrt{2}\, C_0 B C_\zeta H =: K_0,
\]
independent of $\varepsilon$ and $m$. Setting $u = \tilde{u} = w_\varepsilon$ in \eqref{eq:B1-weights}:

\emph{Cases $d = 2$ and $d \ge 4$:} Take $\xi_j \equiv 1$ ($C_0 = 1$, $R_m \equiv 0$). Using Young's inequality
$|C_m(w_\varepsilon, w_\varepsilon)| \le 2|\lambda|\|(w_\varepsilon)_{m+1}\|_2 \|X_+ (w_\varepsilon)_m\|_2 \le \|X_+ (w_\varepsilon)_m\|_2^2 + \lambda^2 H^2$
together with $\|X_+ (w_\varepsilon)_m\|_2^2 \le Q_m^{(\mathrm{pos})}(w_\varepsilon, w_\varepsilon)$, identity \eqref{eq:B1-weights} gives
\[
\|X_+ (w_\varepsilon)_m\|_2^2 \le Q_m^{(\mathrm{pos})}(w_\varepsilon, w_\varepsilon) \le 2 K_0 + \lambda^2 H^2.
\]

\emph{Case $d = 3$:} Take the explicit bounded nondecreasing weight sequence
\[
\xi_k := 2 - \frac{1}{k+1} \in [1, 2) \qquad (k \ge 0, \; C_0 = 2),
\]
so $\xi_k - \xi_{k-1} = \frac{1}{k(k+1)} > 0$. By \eqref{eq:P3-d3}, for every $k \ge 2$,
\[
\xi_k \|X_+ (w_\varepsilon)_k\|_2^2 - \xi_{k-2}\|X_- (w_\varepsilon)_k\|_2^2
= \xi_{k-2} c_{3,k}\|\Pi_{\mathrm{div}=0}(\nabla^\perp (w_\varepsilon)_k)\|_2^2 + \delta_k \|X_+ (w_\varepsilon)_k\|_2^2,
\]
where elementary algebra gives
\[
\delta_k := \xi_k - \xi_{k-2}(1 + r_k)
= \frac{4k^2 + 1}{(k-1)(k+1)^2(2k-1)} > \frac{1}{k^2} \qquad (\forall k \ge 2),
\]
since $\delta_k - k^{-2} = \frac{k^3(2k-1) + 4k^2 + (k-1)}{k^2(k-1)(k+1)^2(2k-1)} > 0$. Bounding each $C_j(w_\varepsilon, w_\varepsilon)$ in \eqref{eq:B1-weights} by Young's inequality:
\begin{align*}
\xi_m |C_m| &\le \xi_m \|X_+ (w_\varepsilon)_m\|_2^2 + \xi_m \lambda^2 \|(w_\varepsilon)_{m+1}\|_2^2,\\
(\xi_{m+1} - \xi_m)|C_{m+1}| &\le \xi_{m+1}\|X_+ (w_\varepsilon)_{m+1}\|_2^2 + \lambda^2 \|(w_\varepsilon)_{m+2}\|_2^2,\\
(\xi_j - \xi_{j-1})|C_j| &\le \frac{1}{j^2}\|X_+ (w_\varepsilon)_j\|_2^2 + \frac{\lambda^2}{(j+1)^2}\|(w_\varepsilon)_{j+1}\|_2^2 \\
&\le \delta_j \|X_+ (w_\varepsilon)_j\|_2^2 + \lambda^2 \|(w_\varepsilon)_{j+1}\|_2^2 \qquad (j \ge m+2).
\end{align*}
Subtracting these from $2 Q_m^{(\xi)}(w_\varepsilon, w_\varepsilon)$ in \eqref{eq:B1-weights} and using $\xi_k \ge 1$ and $\sum_{j=0}^\infty \|(w_\varepsilon)_j\|_2^2 \le H^2$ yields
\begin{align*}
\|X_+ (w_\varepsilon)_m\|_2^2 &+ \|X_+ (w_\varepsilon)_{m+1}\|_2^2 \\
&+ \sum_{k=m+2}^\infty \Bigl(2 c_{3,k}\|\Pi_{\mathrm{div}=0}(\nabla^\perp (w_\varepsilon)_k)\|_2^2 + \delta_k \|X_+ (w_\varepsilon)_k\|_2^2\Bigr)
\le 2 K_0 + 2\lambda^2 H^2.
\end{align*}
In particular, both $\|X_+ (w_\varepsilon)_m\|_2^2$ and $Q_m^{(\mathrm{pos})}(w_\varepsilon, w_\varepsilon)$ are uniformly bounded by $2 K_0 + 2\lambda^2 H^2$.

Finally, the individual-mode gradient bound $\|\nabla_x (w_\varepsilon)_m\|_2 \le \sqrt{2m + d + 2}\, M_s$ follows from \eqref{eq:mode-grad-norm} and \eqref{eq:P1} for $d \ge 3$ ($\|\nabla_x u_m\|_2^2 = (2m+d)\|X_+ u_m\|_2^2 - (2m+d-4)\|X_- u_m\|_2^2 \le (2m+d)\|X_+ u_m\|_2^2$) and from \eqref{eq:P2-d2} for $d = 2$ ($\|\nabla_x u_m\|_2^2 \le 4\|X_+ u_m\|_2^2$).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:B2}]
By Lemma~\ref{lem:orbit-avg}(d), Lemma~\ref{lem:single-scale}, and weak sequential compactness of bounded sequences in Hilbert spaces (via a diagonal extraction over $j \in \mathbb{N}_0$), pass to a subsequence $\varepsilon_n \downarrow 0$ along which $w_{\varepsilon_n} \rightharpoonup w$ weakly in $L^2(SM^\circ,\nu)$ and $\nabla_x (w_{\varepsilon_n})_j \rightharpoonup \nabla_x w_j$ weakly in $L^2(SM^\circ; TM^\circ)$ for every $j \ge 0$.

\emph{Parts (a)--(b):} Since $\|w_{\varepsilon_n}\|_\infty \le H$, we have $\|w\|_\infty \le H$, and therefore $\|w_j(x,\cdot)\|_{L^2(S^{d-1})} \le \|w(x,\cdot)\|_{L^2(S^{d-1})} \le H$ for a.e.\ $x \in M^\circ$. For any $\varphi \in C_c^\infty(SM^\circ)$ and $n$ sufficiently large that $\mathrm{supp}(\varphi) \subset \{r \ge (\Lambda_1+1)\varepsilon_n\}$, Lemma~\ref{lem:mollifier}(b) and Lemma~\ref{lem:orbit-avg}(b) give
\[
|\langle w_{\varepsilon_n} - f, \varphi \rangle|
= |\langle g_{\varepsilon_n} - f, S_{\varepsilon_n}\varphi \rangle + \langle f, S_{\varepsilon_n}\varphi - \varphi \rangle|
\le \sqrt{C_3}\, H\sqrt{s + \varepsilon_n^2}\,\|\varphi\|_2 + H\|S_{\varepsilon_n}\varphi - \varphi\|_2.
\]
Letting $n \to \infty$ gives $|\langle w - f, \varphi \rangle| \le \sqrt{C_3}\, H\sqrt{s}\,\|\varphi\|_2$ for all $\varphi \in C_c^\infty(SM^\circ)$, so $\|w - f\|_2 \le \sqrt{C_3}\, H\sqrt{s}$. Similarly, $\langle w, -A\varphi \rangle = \lim_{n \to \infty} \langle A w_{\varepsilon_n}, \varphi \rangle = 0$ since $\|A w_{\varepsilon_n}\|_2 \le B\varepsilon_n \to 0$, so $Aw = 0$ distributionally. Weak lower semicontinuity gives $\|X_+ w_j\|_2 \le M_s$.

\emph{Part (c):} Fix $m \ge 0$. Every coordinate of $\mathcal{D}_m(u)$ is a bounded linear map in the variable $v$, applied to $\nabla_x u_k$ for a single $k$. So $\nabla_x (w_{\varepsilon_n})_k \rightharpoonup \nabla_x w_k$ gives coordinatewise weak convergence of $\mathcal{D}_m(w_{\varepsilon_n})$ to $\mathcal{D}_m(w)$ in every component of $\mathcal{H}_m$. Since $\|\mathcal{D}_m(w_{\varepsilon_n})\|_{\mathcal{H}_m} \le M_s$ uniformly in $n$ (Lemma~\ref{lem:single-scale}) and finite-support vectors are dense in $\mathcal{H}_m$, we conclude that $\mathcal{D}_m(w_{\varepsilon_n}) \rightharpoonup \mathcal{D}_m(w)$ weakly in $\mathcal{H}_m$.

Now substitute $u = w_{\varepsilon_n}$ and $\tilde{u} = w_{\varepsilon_\ell}$ into \eqref{eq:B1}, using \eqref{eq:Qm-split}, $A w_{\varepsilon_\ell} = S_{\varepsilon_\ell}(A g_{\varepsilon_\ell})$, and Lemma~\ref{lem:mollifier}(b)--(c):
\begin{align}
2\langle \mathcal{D}_m(w_{\varepsilon_n}), \mathcal{D}_m(w_{\varepsilon_\ell}) \rangle_{\mathcal{H}_m} &- 2 R_m(w_{\varepsilon_n}, w_{\varepsilon_\ell}) \nonumber\\
&= \langle A w_{\varepsilon_n}, L_m w_{\varepsilon_\ell} \rangle
+ \langle L_m(S_{\varepsilon_\ell} w_{\varepsilon_n}),\, A g_{\varepsilon_\ell} \rangle_{SA_{\varepsilon_\ell}}
- C_m(w_{\varepsilon_n}, w_{\varepsilon_\ell}). \label{eq:two-radius-pair}
\end{align}

First let $n \to \infty$ at fixed $\ell$ (writing $\delta := \varepsilon_\ell > 0$):
\begin{itemize}
\item $\langle \mathcal{D}_m(w_{\varepsilon_n}), \mathcal{D}_m(w_\delta) \rangle_{\mathcal{H}_m} \to \langle \mathcal{D}_m(w), \mathcal{D}_m(w_\delta) \rangle_{\mathcal{H}_m}$ since $\mathcal{D}_m(w_{\varepsilon_n}) \rightharpoonup \mathcal{D}_m(w)$ in $\mathcal{H}_m$;
\item for $d = 3$, each term $r_k \langle X_+ (w_{\varepsilon_n})_k, X_+ (w_\delta)_k \rangle$ converges to $r_k \langle X_+ w_k, X_+ (w_\delta)_k \rangle$ and is dominated by $M_s^2 r_k \in \ell^1$, so $R_m(w_{\varepsilon_n}, w_\delta) \to R_m(w, w_\delta)$ by dominated convergence;
\item $|\langle A w_{\varepsilon_n}, L_m w_\delta \rangle| \le (B\varepsilon_n)(\sqrt{2}\, C_\zeta H/\delta) \to 0$;
\item the operator $u \mapsto \mathbf{1}_{SA_\delta} L_m(S_\delta u)$ is bounded on $L^2(SM^\circ)$ (norm $\le \sqrt{2}\, C_\zeta/\delta$ by Lemmas~\ref{lem:mollifier}(a) and~\ref{lem:bilinear-id}(a)), so $w_{\varepsilon_n} \rightharpoonup w$ implies $\langle L_m(S_\delta w_{\varepsilon_n}), A g_\delta \rangle_{SA_\delta} \to \langle L_m(S_\delta w), A g_\delta \rangle_{SA_\delta}$;
\item $C_m(w_{\varepsilon_n}, w_\delta) \to C_m(w, w_\delta)$ since $X_+ (w_{\varepsilon_n})_m \rightharpoonup X_+ w_m$ and $(w_{\varepsilon_n})_{m+1} \rightharpoonup w_{m+1}$ weakly in $L^2$.
\end{itemize}
Letting $n \to \infty$ in \eqref{eq:two-radius-pair} therefore yields
\[
2\langle \mathcal{D}_m(w), \mathcal{D}_m(w_{\varepsilon_\ell}) \rangle_{\mathcal{H}_m} - 2 R_m(w, w_{\varepsilon_\ell})
= \langle L_m(S_{\varepsilon_\ell} w),\, A g_{\varepsilon_\ell} \rangle_{SA_{\varepsilon_\ell}} - C_m(w, w_{\varepsilon_\ell}).
\]

Now let $\ell \to \infty$:
\begin{itemize}
\item $\langle \mathcal{D}_m(w), \mathcal{D}_m(w_{\varepsilon_\ell}) \rangle_{\mathcal{H}_m} \to \|\mathcal{D}_m(w)\|_{\mathcal{H}_m}^2 = Q_m^{(\mathrm{pos})}(w,w)$ since $\mathcal{D}_m(w_{\varepsilon_\ell}) \rightharpoonup \mathcal{D}_m(w)$ in $\mathcal{H}_m$;
\item $R_m(w, w_{\varepsilon_\ell}) \to R_m(w,w)$ by dominated convergence on $M_s^2 r_k \in \ell^1$;
\item by Lemmas~\ref{lem:bilinear-id}(a) and~\ref{lem:orbit-avg}(c), and by \eqref{eq:eps-grad-zero} applied to the fixed $L^2$ function $w$,
\[
\bigl|\langle L_m(S_{\varepsilon_\ell} w),\, A g_{\varepsilon_\ell} \rangle_{SA_{\varepsilon_\ell}}\bigr|
\le \sqrt{2}\, B\, \varepsilon_\ell \|\nabla_x(S_{\varepsilon_\ell} w)\|_{L^2(SD_{\varepsilon_\ell})} \xrightarrow{\;\ell \to \infty\;} 0;
\]
\item $C_m(w, w_{\varepsilon_\ell}) \to C_m(w,w) = -2\,\mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle$.
\end{itemize}
Dividing by $2$ we obtain
\begin{equation}
\label{eq:B2-forms}
Q_m^{(\mathrm{pos})}(w,w) - R_m(w,w) = \mathrm{Re}\langle i\lambda w_{m+1}, X_+ w_m \rangle.
\end{equation}

It remains to write the left-hand side as in \eqref{eq:B2}. By parts~(a) and~(b), Lemma~\ref{lem:mode-transfer} applies to the modes of $w$; its proof uses nothing else about $w$. For $d \ge 3$ we use \eqref{eq:P3-short} for every $w_k$ with $k \ge m+2$. Then $\sum_{k \ge m+2} (\|X_+ w_k\|_2^2 - \|X_- w_k\|_2^2)$ is the difference of the convergent nonnegative series in $Q_m^{(\mathrm{pos})}(w,w)$ and $R_m(w,w)$. So it converges, and \eqref{eq:B2-forms} is the same as \eqref{eq:B2}. For $d = 2$ we have $R_m \equiv 0$, and all terms of the series in \eqref{eq:B2} are zero by \eqref{eq:P2-d2}.
\end{proof}

\subsection{The sum over the modes}
\label{app:mode-sum}

Here we prove \eqref{eq:step-B} for $d \ge 3$. As in Section~\ref{subsec:closure}, let $a_k = \|X_+ w_k\|_2^2$ and $b_k = \|X_- w_k\|_2^2$, let $b_0 = 0$, and let \eqref{eq:B2}$_m$ be the identity \eqref{eq:B2} for the index $m$. For an integer $J \ge 1$ we consider the finite sum
\[
2\sum_{m=0}^J \eqref{eq:B2}_m + (d-3)\,\eqref{eq:B2}_0 .
\]
The left-hand side of \eqref{eq:B2}$_m$ contains $a_k$ for all $k \ge m$, and it contains $-b_k$ for all $k \ge m+2$. So the coefficient of $a_k$ in the sum is $2(\min(k,J)+1) + (d-3)$, and for $k \ge 2$ the coefficient of $b_k$ is $-2\min(k-1,J+1) - (d-3)$. That is:
\begin{itemize}
\item for $k \le J$, the coefficient of $a_k$ is $2k+d-1$;
\item for $k \ge J+1$, the coefficient of $a_k$ is $2J+d-1$;
\item for $k = 1$, the term $b_1$ does not occur, and we write its coefficient as $0 = -(d-1) + 2 + (d-3)$;
\item for $2 \le k \le J$, the coefficient of $b_k$ is $-(2k+d-3) + 2$;
\item for $k = J+1$, the coefficient of $b_k$ is $-(2J+d-1) + 2$;
\item for $k \ge J+2$, the coefficient of $b_k$ is $-(2J+d-1)$.
\end{itemize}
Applying Lemma~\ref{lem:mode-transfer}(a)'s identity \eqref{eq:P1} ($\|\nabla^\perp w_k\|_2^2 = (2k+d-1)a_k - (2k+d-3)b_k$) on the left and Lemma~\ref{lem:finite-M-rhs} on the right yields
\begin{align*}
\sum_{k=0}^J \|\nabla^\perp w_k\|_2^2 &+ 2\sum_{k=1}^J b_k + (d-3)b_1 + 2 b_{J+1} + (2J+d-1)\sum_{k=J+1}^\infty (a_k - b_k) \\
&= \lambda^2 \sum_{j=0}^J \|w_j\|_2^2 + \mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle + (d-3)b_1.
\end{align*}
Cancel $(d-3)b_1$ from both sides and drop $2 b_{J+1} \ge 0$. For the tail $(2J+d-1)\sum_{k=J+1}^\infty (a_k - b_k)$:
\begin{itemize}
\item if $d \ge 4$, every term $a_k - b_k \ge 0$ by \eqref{eq:P3}, so the tail is nonnegative and may be dropped;
\item if $d = 3$, \eqref{eq:P3-d3} gives $a_k - b_k = c_{3,k}\|\Pi_{\mathrm{div}=0}(\nabla^\perp w_k)\|_2^2 - r_k a_k \ge -r_k M_s^2$, so dropping the nonnegative divergence-free part leaves only the error
\[
(2J+2)\sum_{k=J+1}^\infty r_k a_k \le M_s^2 (2J+2)\sum_{k=J+1}^\infty \frac{1}{2k^3 + 3k^2 - 1} \le M_s^2(J+1)\sum_{k=J+1}^\infty \frac{1}{k^3} \xrightarrow{\;J \to \infty\;} 0.
\]
\end{itemize}
Since also $|\mathrm{Re}\langle i\lambda w_{J+1}, X_+ w_J \rangle| \le |\lambda| M_s \|w_{J+1}\|_2 \to 0$, sending $J \to \infty$ yields
\eqref{eq:step-B}.

\section{Compact groups and reflections}
\label{app:groups}

\begin{proof}[Proof of Lemma~\ref{lem:haar-cocycle}]
Let $(T_R h)(v) := h(R^{-1} v)$ be the unitary representation of $O(d)$ on $L^2(S^{d-1},\sigma)$, which is strongly continuous (immediate on $C(S^{d-1})$ by uniform continuity, hence on $L^2$ by density). Let $\mu_G$ denote normalized Haar measure on the compact group $G$.

If $\lambda = 0$, then (a) holds trivially with $p_0 = 0$; when $G$ acts transitively on $S^{d-1}$, $T_R c = c$ in $L^2$ for all $R \in \Gamma$ (hence for all $R \in G$ by strong continuity), so integrating against $\mu_G$ and applying Fubini's theorem yields $c(v) = \int_G c(R^{-1} v)\, d\mu_G(R) = \int_{S^{d-1}} c\, d\sigma$ for $\sigma$-a.e.\ $v$ (since the pushforward of $\mu_G$ under $R \mapsto R^{-1} v$ is the unique $G$-invariant probability measure $\sigma$ on $S^{d-1}$), proving (c).

Now assume $\lambda \neq 0$. Since $c \not\equiv 0$, choose $\eta > 0$ such that the measurable set $E := \{v \in S^{d-1} : |c(v)| \ge \eta\}$ has $\sigma(E) > 0$. Define $\psi_E : \mathbb{R}^d \to [0, 4\sigma(E)]$ by
\[
\psi_E(y) := \int_E |e^{i y \cdot v} - 1|^2\, d\sigma(v) = 2\sigma(E) - 2\,\mathrm{Re}\int_{S^{d-1}} \mathbf{1}_E(v)\, e^{iy\cdot v}\, d\sigma(v).
\]
By dominated convergence, $\psi_E$ is continuous on $\mathbb{R}^d$. Moreover, $\psi_E(y) = 0 \iff y = 0$: if $y \neq 0$ and $\psi_E(y) = 0$, then $y \cdot v \in 2\pi\mathbb{Z}$ for $\sigma$-a.e.\ $v \in E$, impossible because each hyperplane slice $\{v \in S^{d-1} : y \cdot v = 2\pi k\}$ ($k \in \mathbb{Z}$) has $\sigma$-measure zero (as $d \ge 2$) while $\sigma(E) > 0$.

We claim that $\lim_{|y| \to \infty} \psi_E(y) = 2\sigma(E) > 0$, i.e., $\sup_{u \in S^{d-1}} \bigl|\int_{S^{d-1}} \mathbf{1}_E(v) e^{ir(u\cdot v)}\, d\sigma(v)\bigr| \to 0$ as $r \to \infty$. Given $\varepsilon > 0$, choose $h \in C(S^{d-1})$ with $\|\mathbf{1}_E - h\|_{L^1(S^{d-1},\sigma)} < \varepsilon$. For any $u \in S^{d-1}$, pick $R \in SO(d)$ with $R e_1 = u$; changing variables $v = Rw$ and disintegrating $\sigma$ along $s = w_1 \in [-1,1]$ gives
\[
\int_{S^{d-1}} h(v) e^{ir(u\cdot v)}\, d\sigma(v) = \int_{S^{d-1}} h(Rw) e^{ir w_1}\, d\sigma(w) = \int_{-1}^1 e^{irs}\, H_R(s)\, ds,
\]
where
\[
H_R(s) := c_d (1 - s^2)^{(d-3)/2} \int_{S^{d-2}} h\bigl(R(s e_1 + \sqrt{1-s^2}\,(0,\omega))\bigr)\, d\sigma_{S^{d-2}}(\omega) \in L^1([-1,1])
\]
(with $\sigma_{S^0}$ the two-point average on $\{\pm 1\}$ when $d = 2$, and $c_d \int_{-1}^1 (1-s^2)^{(d-3)/2}\, ds = 1$). Since $(1-s^2)^{(d-3)/2} \in L^1([-1,1])$ for all $d \ge 2$ and $h \in C(S^{d-1})$ is uniformly continuous, $R \mapsto H_R$ is continuous from the compact group $SO(d)$ to $L^1([-1,1])$. Hence $\{H_R : R \in SO(d)\}$ is compact in $L^1([-1,1])$; covering it by finitely many $L^1$-balls of radius $\varepsilon$ and applying the one-dimensional Riemann--Lebesgue lemma to their centers shows $\limsup_{r \to \infty} \sup_{u \in S^{d-1}} \bigl|\int_{S^{d-1}} \mathbf{1}_E(v) e^{ir(u\cdot v)}\, d\sigma(v)\bigr| \le 2\varepsilon$. Since $\varepsilon > 0$ is arbitrary, $\lim_{|y|\to\infty} \psi_E(y) = 2\sigma(E) > 0$. Consequently, $\delta(\varepsilon) := \inf_{|y| \ge \varepsilon} \psi_E(y) > 0$ for every $\varepsilon > 0$.

Now take any $(R_1, t_1), (R_2, t_2) \in \widetilde{\Gamma}$. By \eqref{eq:cocycle-eq}, $(T_{R_j} c)(v) = c(R_j^{-1} v) = e^{i\lambda t_j \cdot v} c(v)$ for $\sigma$-a.e.\ $v \in S^{d-1}$ ($j = 1, 2$). Subtracting directly and restricting the integral to $E$ (where $|c(v)| \ge \eta$) yields
\begin{align}
\|T_{R_1} c - T_{R_2} c\|_{L^2(S^{d-1})}^2
&= \int_{S^{d-1}} \bigl|e^{i\lambda(t_1 - t_2)\cdot v} - 1\bigr|^2 |c(v)|^2\, d\sigma(v) \nonumber\\
&\ge \eta^2 \psi_E\bigl(\lambda(t_1 - t_2)\bigr). \label{eq:psi-lipschitz}
\end{align}
If $R_1 = R_2$, then \eqref{eq:psi-lipschitz} gives $\psi_E(\lambda(t_1 - t_2)) = 0$, hence $\lambda t_1 = \lambda t_2$. Therefore $\beta(R) := \lambda t$ (for $(R,t) \in \widetilde{\Gamma}$) is a well-defined map $\beta : \Gamma \to \mathbb{R}^d$ satisfying the $1$-cocycle identity $\beta(R_1 R_2) = R_1 \beta(R_2) + \beta(R_1)$. Since $R \mapsto T_R c$ is uniformly continuous on the compact group $G$, for every $\varepsilon > 0$ there is a neighborhood $U$ of $I$ in $G$ such that $R_1^{-1} R_2 \in U \implies \|T_{R_1} c - T_{R_2} c\|_2^2 < \eta^2 \delta(\varepsilon) \implies \psi_E(\beta(R_1) - \beta(R_2)) < \delta(\varepsilon) \implies |\beta(R_1) - \beta(R_2)| < \varepsilon$. Thus $\beta$ is uniformly continuous on the dense subgroup $\Gamma \subset G$ and extends uniquely to a continuous $1$-cocycle $\beta : G \to \mathbb{R}^d$ satisfying $\beta(R_1 R_2) = R_1 \beta(R_2) + \beta(R_1)$ for all $R_1, R_2 \in G$.

Setting $p_0 := \int_G \beta(R)\, d\mu_G(R) \in \mathbb{R}^d$ and integrating $\beta(R_1 R_2) = R_1 \beta(R_2) + \beta(R_1)$ over $R_2 \in G$ using left-invariance of $\mu_G$ yields $p_0 = R_1 p_0 + \beta(R_1)$, i.e., $\beta(R) = (I - R) p_0$ for all $R \in G$. Thus $\lambda t = (I - R) p_0$ for all $(R,t) \in \widetilde{\Gamma}$, proving (a) and immediately (b) upon dividing by $\lambda \neq 0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:wm-spectral}]
Suppose $K \in L^2(\mathcal{X} \times \mathcal{X}, \mathfrak{m} \otimes \mathfrak{m})$ is $(T_t \times T_t)$-invariant and not constant a.e. Subtracting $\int K\, d(\mathfrak{m} \otimes \mathfrak{m})$ we may assume $\int K = 0$. Since $U_t$ has no nonconstant invariant functions, $T_t$ is ergodic, so the marginals $x \mapsto \int K(x,y)\, d\mathfrak{m}(y)$ and $y \mapsto \int K(x,y)\, d\mathfrak{m}(x)$ are $T_t$-invariant and mean-zero, hence identically zero a.e. The Hilbert--Schmidt integral operator $(Th)(x) := \int K(x,y) h(y)\, d\mathfrak{m}(y)$ is therefore a nonzero compact operator on $L^2_0(\mathcal{X},\mathfrak{m}) := \{h \in L^2 : \int h\, d\mathfrak{m} = 0\}$ commuting with every $U_t$. Thus $T^* T$ has a positive eigenvalue whose finite-dimensional eigenspace $E \subset L^2_0(\mathcal{X},\mathfrak{m})$ is $U_t$-invariant. Because $\{U_t|_E : t \in \mathbb{R}\}$ is a strongly continuous commuting family of unitary operators on the finite-dimensional space $E$, it admits a joint eigenvector $h \in E \setminus \{0\}$ with $U_t h = e^{i\lambda t} h$ for some $\lambda \in \mathbb{R}$, contradicting that every eigenfunction is constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reflection-density}]
The forward implication is immediate since $O(d)$ is infinite (for $d \ge 2$) and acts irreducibly on $\mathbb{R}^d$.

For the converse, assume $\Gamma$ is infinite and irreducible on $\mathbb{R}^d$, and put $G := \overline{\Gamma} \subset O(d)$. By Cartan's closed subgroup theorem, $G$ is a compact Lie subgroup of $O(d)$ with identity component $G^\circ \trianglelefteq G$ of finite index $[G : G^\circ] < \infty$ and Lie algebra $\mathfrak{g} := \mathrm{Lie}(G^\circ) \subset \mathfrak{so}(d)$. Because $\Gamma$ is infinite, $G$ is infinite, so $\dim G^\circ \ge 1$ and $\mathfrak{g} \neq \{0\}$.

If $d = 2$, then $\dim \mathfrak{so}(2) = 1$ forces $\mathfrak{g} = \mathfrak{so}(2)$, hence $G^\circ = SO(2)$; since $G$ contains a reflection ($\det = -1$), $G = O(2)$.

Assume now that $d \ge 3$. For $a,b \in \mathbb{R}^d$, write $a \wedge b := a b^{\mathsf{T}} - b a^{\mathsf{T}} \in \mathfrak{so}(d)$, so $(a \wedge b) w = (b \cdot w)a - (a \cdot w)b$.

\emph{Step 1:} For every $u \in S$ and every $X \in \mathfrak{g}$, we have $u \wedge (Xu) \in \mathfrak{g}$. Indeed, since $r_u \in G$ normalizes $G^\circ$, the smooth curve $\gamma(t) := r_u e^{tX} r_u e^{-tX} = r_u r_{e^{tX} u}$ lies in $G^\circ$ for all $t \in \mathbb{R}$ with $\gamma(0) = I$. Expanding $e^{tX} u = u + t Xu + O(t^2)$ and using $u \cdot u = 1$, $u \cdot (Xu) = 0$, $r_u u = -u$, and $r_u(Xu) = Xu$, we obtain
\[
\gamma(t) = (I - 2uu^{\mathsf{T}})\Bigl(I - 2uu^{\mathsf{T}} - 2t\bigl(u(Xu)^{\mathsf{T}} + (Xu)u^{\mathsf{T}}\bigr) + O(t^2)\Bigr)
= I + 2t\bigl(u(Xu)^{\mathsf{T}} - (Xu)u^{\mathsf{T}}\bigr) + O(t^2).
\]
Differentiating at $t = 0$ yields $2(u \wedge Xu) = \gamma'(0) \in \mathfrak{g}$.

\emph{Step 2:} For any subspace $W \subset \mathbb{R}^d$, define $\mathfrak{so}(W) := \{Y \in \mathfrak{so}(d) : Y(W) \subset W,\; Y|_{W^\perp} = 0\}$. Since $\Gamma$ is irreducible, $\mathrm{span}(S) = \mathbb{R}^d$ (else $\mathrm{span}(S)^\perp$ would be a nonzero $\Gamma$-fixed subspace). Choosing any nonzero $X_0 \in \mathfrak{g}$, there exists $u_0 \in S$ with $v_0 := X_0 u_0 \neq 0$; since $v_0 \perp u_0$, Step~1 gives $\mathfrak{so}(\mathrm{span}(u_0,v_0)) = \mathbb{R}(u_0 \wedge v_0) \subset \mathfrak{g}$.

\emph{Step 3:} Let $W \subset \mathbb{R}^d$ be a subspace of maximal dimension ($\dim W \ge 2$) such that $\mathfrak{so}(W) \subset \mathfrak{g}$. We claim $W$ is $\Gamma$-invariant. Take any $u \in S$ and write $u = w + w^\perp$ with $w \in W$ and $w^\perp \in W^\perp$. Suppose for contradiction that $w \neq 0$ and $w^\perp \neq 0$. Since $\dim W \ge 2$, choose a unit vector $e \in W$ with $e \perp w$, and set $X := w \wedge e \in \mathfrak{so}(W) \subset \mathfrak{g}$. Then $Xu = (e\cdot u)w - (w\cdot u)e = -|w|^2 e$, so Step~1 gives $-|w|^2(u \wedge e) = u \wedge (Xu) \in \mathfrak{g}$, whence $u \wedge e \in \mathfrak{g}$ and therefore
\[
w^\perp \wedge e = (u - w) \wedge e \in \mathfrak{g}.
\]
For every $z \in W$ orthogonal to $e$, we have $z \wedge e \in \mathfrak{so}(W) \subset \mathfrak{g}$, and since $w^\perp, z, e$ are pairwise orthogonal with $|e| = 1$, a direct evaluation on $w^\perp, z, e$, and $\mathrm{span}\{w^\perp, z, e\}^\perp$ verifies the Lie bracket
\[
[w^\perp \wedge e,\, z \wedge e] = z \wedge w^\perp \in \mathfrak{g}.
\]
Hence $w^\perp \wedge y \in \mathfrak{g}$ for all $y \in \mathbb{R} e \oplus (e^\perp \cap W) = W$, which together with $\mathfrak{so}(W) \subset \mathfrak{g}$ implies $\mathfrak{so}(W \oplus \mathbb{R} w^\perp) \subset \mathfrak{g}$, contradicting the maximality of $\dim W$.

Thus every $u \in S$ lies in $W$ or $W^\perp$, so $r_u(W) = W$ for all $u \in S$. By irreducibility of $\Gamma$, $W = \mathbb{R}^d$, whence $\mathfrak{g} = \mathfrak{so}(d)$ and $G^\circ = SO(d)$. Since $G$ contains a reflection, $G = O(d)$.
\end{proof}

\section{Root angles and exceptional masses}
\label{app:golden}

\subsection{Root angles}
\label{app:root-angles}

\begin{proof}[Proof of Lemma~\ref{lem:root-angles}]
By Coxeter's classification of finite irreducible reflection groups \cite{BourbakiLie46,Coxeter1934,Coxeter1935,Humphreys1990}, every finite irreducible reflection group in $O(d)$ with $d \ge 3$ is conjugate in $O(d)$ to one of the crystallographic groups $A_d, B_d, D_d, E_6, E_7, E_8, F_4$ or one of the two non-crystallographic groups $H_3$ ($d=3$) and $H_4$ ($d=4$). (Dihedral groups $I_2(m)$ and $G_2 = I_2(6)$ occur only in rank $d = 2$.)

In the crystallographic case, $W$ preserves a reduced irreducible crystallographic root system $\Psi$ whose normalized vectors give $\Phi$. For any non-proportional $\alpha, \beta \in \Psi$, the Cartan integers $n_{\alpha\beta} := \frac{2(\alpha\cdot\beta)}{\alpha\cdot\alpha} \in \mathbb{Z}$ and $n_{\beta\alpha} := \frac{2(\alpha\cdot\beta)}{\beta\cdot\beta} \in \mathbb{Z}$ satisfy
\[
4(u \cdot v)^2 = n_{\alpha\beta}\, n_{\beta\alpha} \in \{0, 1, 2, 3\}
\]
since $|u \cdot v| < 1$. Moreover, $4(u \cdot v)^2 = 3$ requires $|n_{\alpha\beta}/n_{\beta\alpha}| \in \{3, 1/3\}$, i.e.\ a squared root-length ratio of $3$, which occurs among irreducible crystallographic root systems only in $G_2$ (rank $2$). For every irreducible rank $d \ge 3$ crystallographic root system, the squared root-length ratio is $1$ ($A_d, D_d, E_{6,7,8}$) or $2$ ($B_d, F_4$), forcing $4(u \cdot v)^2 \in \{0, 1, 2\}$, i.e.\ $(u \cdot v)^2 \in \{0, \frac{1}{4}, \frac{1}{2}\}$.

In the non-crystallographic case, set $\varphi := \frac{1+\sqrt{5}}{2}$ and $\varphi^{-1} = \frac{\sqrt{5}-1}{2}$ (see \cite{Coxeter1934,Humphreys1990} for the standard $H_3$ and $H_4$ root coordinates). The unit root system $\Phi(H_3)$ consists of the $30$ vertices of the icosidodecahedron: $\pm e_i$ ($1 \le i \le 3$) and the $24$ cyclic permutations of $(\pm\frac{1}{2}, \pm\frac{\varphi}{2}, \pm\frac{1}{2\varphi})$. The unit root system $\Phi(H_4)$ consists of the $120$ vertices of the $600$-cell: $\pm e_i$ ($1 \le i \le 4$), the $16$ vectors $\frac{1}{2}(\pm 1, \pm 1, \pm 1, \pm 1)$, and the $96$ even permutations of $(0, \pm\frac{1}{2}, \pm\frac{\varphi}{2}, \pm\frac{1}{2\varphi})$. In both $H_3$ and $H_4$, the Coxeter diagram ($5\text{--}3$ for $H_3$ and $5\text{--}3\text{--}3$ for $H_4$) has only odd edge labels, so every reflection is conjugate to a simple reflection and $W$ acts transitively on the complete set $\Phi$ of unit normals to all reflection hyperplanes (so the single reflection-closed $W$-orbit of $e_1$, of cardinality $30$ in $H_3$ and $120$ in $H_4$, exhausts $\Phi$). Taking $u = e_1$ without loss of generality, for any $v \in \Phi \setminus \{\pm e_1\}$ the inner product $u \cdot v = v_1$ lies in $\{0, \pm\frac{1}{2}, \pm\frac{1}{2\varphi}, \pm\frac{\varphi}{2}\}$, whose squares are
\[
0, \qquad \frac{1}{4}, \qquad \frac{1}{4\varphi^2} = \frac{3 - \sqrt{5}}{8} = \cos^2\!\frac{2\pi}{5}, \qquad \frac{\varphi^2}{4} = \frac{3 + \sqrt{5}}{8} = \cos^2\!\frac{\pi}{5}. \qedhere
\]
\end{proof}

\subsection{Two walls: the angles \texorpdfstring{$\pi/3$ and $\pi/4$}{pi/3 and pi/4}}
\label{app:f4}

In this section and the next one we use the notation of Section~\ref{subsec:interval-gas}. The numbers $p_k \in (0,1)$ and $c_k \in (0,1)$ belong to the masses $m_1, \dots, m_N$ and satisfy \eqref{eq:interval-rec} and \eqref{eq:interval-rec-inv}, and $\Gamma$ is the group generated by the reflections in the facets of $Q(m_1,\dots,m_N)$.

\begin{lemma}
\label{lem:interval-crystal}
Let $N \ge 3$, and suppose that $c_k^2 \in \{\frac{1}{4}, \frac{1}{2}\}$ for all $0 \le k \le N-1$. Then either all masses are equal, and $\Gamma$ is the group $B_N$ of order $2^N N!$, or $N = 4$ and $(m_1,m_2,m_3,m_4)$ is proportional to $(6,2,1,3)$ or $(3,1,2,6)$, and $\Gamma$ is the group $F_4$ of order $1152$.
\end{lemma}

\begin{proof}
We solve \eqref{eq:interval-rec-inv} with $p_k \in (0,1)$, starting from $c_0^2$.
\begin{itemize}
\item \emph{Case 1 ($c_0^2 = \frac{1}{2}$):} Then $p_1 = \frac{1}{2}$. If $p_k = \frac{1}{2}$ for some $k$ with $1 \le k \le N-2$, then $c_k^2 = \frac{1}{2}$ would give $p_{k+1} = 0$, which is not allowed. So $c_k^2 = \frac{1}{4}$, and again $p_{k+1} = \frac{1}{2}$. Hence $p_k = \frac{1}{2}$ for all $k$, and $c_{N-1}^2 = p_{N-1} = \frac{1}{2}$ is an allowed value. This means that $m_1 = \dots = m_N$, and $\Gamma$ is the hyperoctahedral group $B_N$ of order $2^N N!$.
\item \emph{Case 2 ($c_0^2 = \frac{1}{4}$):} Then $p_1 = \frac{3}{4}$. As long as $c_1^2 = \dots = c_{j-1}^2 = \frac{1}{4}$, induction gives
\[
p_m = \frac{m+2}{2(m+1)} > \frac{1}{2} \qquad (1 \le m \le j),
\]
since $1 - \frac{1/4}{(m+1)/(2m)} = \frac{m+2}{2(m+1)}$. If no $c_k^2$ with $1 \le k \le N-2$ were equal to $\frac{1}{2}$, then $p_{N-1}$ would be $\frac{N+1}{2N} > \frac{1}{2}$, and this is not an allowed value of $c_{N-1}^2$. So let $j \in \{1,\dots,N-2\}$ be the first index with $c_j^2 = \frac{1}{2}$. Then
\[
p_{j+1} = 1 - \frac{1/2}{(j+2)/(2(j+1))} = \frac{1}{j+2}.
\]
\begin{itemize}
\item If $j \ge 3$, then $p_{j+1} = \frac{1}{j+2} \le \frac{1}{5}$. If $j+1 = N-1$, this is not an allowed value of $c_{N-1}^2$. If $j+1 < N-1$, then $p_{j+2} = 1 - c_{j+1}^2/p_{j+1} < 0$. So this case does not occur.
\item If $j = 2$, then $p_3 = \frac{1}{4}$. For $N > 4$ we would have $p_4 = 1 - c_3^2/p_3 \le 0$, because $c_3^2 \ge \frac{1}{4}$. So $N = 4$, $(c_0^2,c_1^2,c_2^2,c_3^2) = (\frac{1}{4},\frac{1}{4},\frac{1}{2},\frac{1}{4})$, and $(p_1,p_2,p_3) = (\frac{3}{4},\frac{2}{3},\frac{1}{4})$. This gives $(m_1,m_2,m_3,m_4) \propto (6,2,1,3)$.
\item If $j = 1$, then $p_2 = \frac{1}{3}$. This is not an allowed value of $c_{N-1}^2$, so $N > 3$. Moreover $c_2^2 = \frac{1}{4}$, because $c_2^2 = \frac{1}{2}$ would give $p_3 < 0$. Hence $p_3 = 1 - \frac{1/4}{1/3} = \frac{1}{4}$, and as before $N = 4$. So $(c_0^2,c_1^2,c_2^2,c_3^2) = (\frac{1}{4},\frac{1}{2},\frac{1}{4},\frac{1}{4})$ and $(p_1,p_2,p_3) = (\frac{3}{4},\frac{1}{3},\frac{1}{4})$. This gives $(m_1,m_2,m_3,m_4) \propto (3,1,2,6)$.
\end{itemize}
\end{itemize}
For $(6,2,1,3)$, the four linearly independent normals $n_1, n_2, n_3, n_4$ have pairwise interior dihedral angles $(\frac{\pi}{3}, \frac{\pi}{4}, \frac{\pi}{3})$ (i.e., unit-normal angles $(\frac{2\pi}{3}, \frac{3\pi}{4}, \frac{2\pi}{3})$), matching the $F_4$ simple-root Gram matrix (with $n_1, n_2$ normalized long-root directions and $n_3, n_4$ normalized short-root directions), while $n_0$ satisfies $n_0 \cdot n_1 = -\frac{1}{2}$ and $n_0 \cdot n_k = 0$ ($k = 2,3,4$), matching minus the normalized highest root $-\hat\theta \in \Phi(F_4)$ (for $\theta = 2\alpha_1 + 3\alpha_2 + 4\alpha_3 + 2\alpha_4$); symmetrically for $(3,1,2,6)$, $n_0, n_1, n_2, n_3$ form the $F_4$ simple-root Gram matrix and $n_4$ is minus the normalized highest root. Hence in both cases all five reflections lie in and generate $F_4$ of order $1152$ (cf.\ \cite{OlshaniiJackson2015}).
\end{proof}

\subsection{Two walls: the golden angles}
\label{app:golden-interval}

\begin{lemma}
\label{lem:interval-golden}
Let $N \in \{3,4\}$, and suppose that $c_k^2 \in \{\kappa_-, \kappa_0, \kappa_+\}$ for all $0 \le k \le N-1$. Then $N = 4$, and $(m_1,m_2,m_3,m_4)$ is proportional to one of the ten tuples with the golden ratio in Theorem~\ref{thm:hard-point-gas}(b). For each of these tuples $\Gamma$ is the group $H_4$ of order $14400$.
\end{lemma}

\begin{proof}
Define $F(a,b) := 1 - \frac{b}{1-a}$ for $(a,b) \in \{\kappa_-, \kappa_0, \kappa_+\}^2$. The nine values of $F$ are as follows:
\begin{center}
\renewcommand{\arraystretch}{1.7}
\begin{tabular}{c|ccc}
$F(a,b) = 1 - \frac{b}{1-a}$ & $b = \kappa_- = \frac{3-\sqrt{5}}{8}$ & $b = \kappa_0 = \frac{1}{4}$ & $b = \kappa_+ = \frac{3+\sqrt{5}}{8}$ \\ \hline
$a = \kappa_-\;\;(1-a = \frac{5+\sqrt{5}}{8})$ & $\frac{2\sqrt{5}}{5}$ & $\frac{5+\sqrt{5}}{10}$ & $\frac{5-\sqrt{5}}{10}$ \\
$a = \kappa_0\;\;(1-a = \frac{3}{4})$ & $\frac{3+\sqrt{5}}{6}$ & $\frac{2}{3}$ & $\frac{3-\sqrt{5}}{6}$ \\
$a = \kappa_+\;\;(1-a = \frac{5-\sqrt{5}}{8})$ & $\frac{5+\sqrt{5}}{10}$ & $\frac{5-\sqrt{5}}{10}$ & $-\frac{2\sqrt{5}}{5}$
\end{tabular}
\end{center}
(Indeed, $\frac{3-\sqrt{5}}{5+\sqrt{5}} = \frac{5-2\sqrt{5}}{5}$, $\frac{2}{5+\sqrt{5}} = \frac{5-\sqrt{5}}{10}$, $\frac{3+\sqrt{5}}{5+\sqrt{5}} = \frac{5+\sqrt{5}}{10}$, and the third row is the $\mathrm{Gal}(\mathbb{Q}(\sqrt{5})/\mathbb{Q})$-conjugate of the first row with $\kappa_- \leftrightarrow \kappa_+$.)

\begin{itemize}
\item \emph{$N = 3$ ($H_3$):} System \eqref{eq:interval-rec-inv} requires $p_2 = F(c_0^2, c_1^2) = c_2^2 \in \{\kappa_-, \kappa_0, \kappa_+\}$. Every entry in the table has rational part in $\{0, \frac{1}{2}, \frac{2}{3}\}$, whereas $\kappa_-, \kappa_0, \kappa_+$ have rational parts in $\{\frac{1}{4}, \frac{3}{8}\}$, so $\{F(a,b)\} \cap \{\kappa_-, \kappa_0, \kappa_+\} = \emptyset$. Hence there is no solution for $N = 3$.
\item \emph{$N = 4$ ($H_4$):} Writing \eqref{eq:interval-rec} symmetrically from both ends gives $p_2 = F(c_0^2, c_1^2)$, $p_3 = c_3^2$, and $c_2^2 = p_2(1 - p_3) = p_2(1 - c_3^2)$, so $1 - p_2 = 1 - \frac{c_2^2}{1 - c_3^2} = F(c_3^2, c_2^2)$. Thus a quadruple $(c_0^2, c_1^2, c_2^2, c_3^2) \in \{\kappa_-, \kappa_0, \kappa_+\}^4$ solves \eqref{eq:interval-rec} with $(p_1, p_2, p_3) \in (0,1)^3$ if and only if
\[
F(c_0^2, c_1^2) + F(c_3^2, c_2^2) = 1
\]
with both entries in $(0,1)$. Inspecting the eight positive entries of the table above, neither $\frac{2\sqrt{5}}{5}$ nor $\frac{2}{3}$ has its complement $1 - x$ in the table. The only pairs with sum $1$ are:
\begin{enumerate}
\item $\bigl\{\frac{3+\sqrt{5}}{6}, \frac{3-\sqrt{5}}{6}\bigr\}$ (each occurring once, at $(\kappa_0, \kappa_-)$ and $(\kappa_0, \kappa_+)$). They give two quadruples:
\[
(\kappa_0, \kappa_-, \kappa_+, \kappa_0), \qquad (\kappa_0, \kappa_+, \kappa_-, \kappa_0),
\]
which yield the tuple $(3, 1, q^4, 3q^4)$ with $q = \varphi^{-1}$ and with $q = \varphi$, respectively;
\item $\bigl\{\frac{5+\sqrt{5}}{10}, \frac{5-\sqrt{5}}{10}\bigr\}$ (each occurring twice: $\frac{5+\sqrt{5}}{10}$ at $(\kappa_-, \kappa_0)$ and $(\kappa_+, \kappa_-)$; $\frac{5-\sqrt{5}}{10}$ at $(\kappa_-, \kappa_+)$ and $(\kappa_+, \kappa_0)$). They give eight quadruples:
\begin{align*}
&(\kappa_-, \kappa_0, \kappa_+, \kappa_-),\; (\kappa_-, \kappa_0, \kappa_0, \kappa_+),\; (\kappa_+, \kappa_-, \kappa_+, \kappa_-),\; (\kappa_+, \kappa_-, \kappa_0, \kappa_+), \\
&(\kappa_-, \kappa_+, \kappa_0, \kappa_-),\; (\kappa_-, \kappa_+, \kappa_-, \kappa_+),\; (\kappa_+, \kappa_0, \kappa_0, \kappa_-),\; (\kappa_+, \kappa_0, \kappa_-, \kappa_+),
\end{align*}
which yield the remaining eight tuples with the golden ratio in Theorem~\ref{thm:hard-point-gas}(b).
\end{enumerate}
\end{itemize}
So there are ten solutions. We show that for each of them $\Gamma$ is the group $H_4$ of order $14400$. The numbers $c_0^2, \dots, c_3^2$ determine all inner products $n_i \cdot n_j$, and the first four normals span $\mathbb{R}^4$. So it is enough to find vectors $r_0, \dots, r_4 \in \Phi(H_4)$ with the same inner products.

Two symmetries reduce the work. First, if we reverse the order of the vectors, then $(c_0^2,c_1^2,c_2^2,c_3^2)$ is reversed. Second, let $\sigma$ replace $\sqrt{5}$ by $-\sqrt{5}$ in all coordinates, and let $\tau$ exchange the last two coordinates. The map $\sigma$ sends $\varphi$ to $-\varphi^{-1}$. So, up to signs, it exchanges the values $\frac{\varphi}{2}$ and $\frac{1}{2\varphi}$ of the coordinates. This turns an even permutation of $(0,\pm\frac{1}{2},\pm\frac{\varphi}{2},\pm\frac{1}{2\varphi})$ into an odd one, and $\tau$ makes it even again. Hence $\tau \circ \sigma$ maps $\Phi(H_4)$ to itself. It exchanges $\kappa_-$ and $\kappa_+$, and it preserves $\kappa_0$ and the zero inner products. Afterwards some of the products $r_k \cdot r_{k+1}$ may be positive. Then we replace some of the $r_k$ by $-r_k$, which does not change the reflections.

Under these two symmetries the ten quadruples form four orbits, with $2$, $4$, $2$, and $2$ elements. The table gives the vectors for one quadruple of each orbit:
\begin{center}
\renewcommand{\arraystretch}{1.6}
\small
\begin{tabular}{@{}l@{\;\;}l@{}}
\hline
Orbit representative (size) & Explicit roots $(r_0,r_1,r_2,r_3,r_4) \in \Phi(H_4)^5$ \\ \hline
$(\kappa_0,\kappa_-,\kappa_+,\kappa_0)$ ($2$) & $e_1,\; (-\tfrac{1}{2},0,\tfrac{1}{2\varphi},-\tfrac{\varphi}{2}),\; -e_3,\; (0,-\tfrac{1}{2},\tfrac{\varphi}{2},\tfrac{1}{2\varphi}),\; e_2$ \\
$(\kappa_-,\kappa_0,\kappa_+,\kappa_-)$ ($4$) & $e_1,\; (-\tfrac{1}{2\varphi},\tfrac{1}{2},0,\tfrac{\varphi}{2}),\; -e_2,\; (0,\tfrac{\varphi}{2},-\tfrac{1}{2\varphi},-\tfrac{1}{2}),\; e_3$ \\
$(\kappa_-,\kappa_0,\kappa_0,\kappa_+)$ ($2$) & $e_1,\; (-\tfrac{1}{2\varphi},\tfrac{1}{2},0,\tfrac{\varphi}{2}),\; -e_2,\; (0,\tfrac{1}{2},\tfrac{\varphi}{2},-\tfrac{1}{2\varphi}),\; -e_3$ \\
$(\kappa_+,\kappa_-,\kappa_+,\kappa_-)$ ($2$) & $e_1,\; (-\tfrac{\varphi}{2},-\tfrac{1}{2},-\tfrac{1}{2\varphi},0),\; e_3,\; (0,\tfrac{1}{2},-\tfrac{\varphi}{2},-\tfrac{1}{2\varphi}),\; e_4$ \\ \hline
\end{tabular}
\end{center}
In each row, every non-basis vector is an even permutation of $(0,\pm\frac{1}{2},\pm\frac{\varphi}{2},\pm\frac{1}{2\varphi}) \in \Phi(H_4)$, direct inspection gives $r_i \cdot r_j = 0$ for $|i-j| \ge 2$ and $r_k \cdot r_{k+1} = -c_k$, and hence $\Gamma$ is orthogonally conjugate to a subgroup of $H_4$. Since $\Gamma$ is irreducible (Step~1 of the proof of Theorem~\ref{thm:hard-point-gas}), of rank $4$, and contains two reflections whose product has order $5$ (from $(r_k\cdot r_{k+1})^2 = \kappa_\pm \in \{\cos^2(\frac{\pi}{5}), \cos^2(\frac{2\pi}{5})\}$, impossible in any crystallographic reflection group by Lemma~\ref{lem:root-angles}(a)), Coxeter's classification forces $\Gamma \cong H_4$, so $\Gamma$ is the full group $H_4$ of order $14400$.
\end{proof}

\subsection{The ring: the golden angles}
\label{app:golden-ring}

We use the notation of Section~\ref{subsec:ring-gas}.

\begin{lemma}
\label{lem:ring-golden}
Let $N \in \{4,5\}$, and suppose that the masses are not all equal and that $c_k^2 \in \{\kappa_-, \kappa_0, \kappa_+\}$ for all $k \in \mathbb{Z}/N\mathbb{Z}$. Then, up to a common factor and a cyclic permutation, $(m_1,\dots,m_N) = (1, \varphi^3, \dots, \varphi^3)$. For these masses $\Gamma_{\mathrm{ring}}$ is the group $H_3$ of order $120$ if $N = 4$, and the group $H_4$ of order $14400$ if $N = 5$.
\end{lemma}

\begin{proof}
Suppose $(m_1,\dots,m_N)$ is an unequal-mass solution to \eqref{eq:ring-eq} with $c_k^2 \in \{\kappa_-, \kappa_0, \kappa_+\}$ ($k \in \mathbb{Z}/N\mathbb{Z}$), so that $c_k = -n_k \cdot n_{k+1} \in \{\frac{1}{2\varphi}, \frac{1}{2}, \frac{\varphi}{2}\}$. Let $n_+, n_0, n_-$ count occurrences of $\kappa_+, \kappa_0, \kappa_-$ among $(c_1^2,\dots,c_N^2)$. Three conditions restrict the cyclic pattern:
\begin{enumerate}
\item[\textup{(i)}] \emph{$n_- \ge n_+ + 1$:} Since $\kappa_- = \frac{1}{4}\varphi^{-2}$, $\kappa_0 = \frac{1}{4}$, and $\kappa_+ = \frac{1}{4}\varphi^2$ satisfy $\kappa_- \kappa_+ = \kappa_0^2 = \frac{1}{16}$, the AM--GM inequality gives
\[
\left(\frac{1}{4}\right)^N \varphi^{2(n_+ - n_-)} = \prod_{k=1}^N c_k^2 = \prod_{k=1}^N p_k(1 - p_k) < \left(\frac{1}{4}\right)^N
\]
(strict because the masses are not all equal), forcing $n_- \ge n_+ + 1$.
\item[\textup{(ii)}] \emph{$n_+ \ge 1$ and $\det(G) = 0$:} Put $a_k := m_k^{-1/2} > 0$ and $v_k := \sqrt{a_k^2 + a_{k+1}^2} > 0$. Then $v_k n_k = -a_k e_k + a_{k+1} e_{k+1}$, so $\sum_{k=1}^N v_k n_k = 0$ by telescoping. Consequently the cycle Gram matrix $G = (n_i \cdot n_j)_{1 \le i,j \le N}$ satisfies $G v = 0$, i.e.\ $\det(G) = 0$ and
\begin{equation}
\label{eq:ring-null}
v_k = c_{k-1} v_{k-1} + c_k v_{k+1} \qquad (k \in \mathbb{Z}/N\mathbb{Z}).
\end{equation}
Summing \eqref{eq:ring-null} over $k \in \mathbb{Z}/N\mathbb{Z}$ gives $\sum_{k=1}^N (c_{k-1} + c_k - 1)\, v_k = 0$. If $n_+ = 0$, then $c_k \le \frac{1}{2}$ for all $k$ with strict inequality $c_k = \frac{1}{2\varphi} < \frac{1}{2}$ at least once (as $n_- \ge 1$), contradicting $v_k > 0$. Hence $n_+ \ge 1$.
\item[\textup{(iii)}] \emph{No two $\kappa_+$'s are adjacent:} If $c_k^2 = \kappa_+$, then $\kappa_+ = p_k(1 - p_{k+1}) < 1 - p_{k+1}$, so $p_{k+1} < 1 - \kappa_+ = \frac{5-\sqrt{5}}{8} < \kappa_+$, whence $c_{k+1}^2 = p_{k+1}(1 - p_{k+2}) < p_{k+1} < \kappa_+$.
\end{enumerate}
Expanding the cycle Gram determinant by permutations gives
\[
\det(G_4) = 1 - \sum_{k=1}^4 c_k^2 + c_1^2 c_3^2 + c_2^2 c_4^2 - 2\prod_{k=1}^4 c_k, \qquad
\det(G_5) = 1 - \sum_{k=1}^5 c_k^2 + \sum_{\substack{1 \le i < j \le 5 \\ i,j\text{ non-adj.}}} c_i^2 c_j^2 - 2\prod_{k=1}^5 c_k.
\]
Conditions \textup{(i)}--\textup{(iii)} leave only three patterns for $N = 4$ and eight for $N = 5$, up to rotations and reflections of the cycle. Here $+, 0, -$ stand for $\kappa_+, \kappa_0, \kappa_-$. For $N = 4$ there is one $+$, and there are at least two $-$. For $N = 5$ there is one $+$ with at least two $-$, or there are two nonadjacent $+$ with three $-$. The table shows the determinants. For each $N$ exactly one of them is zero:
\begin{center}
\renewcommand{\arraystretch}{1.6}
\small
\begin{tabular}{@{}lc@{\qquad\quad}lc@{\qquad\quad}lc@{}}
\hline
$N=4$ pattern & $\det(G_4)$ & $N=5$ pattern & $\det(G_5)$ & $N=5$ pattern & $\det(G_5)$ \\ \hline
$(+,-,-,-)$ & $\frac{-13+7\sqrt{5}}{32}$ & $(+,-,+,-,-)$ & $-\frac{1}{16}$ & $(+,0,0,-,-)$ & $\frac{-5+\sqrt{5}}{32}$ \\
$(+,-,-,0)$ & $\frac{-5+\sqrt{5}}{32}$ & $(+,-,-,-,-)$ & $\frac{1+\sqrt{5}}{32}$ & $(+,0,-,0,-)$ & $-\frac{1}{16}$ \\
$(+,-,0,-)$ & $0$ & $(+,0,-,-,-)$ & $\frac{-5+2\sqrt{5}}{16}$ & $(+,0,-,-,0)$ & $\frac{-7+\sqrt{5}}{32}$ \\
& & $(+,-,0,-,-)$ & $\frac{-5+3\sqrt{5}}{32}$ & $(+,-,0,0,-)$ & $0$ \\ \hline
\end{tabular}
\end{center}
In each surviving case, $G$ has rank $N - 1$ (any $N - 1$ normals span $H_0$), so $\ker(G)$ is $1$-dimensional. Using $\frac{\varphi^2}{2} + \frac{1}{2\varphi} = \varphi$, one checks immediately that \eqref{eq:ring-null} is solved by $v = (\varphi, \varphi, 1, 1)$ for $(c_1^2,\dots,c_4^2) = (\kappa_+, \kappa_-, \kappa_0, \kappa_-)$ and by $v = (\varphi, \varphi, 1, 1, 1)$ for $(c_1^2,\dots,c_5^2) = (\kappa_+, \kappa_-, \kappa_0, \kappa_0, \kappa_-)$. Since $c_k = -n_k \cdot n_{k+1} = a_{k+1}^2 / (v_k v_{k+1})$, the inverse masses $a_{k+1}^2 = c_k v_k v_{k+1}$ are uniquely determined up to a common scalar: $a_2^2 = \frac{\varphi^3}{2}$ while all other $a_j^2 = \frac{1}{2}$, yielding the unique cyclic orbits $(m_1,\dots,m_N) \propto (1, \varphi^3, \dots, \varphi^3)$ (one $1$ and $N-1$ copies of $\varphi^3 = 2+\sqrt{5}$).

Finally, both orbits embed into $\Phi(H_3)$ ($N=4$) and $\Phi(H_4)$ ($N=5$) with the same Gram matrix $G$ and the same relation $\sum_{k=1}^N v_k r_k = 0$:
\begin{itemize}
\item $N = 4$ ($H_3$): $r_1 = e_1$, $r_2 = (-\frac{\varphi}{2}, -\frac{1}{2\varphi}, -\frac{1}{2})$, $r_3 = e_2$, $r_4 = (-\frac{1}{2\varphi}, -\frac{1}{2}, \frac{\varphi}{2}) \in \Phi(H_3)$;
\item $N = 5$ ($H_4$): $r_1 = e_1$, $r_2 = (-\frac{\varphi}{2}, -\frac{1}{2}, -\frac{1}{2\varphi}, 0)$, $r_3 = e_3$, $r_4 = (0, \frac{1}{2\varphi}, -\frac{1}{2}, -\frac{\varphi}{2})$, $r_5 = (-\frac{1}{2\varphi}, \frac{1}{2}, 0, \frac{\varphi}{2}) \in \Phi(H_4)$.
\end{itemize}
Because $\sum_{k=1}^N v_k r_k = 0$ matches $\sum_{k=1}^N v_k n_k = 0$ and $(r_1,\dots,r_N)$ has the same Gram matrix $G$, of rank $N-1$, as $(n_1,\dots,n_N)$, the linear map $n_k \mapsto r_k$ is a well-defined orthogonal isometry from $H_0$ onto $\mathbb{R}^{N-1}$. Thus $\Gamma_{\mathrm{ring}}$ is orthogonally conjugate to an irreducible subgroup of $H_3$ (resp.\ $H_4$) containing a pair of reflections whose product has order $5$, whence Lemma~\ref{lem:root-angles}(a) and Coxeter's classification force $\Gamma_{\mathrm{ring}} \cong H_3$ (order $120$) for $N = 4$ and $\Gamma_{\mathrm{ring}} \cong H_4$ (order $14400$) for $N = 5$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{AranaHerreraChaikaForni2024}
Francisco Arana-Herrera, Jon Chaika, and Giovanni Forni, \emph{Weak mixing in
  rational billiards}, preprint, arXiv:2410.11117 (2024).

\bibitem{ArtusoCasatiGuarneri1997}
Roberto Artuso, Giulio Casati, and Italo Guarneri, \emph{Numerical study on
  ergodic properties of triangular billiards}, Physical Review E \textbf{55}
  (1997), no.~6, 6384--6390.

\bibitem{BeckChenYang2024a}
J.~Beck, W.~W.~L. Chen, and Y.~Yang, \emph{Billiards in
  polyhedra: a method to convert $2$-dimensional uniformity to $3$-dimensional
  uniformity}, preprint, arXiv:2403.19954 (2024).

\bibitem{BeckChenYang2024b}
\bysame, \emph{A note on density of geodesics}, preprint, arXiv:2403.19960 (2024).

\bibitem{BeckChenYang2024c}
\bysame, \emph{A note on the {K}ronecker--{W}eyl equidistribution theorem},
  preprint, arXiv:2404.00077 (2024).

\bibitem{BourbakiLie46}
Nicolas Bourbaki, \emph{{L}ie groups and {L}ie algebras, chapters 4--6},
  Elements of Mathematics, Springer-Verlag, Berlin, 2002.

\bibitem{CasatiProsen1999}
Giulio Casati and Toma{\v{z}} Prosen, \emph{Mixing property of triangular
  billiards}, Physical Review Letters \textbf{83} (1999), no.~23, 4729--4732.

\bibitem{CekicGeorgievMukherjee2020}
Mihajlo Ceki\'c, Bogdan Georgiev, and Mayukh Mukherjee, \emph{Polyhedral
  billiards, eigenfunction concentration and almost periodic control},
  Communications in Mathematical Physics \textbf{377} (2020), 2451--2487.

\bibitem{ChaikaForni2026}
Jon Chaika and Giovanni Forni, \emph{Weakly mixing polygonal billiards}, Annals
  of Mathematics \textbf{203} (2026), no.~3, 695--735, arXiv:2003.00890.

\bibitem{ChaikaHubert2017}
Jon Chaika and Pascal Hubert, \emph{Circle averages and disjointness in typical
  translation surfaces on every {T}eichm{\"u}ller disc}, Bulletin of the London
  Mathematical Society \textbf{49} (2017), no.~5, 755--769.

\bibitem{CiprianiDenisovPoliti2005}
P.~Cipriani, S.~Denisov, and A.~Politi, \emph{From anomalous energy diffusion
  to {L}{\'e}vy walks and heat conductivity in one-dimensional systems}, Physical
  Review Letters \textbf{94} (2005), no.~24, 244301.

\bibitem{Coxeter1934}
H.~S.~M. Coxeter, \emph{Discrete groups generated by reflections}, Annals of
  Mathematics \textbf{35} (1934), no.~3, 588--621.

\bibitem{Coxeter1935}
\bysame, \emph{The complete enumeration of finite groups of the form {$R_i^2 =
  (R_i R_j)^{k_{ij}} = 1$}}, Journal of the London Mathematical Society
  \textbf{s1-10} (1935), no.~1, 21--25.

\bibitem{EatonPerlman1977}
Morris~L. Eaton and Michael~D. Perlman, \emph{Generating {$O(n)$} with
  reflections}, Pacific Journal of Mathematics \textbf{73} (1977), no.~1,
  73--80.

\bibitem{Forni2022}
Giovanni Forni, \emph{Twisted cohomological equations for translation flows},
  Ergodic Theory and Dynamical Systems \textbf{42} (2022), no.~3, 881--916.

\bibitem{ForniMoll2025}
Giovanni Forni and Nelson Moll, \emph{Cohomological equation for geodesic flows
  on flat surfaces}, preprint, arXiv:2510.18128 (2025).

\bibitem{GrassbergerNadlerYang2002}
Peter Grassberger, Walter Nadler, and Lei Yang, \emph{Heat conduction and
  entropy production in a one-dimensional hard-particle gas}, Physical Review
  Letters \textbf{89} (2002), no.~18, 180601.

\bibitem{GuilleminKazhdan1980}
Victor Guillemin and David Kazhdan, \emph{Some inverse spectral results for
  negatively curved $n$-manifolds}, Proceedings of Symposia in Pure Mathematics
  \textbf{36} (1980), 153--180.

\bibitem{Gutkin1996}
Eugene Gutkin, \emph{Billiards in polygons: survey of recent results}, Journal
  of Statistical Physics \textbf{83} (1996), no.~1--2, 7--26.

\bibitem{HarshmanEtAl2017}
N.~L. Harshman, Maxim Olshanii, A.~S. Dehkharghani, A.~G. Volosniev,
  Steven~Glenn Jackson, and N.~T. Zinner, \emph{Integrable families of
  hard-core particles with unequal masses in a one-dimensional harmonic trap},
  Physical Review X \textbf{7} (2017), no.~4, 041001.

\bibitem{Hu2026}
Xiyu Hu, \emph{Holonomy and invariant functions on {E}uclidean cone surfaces
  with an application to polygonal billiards}, Hexagon preprint
  hexagon:2612.02169v2 (2026).

\bibitem{Hu2026b}
\bysame, \emph{Weak mixing of polygonal billiards and spectral rigidity of
  {E}uclidean cone surfaces}, Hexagon preprint
  hexagon:2612.05241v2 (2026).

\bibitem{Hu2026c}
\bysame, \emph{Weak mixing of billiards in convex polytopes}, Hexagon preprint
  hexagon:2612.05242v2 (2026).

\bibitem{Humphreys1990}
James~E. Humphreys, \emph{Reflection groups and {C}oxeter groups}, Cambridge
  Studies in Advanced Mathematics, vol.~29, Cambridge University Press,
  Cambridge, 1990.

\bibitem{Katok2004}
Anatole Katok, \emph{Five most resistant problems in dynamics}, MSRI--Evans
  Lecture, Berkeley, September 27, 2004
  (\url{https://akatok.s3.amazonaws.com/pub/5problems-expanded.pdf}).

\bibitem{KerckhoffMasurSmillie1986}
Steven Kerckhoff, Howard Masur, and John Smillie, \emph{Ergodicity of billiard
  flows and quadratic differentials}, Annals of Mathematics \textbf{124}
  (1986), no.~2, 293--311.

\bibitem{MarklofRudnick2012}
Jens Marklof and Ze{\'e}v Rudnick, \emph{Almost all eigenfunctions of a
  rational polygon are uniformly distributed}, Journal of Spectral Theory
  \textbf{2} (2012), no.~1, 107--113.

\bibitem{MasurTabachnikov2002}
Howard Masur and Serge Tabachnikov, \emph{Rational billiards and flat
  structures}, Handbook of Dynamical Systems, vol.~1A, North-Holland,
  Amsterdam, 2002, pp.~1015--1089.

\bibitem{OlshaniiJackson2015}
Maxim Olshanii and Steven~Glenn Jackson, \emph{An exactly solvable quantum
  four-body problem associated with the symmetries of an octacube}, New Journal
  of Physics \textbf{17} (2015), no.~10, 105005.

\bibitem{OpenAI2026a}
{OpenAI}, \emph{Ergodicity of triangular billiards with an irrational angle},
  OpenAI Math Release preprint (\url{https://github.com/openai/math}),
  September 2026.

\bibitem{OpenAI2026b}
\bysame, \emph{Weak mixing of triangular billiards with an irrational angle},
  OpenAI Math Release preprint (\url{https://github.com/openai/math}),
  October 2026.

\bibitem{PaternainSaloUhlmann2015}
Gabriel~P. Paternain, Mikko Salo, and Gunther Uhlmann, \emph{Invariant
  distributions, {B}eurling transforms and tensor tomography in higher
  dimensions}, Mathematische Annalen \textbf{363} (2015), no.~1--2, 305--362.

\bibitem{PaternainSaloUhlmann2023}
\bysame, \emph{Geometric inverse problems: With emphasis on two dimensions},
  Cambridge Studies in Advanced Mathematics, vol. 204, Cambridge University
  Press, Cambridge, 2023.

\bibitem{Rujan1997}
P{\'a}l Ruj{\'a}n, \emph{Playing billiards in version space}, Neural
  Computation \textbf{9} (1997), no.~1, 99--122.

\bibitem{ScoquartEtAl2016}
Thibault Scoquart, Joseph~J. Seaward, Steven~Glenn Jackson, and Maxim Olshanii,
  \emph{Exactly solvable quantum few-body systems associated with the
  symmetries of the three-dimensional and four-dimensional icosahedra}, SciPost
  Physics \textbf{1} (2016), no.~1, 005.

\bibitem{Sinai1970}
Ya.~G. Sinai, \emph{Dynamical systems with elastic reflections. {E}rgodic
  properties of dispersing billiards}, Russian Mathematical Surveys \textbf{25}
  (1970), no.~2, 137--189.

\bibitem{Tabachnikov2005}
Serge Tabachnikov, \emph{Geometry and billiards}, Student Mathematical Library,
  vol.~30, American Mathematical Society, Providence, RI, 2005.

\bibitem{Thomine2020}
Damien Thomine, \emph{Keplerian shear in ergodic theory}, Annales Henri Lebesgue
  \textbf{3} (2020), 649--676.

\bibitem{Vorobets1997}
Ya.~B. Vorobets, \emph{Ergodicity of billiards in polygons}, Sbornik:
  Mathematics \textbf{188} (1997), no.~3, 389--434.

\bibitem{WangCasatiProsen2014}
Jiao Wang, Giulio Casati, and Toma{\v{z}} Prosen, \emph{Nonergodicity and
  localization of invariant measure for two colliding masses}, Physical Review
  E \textbf{89} (2014), no.~4, 042918.

\bibitem{ZahradovaEtAl2022}
Katerina Zahradova, Julia Slipantschuk, Oscar~F. Bandtlow, and Wolfram Just,
  \emph{Impact of symmetry on ergodic properties of triangular billiards},
  Physical Review E \textbf{105} (2022), no.~1, L012201.

\bibitem{ZemlyakovKatok1975}
A.~N. Zemlyakov and A.~B. Katok, \emph{Topological transitivity of billiards in
  polygons}, Mathematical Notes \textbf{18} (1975), no.~2, 760--764.

\end{thebibliography}
\end{document}